\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{52cfe5c2475dfd660afdd0a16a214eec1b4d001072f1ed6fe7f32d1d24d2feb1}
\newcommand{\revB}{d4caea8013236e137fe7b7e06b7f2dfca92ea66f43943fe0477343e171c8368c}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\F}{\mathbb F}
\newcommand{\Ex}{\mathbb E}
\newcommand{\e}{\mathrm e}
\newcommand{\cj}{\mathcal C}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\nset}[1]{[#1]}
\newcommand{\rep}[2][]{\langle #2\rangle_{#1}}
\newcommand{\ind}[1]{1_{#1}}
\newcommand{\Cy}[1]{C_{#1}}
\newcommand{\Lm}[1]{L_{#1}}
\newcommand{\prim}[2]{#1_{#2}}
\newcommand{\pim}[2]{#2\,#1_{#2}}
\newcommand{\cube}[1]{V_{#1}}
\newcommand{\vo}{o}
\newcommand{\vone}{\mathbf 1}
\newcommand{\dif}[1]{\partial_{#1}}
\newcommand{\Gav}[1]{\mathcal G_{#1}}
\newcommand{\unorm}[2]{\lVert #1\rVert_{U^{#2}}}
\newcommand{\cav}[1]{\mathsf C_{#1}}
\newcommand{\Bs}[1]{\mathsf B_{#1}}
\newcommand{\Ab}[1]{\mathsf A_{#1}}
\newcommand{\AbB}[1]{\mathsf A^{\mathrm{Bor}}_{#1}}
\newcommand{\NAb}[1]{\mathsf N_{#1}}
\newcommand{\USI}[2]{\mathsf U_{#1,#2}}
\newcommand{\SI}[2]{\mathsf S_{#1,#2}}
\newcommand{\AbS}[1]{\mathsf A^{\mathrm{sep}}_{#1}}
\newcommand{\Hfam}[1]{\mathcal H_{#1}}
\newcommand{\AdmG}[1]{\mathcal A_{#1}}
\newcommand{\dstar}[1]{\delta^{*}_{#1}}
\newcommand{\drec}{\delta_{\mathrm{rec}}}
\newcommand{\Cpk}[2]{C_{#1,#2}}
\newcommand{\cpk}[2]{c_{#1,#2}}
\newcommand{\Eexp}[1]{\mathrm E_{#1}}
\newcommand{\Dgam}[1]{\mathrm D_{#1}}
\newcommand{\Tst}[1]{\mathrm T_{#1}}
\newcommand{\Tstc}[1]{\mathrm T'_{#1}}
\newcommand{\Dtest}{\mathrm D_{\mathrm{test}}}
\DeclareMathOperator{\adm}{adm}
\newcommand{\TG}[1]{\mathcal T_{#1}}
\newcommand{\Wt}[1]{W_{#1}}
\newcommand{\Fsig}[1]{\mathcal F_{#1}}
\newcommand{\Pol}[1]{\mathcal P_{#1}}
\newcommand{\Dcube}[2]{\mathcal D_{#1}(#2)}
\newcommand{\Dtri}[1]{I_{\le #1}}
\newcommand{\Dpat}[2]{D_{#1}(#2)}
\newcommand{\Dual}[1]{\mathcal D^{*}_{#1}}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Haar}{Haar}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\digit}{digit}

\DeclareMathOperator{\id}{id}

\title{The Abramov property and strong inverse theorems for abelian groups of bounded exponent}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{The Abramov property for groups of bounded exponent}

\hypersetup{
  pdftitle={The Abramov property and strong inverse theorems for abelian groups of bounded exponent},
  pdfauthor={Yifeng Li},
  pdfsubject={We classify the abelian groups G of bounded exponent, of any cardinality, for which, for a given k, every ergodic G-system of order at most k on a countably generated probability space is Abramov of order at most k. For k >= 2 the criterion is that every infinite primary component G\_p satisfies |pG\_p| < infinity and k <= p + 2. The same criterion applies to spaces with separable measure algebra, to the preservation of the Abramov property under everywhere equivariant factor maps between ergodic standard Borel systems of order at most k, and to uniform strong inversion over the finite subgroups of G. We also classify the families of finite abelian groups killed by a fixed m on which every 1-bounded function of large U\textasciicircum(k+1) norm has a correlating polynomial phase of degree at most k that can be approximated in mean absolute error from the values of the function at the translates by combinations of a bounded number of random elements, with probability at least 1/2 and prescribed accuracy depending on the correlation. In the excluded cases we construct ergodic Abramov systems with non-Abramov factors and give quantitative finite obstructions on groups with large prime-power quotients. Finally, we determine the sharp leading term 2\textasciicircum d epsilon\textasciicircum 2 of the near-maximal U\textasciicircum(d+1) stability gap, measured in the 2\textasciicircum(d+1)-th power of the norm, and prove that, for k >= 1, 2\textasciicircum(1-k) is the optimal L\textasciicircum 1 threshold below which a phase of degree at most k approximated by a function on a quotient of a finite abelian group descends to that quotient. The results are formalised in Lean 4.},
  pdfkeywords={Abramov systems, Host-Kra seminorms, nilspaces, inverse theorems for Gowers norms, groups of bounded exponent, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We classify the abelian groups $\Gamma$ of bounded exponent, of any cardinality, for which, for a given $k\in\N$, every
ergodic $\Gamma$-system of order at most $k$ on a countably generated probability space is Abramov
of order at most $k$. For $k\ge2$ the criterion is that every infinite primary component $\Gamma_p$
satisfies $\card{p\Gamma_p}<\infty$ and $k\le p+2$. The same criterion applies to spaces with
separable measure algebra, to the preservation of the Abramov property under everywhere equivariant
factor maps between ergodic standard Borel systems of order at most $k$, and to uniform strong
inversion over the finite subgroups of $\Gamma$.

We also classify the families of finite abelian groups killed by a fixed $m$ on which every
$1$-bounded function of large $U^{k+1}$ norm has a correlating polynomial phase of degree at most
$k$ that can be approximated in mean absolute error from the values of the function at the
translates by combinations of a bounded number of random elements, with probability at least $1/2$ and prescribed accuracy
depending on the correlation. In the excluded cases we construct ergodic Abramov systems with
non-Abramov factors and give quantitative finite obstructions on groups with large prime-power
quotients.

Finally, we determine the sharp leading term $2^d\epsilon^2$ of the near-maximal $U^{d+1}$
stability gap, measured in the $2^{d+1}$-th power of the norm, and prove that, for $k\ge1$,
$2^{1-k}$ is the optimal $L^1$ threshold below which a phase of degree at most $k$ approximated by a
function on a quotient of a finite abelian group descends to that quotient. The results are
formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $\Gamma$ be an abelian group of bounded exponent and $k\in\N$. An ergodic $\Gamma$-system
is \emph{Abramov of order at most $k$} if linear combinations of $\e\circ P$, with $P$ a polynomial of
degree at most $k$ of the action, are dense in $L^2$. We ask whether every ergodic system of order
at most $k$ is Abramov of order at most $k$. On a family of finite groups we ask whether, for every
$\eta>0$ and every $\epsilon\colon\N\to(0,\infty)$, there is a number $M\ge1$ such that for every $f$ on a group of
the family with $\abs f\le1$ and $U^{k+1}$ norm at least $\eta$, with probability at least $1/2$ over $M$
independent uniform elements, some polynomial phase of degree at most $k$ correlates with $f$ by at
least $1/j$ for some $j$ with $1\le j\le M$ and is approximated with mean absolute error below
$\epsilon(j)$ by an $M$-Lipschitz function, bounded by $1$, of the values of $f$ at the translates by combinations of
these elements. With $\Cy m=\Z/m\Z$ and $\Lm m=\Cy m^{(\N)}$, every
ergodic system of order at most $k$ on a countably generated probability space is Abramov of order at
most $k$ exactly when $k\le4$ for $\Lm2$, $\Lm2\times\Cy8$ and $\Lm2\times\Lm7$, and exactly when
$k\le1$ for $\Lm4$.

\subsection{Main results}

The objects are defined in \cref{sec:defs}; groups, spaces and index sets in the statements of
this section are small (\cref{sec:conventions}), except the index set of the family $\TG m$ in \cref{cor:D}. $\Ab k(\Gamma)$ says that every ergodic
$\Gamma$-system of order at most $k$ on a countably generated probability space is Abramov of order at
most $k$, where order is defined by the infimum of cube averages over all finite subgroups
(\cref{def:systems,def:abramov}). $\AbS k(\Gamma)$ is the same statement for probability spaces
whose measure algebra is separable, and $\Hfam\Gamma$ is the family of all finite subgroups of
$\Gamma$ (\cref{def:abramov}). $\NAb k(\Gamma,K)$ says that there is a factor map, measurable,
measure preserving and equivariant at every point, from an ergodic standard Borel system of order at
most $k$ that is Abramov of order at most $k$ to an ergodic standard Borel system of order at most $k$ that is not,
with every element of $K$ fixing every point of both spaces (\cref{def:abramov}). $\USI mk(G_\bullet)$
is the uniform strong inverse property for $U^{k+1}$ over a family of finite groups killed by $m$, with
the phase approximated from the vector $\Wt hf(x)$ of the values of $f$ at the translates
$x+\sum_t\rep[m]{a_t}h_t$, $a\in\Cy m^M$, for at least half of all $h\in G_i^M$, and with mean
absolute error (\cref{def:recovery}). For a group $G$ and a prime $p$,
$\prim Gp$ is the $p$-primary part and $\pim Gp$ its image under multiplication by $p$.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $m\ge1$, let $\Gamma$ be a group killed by $m$, and let $k\in\N$. Each of the following four
statements holds if and only if $k\le1$, or for every prime $p$ such that $\prim\Gamma p$ is
infinite, the set $\pim\Gamma p$ is finite and $k\le p+2$.
\begin{enumerate}[label=(\alph*)]
\item $\Ab k(\Gamma)$.
\item $\AbS k(\Gamma)$.
\item $\NAb k(\Gamma,\emptyset)$ fails.
\item $\USI mk(\Hfam\Gamma)$.
\end{enumerate}
\end{theorem}
\endgroup

The group $\Gamma$ may have any cardinality, while (a), (b) and (c) keep their conditions on the
spaces (countable generation, separable measure algebra, standard Borel).

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
Let $m\ge1$ and $k\in\N$, and let $(G_i)_{i\in I}$ be a family of finite groups killed by $m$. Then
$\USI mk(G_\bullet)$ holds if and only if $k\le1$, or for every prime $p$ dividing $m$ there is
$B\in\N$ with $\card{\pim{(G_i)}p}\le B$ for all $i\in I$ and, if $p+2<k$, there is $D\in\N$ with
$\card{\prim{(G_i)}p}\le D$ for all $i\in I$.
\end{theorem}
\endgroup

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
Let $p$ be a prime and $r,k\in\N$ with $r=1$ and $k\ge p+3$, or $r\ge2$ and $k\ge2$. Let $\Gamma$ be a
group and $\psi\colon\Gamma\to\Lm{p^r}$ a surjective homomorphism. Then
$\NAb k(\Gamma,\{\gamma\in\Gamma:\psi(\gamma)=0\})$ holds.
\end{theorem}
\endgroup

\begingroup\lettered{D}
\begin{corollary}\label{cor:D}
Let $m\ge1$ and $k\in\N$. Each of $\Ab k(\Lm m)$, $\USI mk(\TG m)$ and
$\USI mk\big((\Cy m^n)_{n\in\N}\big)$ holds if and only if $k\le1$, or $m$ is squarefree and $k\le p+2$
for every prime $p$ dividing $m$.
\end{corollary}
\endgroup

Here $\TG m$ is the family of all finite groups killed by $m$ (\cref{def:recovery}(c)), and $n=0$ is
allowed.

Three further theorems concern finite groups. For $d\in\N$ put $N=2^{d+1}$, and for real $\epsilon$
let $\dstar d(\epsilon)$ be the supremum of the numbers $\delta\ge0$ such that on every finite group
$V$ every $u\colon V\to\C$ with $\abs u\le1$ and $\unorm u{d+1}^N\ge1-\delta$ has
$\Ex_x\abs{u(x)-\e(P(x))}\le\epsilon$ for some polynomial $P$ of degree at most $d$. By
\cref{thm:stability-gap} there is $\epsilon_0$ with $0<\epsilon_0<1$ and
\[
0\le2^d\epsilon^2-\dstar d(\epsilon)\le4^N\epsilon^4\quad(0<\epsilon\le\epsilon_0),\qquad
\dstar d(\epsilon)/\epsilon^2\to2^d\quad(\epsilon\to0^+).
\]
By \cref{thm:descent}, if $\pi\colon G\to H$ is a surjective homomorphism of finite groups, $k\ge1$,
$P\colon G\to\T$ is a polynomial of degree at most $k$ and $F\colon H\to\C$, then
\[
\Ex_x\abs{\e(P(x))-F(\pi x)}<2^{1-k}\quad\Longrightarrow\quad P=Q\circ\pi\ \text{for a polynomial
$Q\colon H\to\T$ of degree at most $k$},
\]
and $2^{1-k}$ cannot be increased: on $\Cy2^k$ the polynomial $\big(\prod_i\rep{x_i}\big)/2\bmod1$ has
degree at most $k$ and mean absolute distance $2^{1-k}$ from the constant phase $1$, and it is not a
function of the coordinates other than the first. \Cref{thm:quotient-failure}, in the dimension form
\cref{cor:centred-test}(b), gives the following. Let $p$ be a prime and $r,k\in\N$ with $r=1$ and $k\ge p+3$, or $r\ge2$
and $k\ge2$, and let $M,n\in\N$, $\rho>0$ and $m\ge1$ with
\[
n\ge\Dtest(M+1)^{k-1}+\log_p(1/\rho),
\]
where $\cpk pk$ and $\Dtest$ are the explicit constants of
\cref{sec:patterns-obstruction}. Then every finite group $G$ with a surjective homomorphism onto
$\Cy{p^r}^n$ carries $f\colon G\to\C$ with $\abs f=1$, $\unorm f{k+1}\ge1/p$ and
$\abs{\Ex_xf(x)\overline{\e(P_0(x))}}\ge1/p$ for a polynomial $P_0$ of degree at most $k$, together
with a set of at least $(1-\rho)\card G^M$ tuples $h\in G^M$ such that for each of them, each integer
$j$ with $1\le j\le M$ and each polynomial $P$ of degree at most $k$ with
$\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/j$, every map $F\colon\C^{\Cy m^M}\to\C$ has
\[
\Ex_x\abs{\e(P(x))-F(\Wt hf(x))}\ge\cpk pk/j.
\]

\subsection{Relation to earlier work}

For an ergodic $\F^\omega$-system, $\F$ a finite field, Bergelson, Tao and Ziegler prove that the
Abramov factor $\mathrm{Abr}_{<s}$ equals the Host--Kra factor $Z_{<s}$ for $1\le s\le\operatorname{char}\F$
\cite[Theorem~1.19, p.~7]{BTZ}, which with $s=k+1$ concerns $k\le p-1$ over $\F_p$, that
$Z_{<s}\le\mathrm{Abr}_{<C(s)}$ for $s\ge1$ \cite[Theorem~1.20, p.~7]{BTZ}, and expect equality for
every $s\ge1$ \cite[Remark~1.21, p.~7]{BTZ}. Candela, Gonz\'alez-S\'anchez and Szegedy represent the
$k$-th Host--Kra factor of an ergodic $\F_p^\omega$-system as an ergodic $p$-homogeneous $k$-step
nilspace system \cite[Theorem~1.9, p.~8]{CGSFourier}, ask whether this factor is always Abramov of
order at most $k$ \cite[Question~1.11, p.~8]{CGSFourier} and prove this for $k\le p+1$
\cite[Theorem~1.12, p.~9]{CGSFourier}, with the proof on p.~51, and ask whether every finite
$p$-homogeneous $k$-step nilspace is sub-abelian of order at most $k$ \cite[Question~5.18, p.~51]{CGSFourier}. Li shows that
$k\le p+2$ is exactly the range in which every finite $k$-step $p$-homogeneous nilspace has an
injective morphism into $\Dcube kA$ for an abelian group $A$ \cite[Theorem~1.6(b), p.~5]{LiFinite},
and that $k\le p+1$ is the range in which every finite nonempty $p$-homogeneous $k$-step nilspace is
the group nilspace of a $p$-homogeneous filtration \cite[Theorem~1.6(a), p.~5]{LiFinite}.

Jamneshan, Shalom and Tao conjecture that polynomials of degree at most $k$ generate the
$\sigma$-algebra of every ergodic $\F_p^\omega$-system of order at most $k$ \cite[Conjecture~1.2,
p.~3]{JSTFive}, and formulate a strong inverse conjecture on $\F_p^n$ in which a function of the
values $f(x+a\cdot h)$, $a\in\F_p^M$, that is $M$-Lipschitz for the Euclidean metric on the product of
closed unit disks indexed by $\F_p^M$, recovers a correlating phase \cite[Conjecture~1.3,
pp.~3--4]{JSTFive}. For a finite set $\iota$ and $L\ge0$, if $F\colon\C^\iota\to\C$ is $L$-Lipschitz
for the Euclidean metric on the polydisk $\{z:\abs{z_i}\le1\text{ for all }i\}$, then $F\circ r$, with
$r(z)_i=z_i/\max(1,\abs{z_i})$, is $L$-Lipschitz on $\C^\iota$ and equals $F$ on the polydisk, as $r$
is $1$-Lipschitz and fixes the polydisk. We read this conjecture in the $L^1$ formulation of their Appendix~B ((68),
p.~71), with the mean absolute error $\Ex_x\abs{\e(P(x))-F(\dots)}$; the display of
\cite[Conjecture~1.3, p.~4]{JSTFive} places the modulus outside the expectation. On that literal
reading the approximation condition is vacuous: for every finite group $G$, $m\ge1$, $M\in\N$,
$h\in G^M$, $f\colon G\to\C$ and $P\colon G\to\T$ the constant map $F\equiv\Ex_x\e(P(x))$ on
$\C^{\Cy m^M}$ is $M$-Lipschitz, bounded by $1$, and satisfies
$\abs{\Ex_x(\e(P(x))-F(\Wt hf(x)))}=0$.
All references below to the strong inverse conjecture concern the $L^1$ formulation. Jamneshan,
Shalom and Tao derive it from Conjecture~1.2 for each pair $(p,k)$ \cite[Theorem~1.5, p.~5]{JSTFive},
record it for $1\le k\le p+1$ (p.~5), show that it fails for $p=2$, $k=5$ \cite[Theorem~1.6,
p.~5]{JSTFive}, and ask for the complete range of both conjectures, noting that $(2,4)$ is open and
that monotonicity in $k$ is not known \cite[p.~6]{JSTFive}. Li shows that the analogue of the strong inverse
conjecture on $(\Z/q\Z)^n$ fails for $q=p$, $k\ge p+3$ and for $q=p^2$, $k\ge2$ \cite[Theorem~1.1,
p.~3, and Corollary~1.3, p.~4]{LiFinite}. For a group $\Gamma$, a countably generated $\Gamma$-system
and $k\in\N$, the action is Abramov of order at most $k$ if and only if every measurable set agrees
almost everywhere with a set of the $\sigma$-algebra generated by the sets $P^{-1}(S)$, $P$ a
polynomial of degree at most $k$ of the action and $S\subseteq\T$ measurable.

For a discrete countably infinite abelian group of bounded exponent acting by near-actions on
Lebesgue probability spaces, with factor maps equivariant almost everywhere for each group element
\cite[\S1.1, Definition~1.1 and (1), p.~2]{JSTTowers}, Jamneshan, Shalom and Tao show that ergodic
systems of order at most $1$ are Abramov of order at most $1$ \cite[Proposition~1.9(ii), p.~8]{JSTTowers},
that every ergodic system of order at most $k$ has an extension that is Abramov of order at most $k$
\cite[Theorem~1.10, p.~9]{JSTTowers}, and that for $k\ge1$ order at most $k$ means being a factor of an
Abramov system of order at most $k$ \cite[Theorem~1.18, p.~13]{JSTTowers}. Candela,
Gonz\'alez-S\'anchez and Szegedy show that every ergodic $\F_p^\omega$-system of order $k$ is a factor of
an ergodic system on a minimal distal topological $\F_p^\omega$-system that is Abramov of order at most
$k$ \cite[Theorem~1.3, p.~2]{CGSExtension}. For systems satisfying the standing hypotheses of
\cref{sec:model}, \cref{lem:cube-measure}(d) expresses our quantities $\Bs{s}$ of \cref{def:systems}
by the Host--Kra cube measures.

After the definitions and reductions (\cref{sec:defs}), \cref{sec:model,sec:cyclic} prove the
sufficiency in \cref{thm:A} for countable groups, \cref{sec:patterns} the finite obstruction and
\cref{thm:descent,thm:quotient-failure}, \cref{sec:shift} \cref{thm:C} and, in \cref{sec:proof-A},
\cref{thm:A}(a)--(c) from the countable case (\cref{lem:dense-subgroup}), \cref{sec:limit} \cref{thm:B}, \cref{thm:A}(d)
(\cref{sec:proof-A-family}) and the consequences, and \cref{sec:stability} \cref{thm:stability-gap}.
The new positive structural step is the passage
from an elementary abelian primary component to one with finite image under multiplication by $p$.
Its essential case is a finite cyclic direction over an elementary abelian subgroup, as in
$\Lm2\times\Cy8$, and \cref{prop:eigenphase} produces an eigenphase detecting the full order of the
return map, including the exceptional binary case $k=4$.

On finite groups killed by $m$, for $k\ge1$ and $\delta>0$, every $1$-bounded $f$ with
$\unorm f{k+1}>\delta$ correlates with a polynomial phase of degree at most $k$ by more than some
$\epsilon=\epsilon(k,m,\delta)>0$ \cite[Theorem~1.11, p.~9]{JSTTowers}; \cref{thm:B} determines when
one can in addition approximate such a phase from random translates. Tao and Ziegler prove that for
each degree there are universal scales at which every function on a finite-dimensional vector space
over a finite field has an accurate sampling sequence \cite[Definition~3.6 and Proposition~3.13,
pp.~8--11]{TZCorrespondence}; Jamneshan, Shalom and Tao state this in the form that independent
uniform samples are accurate with probability at least $1-\epsilon_0$ \cite[Proposition~B.1,
pp.~69--70]{JSTFive}. The passage to systems follows the random translation actions modulo their
kernels of \cite[Definition~11.1 and Proposition~11.2, p.~72]{JSTTowers} and the correspondence of
\cite[Proposition~8.3, pp.~65--66]{JSTDisconnected}. Jamneshan and Tao prove a correspondence
principle that models countably many functions on a nonstandard finite abelian group by an ergodic
separable $\Z^\omega$-system on a factor of its Loeb space, with the Gowers inner products equal to the
Host--Kra inner products \cite[Proposition~5.1, p.~22]{JTUThree}. The step added here is the primary
cardinality control on the kernel quotient (\cref{prop:limit-kernel}). For a prime $p$ and
$2\le k\le p+2$ the family $(\Cy p^n)_{n\in\N}$, killed by $m=p^2$, satisfies $\USI{p^2}k$, while
$\Ab k(\Lm{p^2})$ fails.

Jamneshan, Shalom and Tao give a Host--Kra $\F_2^\omega$-system of order $5$ that is not Abramov of
order $5$ \cite{JSTFive}, and deduce from their Theorems~1.5 and~1.6 that Conjecture~1.2 fails for
$p=2$, $k=5$ \cite[p.~5]{JSTFive}; for $\F_2^\omega$ and $k=5$ they state the existence of a system of
order at most $5$ that is not Abramov of order at most $5$ and is a factor of one that is
\cite[Proposition~1.9(vii), p.~8]{JSTTowers}. \Cref{thm:C} constructs such factor maps by a direct
ergodic construction, in a Haar coset of a shift on finite patterns (\cref{lem:haar-coset,thm:shift}).

\paragraph{Formal verification.} The Lean~4 proofs, with Mathlib, are in two batches of the repository
\cite{clarelab2026math}, published by the author, and in two paper projects. Batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0182}{\texttt{B0182}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) contains
\cref{thm:B,thm:C,cor:D} as the results \texttt{R0469}, \texttt{R0470} and \texttt{R0467} and, for
countable $\Gamma$, the equivalence of \cref{thm:A}(a) with its criterion and with \cref{thm:A}(c) as
\texttt{R0468}. Batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0223}{\texttt{B0223}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) contains
\cref{thm:A}, \cref{thm:stability-gap}, \cref{thm:descent} and \cref{thm:quotient-failure} as the
results \texttt{R0608}, \texttt{R0605}, \texttt{R0606} and \texttt{R0607}. Further corollaries and refinements are proved from the batch results in the two paper
projects \href{https://github.com/yifen9/math/tree/main/papers/P0066/lean}{\texttt{papers/P0066/lean}},
which requires \texttt{B0182}, and
\href{https://github.com/yifen9/math/tree/main/papers/P0066/lean-stability}{\texttt{papers/P0066/lean-stability}},
which requires \texttt{B0223}, of \cite{li2026math}: the examples and the statements of this
introduction outside the lettered results, the remarks after \cref{def:systems,def:recovery} and the
model after \cref{prop:model}, \cref{lem:surjections}(c)--(e), \cref{prop:obstruction}(a), \cref{prop:limit-kernel}(b), \cref{lem:lift-failure},
\cref{cor:factors,cor:quotient-test,cor:descent-dichotomy,cor:centred-test,cor:probability}
and the further statements of \cref{sec:range}, the corollaries in \cref{sec:stability}, and steps of several proofs. \Cref{app:lean} identifies the
batch and paper-project declarations used for the numbered statements.

\section{Definitions and reductions}\label{sec:defs}

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$, and $a\tm b=\max(a-b,0)$ for $a,b\in\N$. For $s\in\N$ we put
$\nset s=\{0,\dots,s-1\}$. All groups are additive and abelian; a group $G$ is \emph{killed} by $m$
if $mg=0$ for all $g\in G$. For $m\ge1$ let $\Cy m=\Z/m\Z$, let $\rep[m]{a}\in\{0,\dots,m-1\}$ be the
least nonnegative representative of $a\in\Cy m$, written $\rep{a}$ where $m$ is clear, and let
$\Lm m=\Cy m^{(\N)}$ be the group of finitely supported sequences in $\Cy m$. For a group $G$ and a
prime $p$, $\prim Gp=\{g\in G:p^ng=0\text{ for some }n\in\N\}$ and $\pim Gp=\{pg:g\in\prim Gp\}$. We
write $\T=\R/\Z$, $\e(t)=\exp(2\pi it)$ for $t\in\T$, $\cj z=\bar z$, and $\cj^j$ for the $j$-th
iterate of $\cj$. Expectations $\Ex_{x\in A}$ over finite sets are normalised averages.

The vertex set $\{0,1\}^{\nset s}$ of the $s$-dimensional cube is identified with the set $\cube s$ of
subsets of $\nset s$, the vertex $v$ with $\{i:v_i=1\}$; $\vo=\emptyset$ and $\vone=\nset s$. For
$h\in G^s$ and $S\subseteq\nset s$ we put $h_S=\sum_{i\in S}h_i$.

We fix a universe of sets, whose members we call \emph{small}. In \cref{thm:A,thm:C} the acting
groups, the spaces and all witnesses are small; in \cref{thm:B} the index set and the groups are
small; in \cref{cor:D} the groups of the family $\TG m$ are small while its index set is not. Where a
definition or statement requires smallness, it says so. The integral of a function that is not integrable
is $0$, and a measure $\mu$ on a set with a $\sigma$-algebra is evaluated on every subset $A$ as
$\mu(A)=\inf\{\mu(B):B\text{ measurable},\ A\subseteq B\}$. Two extrema of real numbers follow a
convention: the infimum defining $\Bs s$ in \cref{def:systems}(c) is $0$ if its set is not bounded
below, and the supremum defining $\dstar d$ in \cref{thm:stability-gap} is $0$ if its set is empty or
not bounded above.

\subsection{Cubes, systems and order}\label{sec:defs-systems}

\begin{definition}\label{def:finite}
Let $V$ and $G$ be groups and $d,s\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $P\colon V\to G$, $h\in V^s$ and $x\in V$ put
$\dif hP(x)=\sum_{S\subseteq\nset s}(-1)^{s-\card S}P(x+h_S)$. The map $P$ is a \emph{polynomial of
degree at most $d$} if $\dif hP(x)=0$ for all $h\in V^{d+1}$ and $x\in V$.
\item For finite $V$ and $f\colon V\to\C$ put
\[
\Gav s(f)=\Ex_{x\in V}\Ex_{h\in V^s}\prod_{S\subseteq\nset s}\cj^{\card S}f(x+h_S),\qquad
\unorm fs=\abs{\Gav s(f)}^{2^{-s}}.
\]
\end{enumerate}
\end{definition}

\begin{definition}\label{def:systems}
Let $\Gamma$ be a group acting on a set $X$ by $(\gamma,x)\mapsto T_\gamma x$, let $X$ carry a
$\sigma$-algebra and let $\mu$ be a measure on $X$.
\begin{enumerate}[label=(\alph*)]
\item $(X,\mu)$ is a \emph{standard Borel $\Gamma$-system} if $X$ is a standard Borel space, $\mu$ is
a probability measure, and for every $\gamma$ the map $T_\gamma$ is measurable and
$(T_\gamma)_*\mu=\mu$. It is a \emph{countably generated $\Gamma$-system} if the same holds with
\enquote{the $\sigma$-algebra of $X$ is countably generated} in place of \enquote{$X$ is a standard
Borel space}.
\item The action is \emph{ergodic} for $\mu$ if every measurable $B\subseteq X$ such that
$T_\gamma^{-1}B$ and $B$ agree $\mu$-almost everywhere for every $\gamma$ has $\mu(B)=0$ or
$\mu(X\setminus B)=0$.
\item For a finite subgroup $H\le\Gamma$, $s\in\N$ and $f\colon X\to\C$ put
\[
\cav s(H,f)=\Re\Ex_{h\in H^s}\int\prod_{S\subseteq\nset s}\cj^{\card S}f(T_{h_S}x)\,d\mu(x),
\qquad
\Bs s(f)=\inf_H\cav s(H,f),
\]
the infimum over all finite subgroups $H$ of $\Gamma$, the zero subgroup included.
\item The action has \emph{order at most $k$} if every $f\colon X\to\C$ possessing an essentially
bounded measurable representative and satisfying $\Bs{k+1}(f)=0$ vanishes $\mu$-almost everywhere.
\item A \emph{polynomial of degree at most $k$} of the action is a measurable $P\colon X\to\T$ such
that for every $\gamma\in\Gamma^{k+1}$, for $\mu$-almost every $x$,
$\sum_{S\subseteq\nset{k+1}}(-1)^{k+1-\card S}P(T_{\gamma_S}x)=0$.
\item The action is \emph{Abramov of order at most $k$} if for every $f\in L^2(\mu)$ and every real
$\epsilon>0$ there are $n\in\N$, $c_0,\dots,c_{n-1}\in\C$ and polynomials $P_0,\dots,P_{n-1}$ of
degree at most $k$ of the action with $\nrm{f-\sum_{i<n}c_i\,\e\circ P_i}_{L^2(\mu)}<\epsilon$.
\end{enumerate}
\end{definition}

If zero is the only finite subgroup of $\Gamma$, every action of $\Gamma$ by measurable maps preserving a probability
measure $\mu$ has order at most $k$ for every $k$, since then $\Bs{k+1}(f)=\int\abs f^{2^{k+1}}d\mu$ for every essentially bounded $f$.

\begin{definition}\label{def:abramov}
Let $\Gamma$ be a small group and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\Ab k(\Gamma)$ holds if for every small set $X$ with a $\sigma$-algebra, an action of $\Gamma$
and a measure $\mu$ such that $(X,\mu)$ is a countably generated $\Gamma$-system, ergodic and of order
at most $k$, the action is Abramov of order at most $k$. $\AbB k(\Gamma)$ is defined in the same way
with standard Borel $\Gamma$-systems in place of countably generated ones.
\item For $K\subseteq\Gamma$, $\NAb k(\Gamma,K)$ holds if there are small sets $X,Y$ with
$\sigma$-algebras and actions of $\Gamma$, measures $\mu$ on $X$ and $\nu$ on $Y$, and a map
$\pi\colon Y\to X$ such that $(X,\mu)$ and $(Y,\nu)$ are standard Borel $\Gamma$-systems; $X$ is
ergodic, of order at most $k$ and not Abramov of order at most $k$; $Y$ is ergodic, Abramov of order
at most $k$ and of order at most $k$; $\pi$ is measurable, $\pi_*\nu=\mu$ and
$\pi(T_\gamma y)=T_\gamma\pi(y)$ for all $\gamma\in\Gamma$ and $y\in Y$; and $T_\gamma x=x$ and
$T_\gamma y=y$ for all $\gamma\in K$, $x\in X$ and $y\in Y$. A map $\pi$ with the three properties
listed for it is a \emph{factor map}; it need not be onto.
\item A finite measure $\mu$ on a set $X$ with a $\sigma$-algebra has \emph{separable measure
algebra} if there is a countable family $\mathcal D$ of measurable subsets of $X$ such that for
every measurable $B\subseteq X$ and every real $\epsilon>0$ some $D\in\mathcal D$ has
$\mu(B\triangle D)<\epsilon$. $\AbS k(\Gamma)$ holds if for every small set $X$ with a
$\sigma$-algebra, an action of $\Gamma$ and a measure $\mu$ such that $\mu$ is a probability measure
with separable measure algebra, every $T_\gamma$ is measurable and $(T_\gamma)_*\mu=\mu$, and the
action is ergodic for $\mu$ and of order at most $k$, the action is Abramov of order at most $k$.
\item $\Hfam\Gamma$ is the family of all finite subgroups $H$ of $\Gamma$, indexed by the set of these
subgroups, whose member at $H$ is $H$ with the group structure induced from $\Gamma$.
\item $\AdmG k(\Gamma)$ holds if $k\le1$, or for every prime $p$ such that $\prim\Gamma p$ is
infinite, the set $\pim\Gamma p$ is finite and $k\le p+2$.
\end{enumerate}
\end{definition}

For a measure $\mu$ on a set $X$ with a $\sigma$-algebra and $A,B\subseteq X$ put
$d_\mu(A,B)=\mu(A\triangle B)$. If $\Gamma$ acts on $X$ and $\mu(T_\gamma^{-1}B)=\mu(B)$ for every
$\gamma$ and every measurable $B$, then $d_\mu(T_\gamma^{-1}A,T_\gamma^{-1}B)=d_\mu(A,B)$ for every
$\gamma$ and all measurable $A,B$, since $T_\gamma^{-1}A\triangle T_\gamma^{-1}B=T_\gamma^{-1}(A\triangle B)$.

\subsection{Recovery from translates}\label{sec:defs-recovery}

For a finite group $G$, $m\ge1$, $M\in\N$, $h\in G^M$, $f\colon G\to\C$ and $x\in G$ let
\[
\Wt hf(x)=\Big(f\big(x+\textstyle\sum_{t\in\nset M}\rep{a_t}h_t\big)\Big)_{a\in\Cy m^M}\in\C^{\Cy m^M},
\]
where $\C^{\Cy m^M}$ carries the Euclidean norm $\nrm z=(\sum_a\abs{z_a}^2)^{1/2}$.

\begin{definition}\label{def:recovery}
Let $m\ge1$, $k\in\N$ and let $(G_i)_{i\in I}$ be a family of finite groups, $I$ any set.
\begin{enumerate}[label=(\alph*)]
\item $\USI mk(G_\bullet)$ holds if for every real $\eta>0$ and every $\epsilon\colon\N\to\R$ with
$\epsilon(j)>0$ for all $j$ there is $M\in\N$ with $M\ge1$ such that for every $i\in I$ and every
$f\colon G_i\to\C$ with $\abs{f(x)}\le1$ for all $x$ and $\eta\le\unorm f{k+1}$ there is a set
$H\subseteq G_i^M$ with $\card H\ge\card{G_i}^M/2$ such that for every $h\in H$ there are
$j\in\N$ with $1\le j\le M$, a polynomial $P\colon G_i\to\T$ of degree at most $k$ and an
$M$-Lipschitz map $F\colon\C^{\Cy m^M}\to\C$ with $\abs{F(z)}\le1$ for all $z$,
\[
1/j\le\big\lvert\Ex_{x\in G_i}f(x)\,\overline{\e(P(x))}\big\rvert
\quad\text{and}\quad
\Ex_{x\in G_i}\abs{\e(P(x))-F(\Wt hf(x))}<\epsilon(j).
\]
The left side of the last inequality is the \emph{mean absolute error} of $F$.
\item $\SI mk(G_\bullet)$ is defined as $\USI mk(G_\bullet)$ with three changes: $\epsilon$ is in
addition required to be nonincreasing, the conditions $M\ge1$ and $\abs{F(z)}\le1$ are omitted, and
the last inequality is $\le\epsilon(j)$.
\item $\TG m$ is the family indexed by the set of all small finite groups $G$ killed by $m$, each
given with its group structure and its enumeration, whose member at $G$ is $G$.
\item $\adm(m,k)$ holds if $k\le1$, or $m$ is squarefree and $k\le p+2$ for every prime $p$ dividing $m$.
\end{enumerate}
\end{definition}

If $(G_i)_{i\in I}$ is a small family of small finite groups killed by $m$ and the right
side of the equivalence in \cref{thm:B} holds, then for every $\eta>0$ there is $M\ge1$ such that
for every $i\in I$ every $f\colon G_i\to\C$ with $\abs f\le1$ and $\unorm f{k+1}\ge\eta$ has a polynomial $P$ of degree
at most $k$ with $\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/M$. Indeed apply $\USI mk(G_\bullet)$ with
$\epsilon=1$; $H$ is nonempty as $\card H\ge\card{G_i}^M/2$, and $j\le M$.

\subsection{Standard facts}\label{sec:defs-facts}

An \emph{exhaustion} of $\Gamma$ is a sequence $E_0\le E_1\le\dots$ of finite subgroups with union
$\Gamma$.

\begin{proposition}\label{lem:facts}
Let $\Gamma$ act on $X$ with a $\sigma$-algebra and a measure $\mu$ such that every $T_\gamma$ is
measurable and $(T_\gamma)_*\mu=\mu$, let $f\colon X\to\C$ be measurable, and suppose there is
$C\in\R$ with $\abs{f(x)}\le C$ for every $x\in X$.
\begin{enumerate}[label=(\alph*)]
\item If $\mu$ is finite, $s\ge1$ and $H\le K$ are finite subgroups, then
$0\le\cav s(K,f)\le\cav s(H,f)$.
\item If $\mu$ is finite, $(E_n)$ is an exhaustion and $s\ge1$, then $\cav s(E_n,f)\to\Bs s(f)$ and
$\Ex_{a\in E_n}\Bs s\big(f\cdot\overline{f\circ T_a}\big)\to\Bs{s+1}(f)$.
\item If $\mu$ is a probability measure, $H$ is finite and $P$ is a polynomial of degree at most
$k$ of the action, then $\abs{\int f\,\overline{\e\circ P}\,d\mu}^{2^{k+1}}\le\cav{k+1}(H,f)$.
\item If $\mu$ is a probability measure and the action is Abramov of order at most $k$, it has
order at most $k$.
\item If $\Gamma$ acts on a set $Y$ with a $\sigma$-algebra and a measure $\nu$, and $\pi\colon Y\to X$
is measurable with $\pi_*\nu=\mu$ and $\pi(T_\gamma y)=T_\gamma\pi(y)$ for all $\gamma,y$, then order
at most $k$ of the action on $(Y,\nu)$ implies order at most $k$ on $(X,\mu)$.
\end{enumerate}
\end{proposition}
\begin{proof}
The clauses are proved in batch \texttt{B0182} of \cite{clarelab2026math}. For (a), let each direction
range over its own finite subgroup; with all but one fixed, the average over the remaining subgroup is
the squared $L^2$-norm of its average of the product on the lower face, which decreases as the subgroup
grows, the averaging operators being orthogonal projections onto nested subspaces; enlarge the
subgroups one at a time.
\end{proof}

\subsection{Primary arithmetic}\label{sec:defs-primary}

\begin{lemma}\label{lem:surjections}
Let $p$ be a prime, $m\ge1$, $v$ the exponent of $p$ in $m$ and $\Gamma$ a group killed by $m$.
\begin{enumerate}[label=(\alph*)]
\item If $\prim\Gamma p$ is infinite, there is a surjective homomorphism $\Gamma\to\Lm p$.
\item If $\pim\Gamma p$ is infinite, there is a surjective homomorphism $\Gamma\to\Lm{p^2}$.
\item If $\Gamma$ is finite, $N\in\N$ and $p^{v(N\tm1)}<\card{\prim\Gamma p}$, there is a surjective
homomorphism $\Gamma\to\Cy p^N$.
\item If $\Gamma$ is finite, $v\ge1$, $N\in\N$ and $p^{(v-1)(N\tm1)}<\card{\pim\Gamma p}$, there is a
surjective homomorphism $\Gamma\to\Cy{p^2}^N$.
\item Let $u,N\ge1$ and $G=\Cy{p^u}^{N-1}$. Then $G$ is killed by $p^u$,
$\card{\prim Gp}=p^{u(N-1)}$, $\card{\pim Gp}=p^{(u-1)(N-1)}$, and no homomorphism $G\to\Cy p^N$ and
no homomorphism $G\to\Cy{p^2}^N$ is surjective.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $T$ meet every coset of $p\Gamma$. Writing $g=\sum_{j<v}p^jt_j+p^vy$ with $t_j\in T$, two elements
of $\prim\Gamma p$ with equal lists $(t_j)$ differ by an element of $p^v\Gamma$; it is killed by
$m/p^v$, which is prime to $p$, and by a power of $p$, hence it is $0$; so $\card{\prim\Gamma p}\le\card T^v$. In (a) and (c), with $T$
representing $\Gamma/p\Gamma$, the $\F_p$-dimension of $\Gamma/p\Gamma$ is infinite, resp.\ at least $N$,
and the coordinates at countably many, resp.\ $N$, basis vectors map $\Gamma$ onto $\Lm p$, resp.\
$\Cy p^N$. In (b) and (d) the bound for $p\Gamma$, killed by $m$, resp.\ $m/p$, with $T\subseteq p\Gamma$
representing $U=p(\Gamma/p^2\Gamma)$, gives $U$ infinite dimension, resp.\ dimension at least $N$, as
$\pim\Gamma p\subseteq\prim{(p\Gamma)}p$. For basis vectors $px_i+p^2\Gamma$ of $U$, $i\in I=\N$, resp.\
$\nset N$, a relation $\sum_ia_ix_i\in p^2\Gamma$ forces $p^2\mid a_i$, so $\Cy{p^2}^{(I)}$ embeds in
$\Gamma/p^2\Gamma$; it is an injective $\Z/p^2\Z$-module by Baer's criterion, and a retraction composed
with $\Gamma\to\Gamma/p^2\Gamma$ is onto.

(e) Here $\prim Gp=G$, and $\pim Gp=(p\Cy{p^u})^{N-1}$ has $p^{(u-1)(N-1)}$ elements. A surjective
homomorphism $G\to\Cy p^N$ would factor through $G/pG$, of order $p^{N-1}<p^N$; composing a surjective
homomorphism $G\to\Cy{p^2}^N$ with reduction modulo $p$ would give one.
\end{proof}

\subsection{Passing to quotients}\label{sec:reduce}

\begin{proposition}\label{lem:reduction-facts}\label{lem:quotient}
Let $k\in\N$, let $\Gamma$ act on $X$ with a $\sigma$-algebra and a measure $\mu$ such that every $T_\gamma$ is
measurable and $(T_\gamma)_*\mu=\mu$, let $f\colon X\to\C$ be measurable, and suppose there is
$C\in\R$ with $\abs{f(x)}\le C$ for every $x\in X$.
\begin{enumerate}[label=(\alph*)]
\item If $\Gamma$ is small and countable, then $\Ab k(\Gamma)\Leftrightarrow\AbB k(\Gamma)$.
\item If $\Gamma$ is countable with an exhaustion and $(X,\mu)$ is an ergodic standard Borel
$\Gamma$-system of order at most $0$, it is Abramov of order at most $0$.
\item If the $\sigma$-algebra of $X$ is countably generated, $\mu$ is a probability measure, $\Gamma$
has an exhaustion and the action is ergodic of order at most $1$, it is Abramov of order at most $1$.
\item If $\mu$ is a probability measure, the action is ergodic, $\Gamma$ has an exhaustion and
$\Bs2(f)>0$, then $\int f\,\overline{\e\circ P}\,d\mu\ne0$ for some polynomial $P$ of degree at most
$1$ of the action.
\item If $G$ is a small finite group and $k\ge1$, then $\AbB k(G)$.
\item Let $\mu$ be a probability measure, $\Gamma$ have an exhaustion $(E_n)$, a group $\Gamma'$ act
on $X$ by measurable maps $T'_\delta$ preserving $\mu$, and $q\colon\Gamma\to\Gamma'$ be a surjective
homomorphism with $T'_{q(\gamma)}=T_\gamma$ almost everywhere for each $\gamma$. Then $\Bs{k+1}(f)$ is
the same for $\Gamma$ and $\Gamma'$, and if the action of $\Gamma$ has order at most
$k$, so has that of $\Gamma'$.
\end{enumerate}
\end{proposition}
\begin{proof}
Clauses (a) to (e) are proved in batch \texttt{B0182} of \cite{clarelab2026math}. For (a), the
indicators of countably many generators, read along orbits, code a countably generated system as a
standard Borel system on $(\R^\N)^\Gamma$ with the shift.
(f) For finite $H\le\Gamma$, $h\mapsto(q(h_i))_i$ is a surjective homomorphism $H^s\to q(H)^s$, so
its fibres have equal size, and $T_{h_S}=T'_{q(h)_S}$ almost everywhere for all $S$; thus
$\cav s(H,f)=\cav s(q(H),f)$. As $(q(E_n))$ is an exhaustion of $\Gamma'$, \cref{lem:facts}(b) gives
the identity. For order, replace a function with an essentially bounded measurable representative by
a bounded measurable function equal to it almost everywhere.
\end{proof}

\begin{corollary}\label{cor:quotient-test}
Let $k\ge2$.
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ be a small group killed by some integer $m\ge1$. Then $\Ab k(\Gamma)$ fails if and
only if there is a prime $p$ such that $\Gamma$ has a surjective homomorphism onto $\Lm{p^2}$, or
$p+3\le k$ and $\Gamma$ has a surjective homomorphism onto $\Lm p$.
\item Let $m\ge1$ and let $(G_i)_{i\in I}$ be a family of small finite groups killed by $m$, with $I$
small. Then $\USI mk(G_\bullet)$ fails if and only if there are a prime $p$ and $q\in\N$ with $q=p^2$
or ($q=p$ and $p+3\le k$) such that for every $N\in\N$ some $G_i$ has a surjective homomorphism onto
$\Cy q^N$.
\end{enumerate}
\end{corollary}
\begin{proof}
Negating \cref{thm:A}(a) (resp.\ \cref{thm:B}) gives a prime $p$ with $\prim\Gamma p$ infinite and
$\pim\Gamma p$ infinite (resp.\ the $\card{\pim{(G_i)}p}$ unbounded), or $p+2<k$ and $\prim\Gamma p$
infinite (resp.\ the $\card{\prim{(G_i)}p}$ unbounded), and \cref{lem:surjections} gives the
quotients: parts (b) and (a) for $\Gamma$, and for the family part (d) with cardinality above
$p^{(v-1)(N\tm1)}$ for the images under multiplication by $p$ and part (c) with cardinality above
$p^{v(N\tm1)}$ for the primary parts, $v$ the exponent of $p$ in $m$. Conversely, in (a) the
surjection $\psi$ gives $\NAb k(\Gamma,\ker\psi)$ by \cref{thm:C}, with $r=2$, or $r=1$ and
$k\ge p+3$, hence $\NAb k(\Gamma,\emptyset)$; so $\AdmG k(\Gamma)$ fails by \cref{thm:A}(c), and
$\Ab k(\Gamma)$ by \cref{thm:A}(a). In (b),
\cref{prop:obstruction}(b) with the square family for $(q,a,b)=(p^2,1,k-1)$ or the field family for
$(p,2,k-p-1)$ excludes $\SI mk$, hence $\USI mk$ by \cref{thm:recovery}(a).
\end{proof}

\section{From conditional laws to a compact model}\label{sec:model}

We prove \cref{prop:model} along the route of Candela and Szegedy for cubic
couplings: conditional
independence of simplicial sets \cite[Theorem~3.8]{CSCubic}, the tricube projection
\cite[Lemma~3.19]{CSCubic}, complete dependence of the rooted factor coupling
\cite[Proposition~4.9]{CSCubic}, uniqueness of completion \cite[Proposition~4.13 and
Corollary~4.14]{CSCubic}, and the equivariant nilspace model \cite[Theorems~4.5 and~5.11]{CSCubic}.

\subsection{Nilspaces and the compact model}\label{sec:defs-nilspaces}

\begin{definition}\label{def:nilspace}
A \emph{cube structure} on a set $X$ is a family of sets $C^n(X)\subseteq X^{\{0,1\}^{\nset n}}$,
$n\in\N$. A map $f\colon X\to Y$ between sets with cube structures is a \emph{morphism} if
$f\circ c\in C^n(Y)$ for all $n$ and $c\in C^n(X)$. For a group $A$ and $k\in\N$, $\Dcube kA$ is the
cube structure on $A$ whose $n$-cubes are the maps $v\mapsto\sum_{S\subseteq v}a_S$ with
$a\colon\cube n\to A$ and $a_S=0$ whenever $\card S>k$. A map $\phi\colon\{0,1\}^{\nset m}\to
\{0,1\}^{\nset n}$ is a \emph{discrete cube morphism} if there are $A\in\Z^{\nset n\times\nset m}$ and
$t\in\Z^{\nset n}$ with $\phi(v)_i=t_i+\sum_jA_{ij}v_j$ for all $v$ and $i$. A \emph{nilspace} is a
set $X$ with a cube structure such that
\begin{enumerate}[label=(\roman*)]
\item $c\circ\phi\in C^m(X)$ for all $c\in C^n(X)$ and discrete cube morphisms $\phi$;
\item $C^1(X)=X^{\{0,1\}}$;
\item for every $n$ and every $c\colon\{0,1\}^{\nset{n+1}}\to X$ such that
$w\mapsto c(w\text{ with }0\text{ inserted at }i)$ lies in $C^n(X)$ for every $i\in\nset{n+1}$, there is
$c'\in C^{n+1}(X)$ with $c'(v)=c(v)$ for all $v\ne\vone$.
\end{enumerate}
A nilspace has \emph{step at most $k$} if any two elements of $C^{k+1}(X)$ that agree at every
$v\ne\vone$ are equal. For $p\ge1$ it is \emph{$p$-homogeneous} if for every $n$ and every morphism
$f\colon\Dcube1{\Z^n}\to X$ the map $x\mapsto f((\rep{x_i})_i)$ is a morphism
$\Dcube1{\Cy p^n}\to X$; it is \emph{weakly $p$-homogeneous in dimension $n$} if every $c\in C^n(X)$
has a morphism $f\colon\Dcube1{\Cy p^n}\to X$ with $f(v\bmod p)=c(v)$ for all $v\in\{0,1\}^{\nset n}$,
and \emph{weakly $p$-homogeneous} if this holds in every dimension.
\end{definition}

\begin{definition}\label{def:auxiliary}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A map $\alpha\colon X\to X$ on a nilspace is a \emph{translation of height one} if for every $n$
and $c\in C^n(X)$ the map on $\{0,1\}^{\{\ast\}\sqcup\nset n}$ with value $\alpha(c(w))$ at $v$ if
$v_\ast=1$ and $c(w)$ otherwise, $w$ the restriction of $v$ to $\nset n$, becomes an element of
$C^{n+1}(X)$ under some bijection between $\nset{n+1}$ and $\{\ast\}\sqcup\nset n$.
\item For a group $\Gamma$ and a set $Z$, the \emph{shift action} of $\Gamma$ on $Z^\Gamma$ is
$(T_\gamma z)(\delta)=z(\delta+\gamma)$.
\item For a measure $\nu$ on a measurable space $\Omega$ and a $\sigma$-algebra $\mathcal A$ on
$\Omega$, the \emph{relative completion} of $\mathcal A$ for $\nu$ consists of the sets
$s\subseteq\Omega$ that agree $\nu$-almost everywhere with a set in $\mathcal A$.
\end{enumerate}
\end{definition}

For a group $\Gamma$ acting on a topological space $Z$, $H\le\Gamma$ and $n\in\N$, the
\emph{dynamical cubes} $C^n_H(Z)$ form the closure in $Z^{\{0,1\}^{\nset n}}$ of the maps
$v\mapsto T_{a+h_v}z$ with $z\in Z$, $a\in H$, $h\in H^n$; $C^n(Z)=C^n_\Gamma(Z)$.
The set $\overline{Hz}$ is the closure of $\{T_hz:h\in H\}$. A cube structure on a topological space has
\emph{closed cubes} if every $C^n$ is closed. The cube measure $\mu^{[n]}$ is that of
\cref{lem:cube-measure} below, and $\pi\circ c$ denotes $v\mapsto\pi(c(v))$.

\begin{proposition}\label{prop:model}
Let $\Gamma$ be a group and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\Gamma$ is countable with an exhaustion and $(X,\mu)$ is a standard Borel $\Gamma$-system of order at most $k$, there are a compact metrisable space $Z$ on which $\Gamma$ acts by continuous maps and
measurable $\pi\colon X\to Z$, $\sigma\colon Z\to X$ with $\sigma\circ\pi=\id$ almost everywhere,
$\pi\circ T_\gamma=T_\gamma\circ\pi$ almost everywhere for each $\gamma$, and $\supp\pi_*\mu=Z$. If
the action is ergodic, two elements of the support of the image of $\mu^{[k+1]}$ under
$c\mapsto\pi\circ c$ that agree at every $v\ne\vone$ are equal.
\item If $\Gamma$ is countable, $(X,\mu)$ is a standard Borel $\Gamma$-system, $Z$ is as in (a) and $\pi\colon X\to Z$ is measurable, equivariant almost everywhere for each $\gamma$, with $\supp\pi_*\mu=Z$, then the image of $\mu^{[n]}$ under $c\mapsto\pi\circ c$
has support $C^n(Z)$ for every $n$, and if the action is ergodic, $\overline{\Gamma z}=Z$ for some $z$.
\item Let $Z$ be a compact Hausdorff space on which $\Gamma$ acts by continuous maps. If some orbit
is dense and two elements of $C^{k+1}(Z)$ that agree at every $v\ne\vone$ are equal, then
$(C^n(Z))_n$ is a nilspace of step at most $k$ with closed cubes on which every $T_\gamma$ is a
translation of height one. If $(C^n(Z))_n$ is a nilspace of step at most $k$, $H\le\Gamma$ and
$z\in Z$, then $(C^n_H(\overline{Hz}))_n$ is a nilspace of step at most $k$, and if $\Gamma$ and $Z$
are small, $y\in\overline{Hz}$ implies $z\in\overline{Hy}$.
\end{enumerate}
\end{proposition}

If in (a) the action is moreover ergodic, then for $Z=Z_{k+1}$ of \cref{prop:corner-laws} there are
$\pi,\sigma$ as in (a) such that $(C^n(Z))_n$ is a nilspace of step at most $k$ with closed cubes on
which every $T_\gamma$ is a translation of height one; with $\pi,\sigma$, $Z$ is the \emph{model} of
$(X,\mu)$.
For $d\ge1$ and minimal topological dynamical systems on compact metric spaces, being of order at
most $d$ is equivalent to the dynamical cubes forming an ergodic nilspace of order at most $d$
\cite[Theorem~7.14, p.~24]{GGYRegional}, and dynamical cubes of minimal distal systems are fibrant
\cite[Theorem~7.10, p.~22]{GGYRegional}.

\begin{proposition}\label{prop:finite-quotients}
Let $k\in\N$ and $X$ a compact Hausdorff space with a nilspace structure of step at most $k$ with
closed cubes.
\begin{enumerate}[label=(\alph*)]
\item If $X$ is weakly $m$-homogeneous for some $m\ge1$, it is totally disconnected.
\item If $X$ is totally disconnected, then for every equivalence relation on $X$ with open classes
there are a finite nilspace $Y$ of step at most $k$ and a locally constant $\psi\colon X\to Y$ with
$C^n(Y)=\{\psi\circ c:c\in C^n(X)\}$ for all $n$ such that $\psi(x)=\psi(y)$ implies $x\sim y$.
\item If $X$ is small, totally disconnected and $p$-homogeneous, $p$ prime, then for $x\ne y$ there
are a small finite $p$-homogeneous nilspace $Y$ of step at most $k$ and a locally constant morphism
$\psi\colon X\to Y$ with $\psi(x)\ne\psi(y)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Induct on $k$. If $X=\emptyset$, the assertions are immediate, with the empty nilspace as quotient
in (b); at step zero a nonempty nilspace is a singleton. For $k\ge1$ let $\pi\colon X\to X_{k-1}$ be the
factor map onto the factor of step at most $k-1$, compact Hausdorff with closed cubes and totally
disconnected if $X$ is, and $A$ the top structure group, a compact group that $\tau\mapsto\tau+x$ maps
homeomorphically onto the fibre of $x$.

(a) Weak $m$-homogeneity in dimension $k$ gives $mA=0$, and in a compact abelian group killed by $m$
every $a\ne0$ lies outside an open subgroup, so $A$ is totally disconnected. A connected subset of $X$
projects to a point by induction, so it lies in one fibre and is a point.

(b) The elements of $A$ preserving every class form an open subgroup $B$; trivialising the bundle
modulo $B$ on a finite clopen partition of the base gives a section of $\pi$ with locally constant
fibre coordinate $\delta\colon X\to A/B$, and $\delta\circ c_1-\delta\circ c_2\in C^n(\Dcube k{A/B})$
for $n$-cubes $c_1,c_2$ with $\pi\circ c_1=\pi\circ c_2$. For $n\le k+1$ the pairs of $n$-cubes with
$\delta\circ c_1-\delta\circ c_2\notin C^n(\Dcube k{A/B})$ form a compact set, $\delta$ being locally
constant and the cubes closed, and their projections differ at some vertex, so by compactness one
finite clopen partition of $X_{k-1}$ separates them there; another puts points of equal part and equal
$\delta$ in one class. The induction hypothesis for the common refinement gives $\psi'\colon X_{k-1}\to Y'$; put
$\psi=(\psi'\circ\pi,\delta)$ with the image cubes, the degree condition passing to all $n$ by
restriction to faces. Over any prescribed base cube the possible vertical coordinates therefore lie in
a coset of $C^n(\Dcube k{A/B})$, and every element of it occurs: lift the coefficients of a vertical
cube of degree $k$ arbitrarily to $A$ and add the result to a fixed lift of the base cube. Complete a
corner first in the base and then in this coset; in dimension $k+1$ both completions are unique.

(c) Apply (b) to a clopen set containing $x$ but not $y$ and its complement; $\psi$ is a morphism, the
cubes of $Y$ being images. At step at most $k$, $p$-homogeneity is weak $p$-homogeneity in
dimension $k$ (\texttt{homogeneousStepNilspaces}), and a $k$-cube $\psi\circ c$ of $Y$, $c\in C^k(X)$,
extends to $\Dcube1{\Cy p^k}$ through an extension of $c$ given by homogeneity of $X$.
\end{proof}

For a countable discrete abelian group killed by $m$ and an ergodic system of order $k\ge1$ on a
standard Lebesgue space, Jamneshan, Shalom and Tao show that the structure groups are killed by $m$,
so that the system is totally disconnected \cite[Theorem~1.4, p.~8]{JSTDisconnected}.

\subsection{Cube measures}\label{sec:model-cubes}

We say that $(\Gamma,X,\mu)$ satisfies the \emph{standing hypotheses} if $\Gamma$ is countable with
an exhaustion $(E_n)$ and $(X,\mu)$ is a standard Borel $\Gamma$-system. For a finite set $W$,
$S\subseteq W$ and a $\sigma$-algebra $\mathcal A$ of measurable subsets of $X$, $\mathcal A_S$ is
the $\sigma$-algebra on $X^W$ generated by the coordinates $c\mapsto c_v$, $v\in S$, each with
$\mathcal A$, and $\mathcal X_S$ the same with all measurable sets. $\Gamma$ acts on $X^{\cube s}$
diagonally, and $\mathcal I_s$ consists of the measurable $B\subseteq X^{\cube s}$ with
$T_\gamma^{-1}B=B$ for all $\gamma$. For a probability $\lambda$ on a standard Borel space $\Omega$ and
a $\sigma$-algebra $\mathcal I$ of measurable sets, the \emph{relative square}
$\lambda\times_{\mathcal I}\lambda$ is $\int\kappa_\omega\otimes\kappa_\omega\,d\lambda(\omega)$, $\kappa$
the conditional kernel of $\lambda$ given $\mathcal I$. For vertices, $v\le w$ means $v\subseteq w$, $\card v$ is the \emph{weight} of $v$, and
$\cube s^*=\cube s\setminus\{\vo\}$. The vertices of $\cube{2n}$ are written as pairs $(a,b)$ of
subsets of $\nset n$, with $L(v)=(v,\emptyset)$ and $R(v)=(\emptyset,v)$. A map $\phi\colon\cube m\to\cube s$ is \emph{affine} if for
every $i\in\nset s$ the function $\omega\mapsto[i\in\phi(\omega)]$ is constant, or equal to
$\omega\mapsto[j\in\omega]$ or to $\omega\mapsto[j\notin\omega]$ for some $j\in\nset m$.

\begin{lemma}\label{lem:cube-measure}
Let a group $\Gamma$ act on a standard Borel space $X$ and let $\mu$ be a probability on $X$. Let
$\mu^{[0]}$ be the image of $\mu$ under $x\mapsto(x)\in X^{\cube 0}$ and, for $s\in\N$, let
$\mu^{[s+1]}$ be the image of $\mu^{[s]}\times_{\mathcal I_s}\mu^{[s]}$ under the join
$(c,c')\mapsto c''$, where $c''_v=c_v$ if $s\notin v$ and $c''_v=c'_{v\setminus\{s\}}$ if $s\in v$.
Let $s\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every $v\in\cube s$ the law of $c_v$ under $\mu^{[s]}$ is $\mu$, and the laws of
$(c_v)_{v\in\cube s}$ and of $(c_{v\cup\{s\}})_{v\in\cube s}$ under $\mu^{[s+1]}$ are $\mu^{[s]}$.
\item If $g_v\colon X\to\C$ is measurable with $\abs{g_v}\le1$ for $v\in\cube{s+1}$, then
\[
\int\prod_{v\in\cube{s+1}}g_v(c_v)\,d\mu^{[s+1]}(c)=\int\Ex(G_0\mid\mathcal I_s)\,
\Ex(G_1\mid\mathcal I_s)\,d\mu^{[s]},
\]
where $G_0(c)=\prod_{v\in\cube s}g_v(c_v)$, $G_1(c)=\prod_{v\in\cube s}g_{v\cup\{s\}}(c_v)$ and the
conditional expectations are taken under $\mu^{[s]}$.
\item If every $T_\gamma$ is measurable and preserves $\mu$, then $\mu^{[s]}$ is invariant under the
diagonal action.
\item If $(\Gamma,X,\mu)$ satisfies the standing hypotheses and $f\colon X\to\C$ is measurable with
$\abs f\le1$, then $\Re\int\prod_{v\in\cube{s+1}}\cj^{\card v}f(c_v)\,d\mu^{[s+1]}(c)=\Bs{s+1}(f)$.
\item If the action is ergodic, $\mu^{[1]}$ is the image of $\mu^{[0]}\otimes\mu^{[0]}$ under the
join.
\end{enumerate}
\end{lemma}
\begin{proof}
A relative square has marginals $\lambda$ and integrates $F\otimes G$ to
$\int\Ex(F\mid\mathcal I)\Ex(G\mid\mathcal I)\,d\lambda$ and, $\Ex(\cdot\mid\mathcal I_s)$
commuting with the diagonal action, is diagonally invariant; this gives (a)--(c). (d) For
$G(c)=\prod_{v\in\cube s}\cj^{\card v}f(c_v)$ the integral is $\nrm{\Ex(G\mid\mathcal I_s)}_2^2$ by
(b), and by the mean ergodic theorem, $\Gamma$ being countable, it is the limit of
$\Ex_{h\in E_n}\int G\,\overline{G\circ T_h}\,d\mu^{[s]}$, the same integral for
$f\cdot\overline{f\circ T_h}$, whose real part is $\cav1(E_n,f)$ for $s=0$ and, by induction,
$\Bs s(f\cdot\overline{f\circ T_h})$ for $s\ge1$; the two limits of \cref{lem:facts}(b) give
$\Bs{s+1}(f)$. For (e), $\mathcal I_0$ is trivial modulo $\mu$.
\end{proof}

\begin{lemma}\label{lem:cube-symmetry}
Let $(\Gamma,X,\mu)$ satisfy the standing hypotheses and let $m,s\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $i\in\nset s$ the reflection $c\mapsto(c_{v\triangle\{i\}})_v$ preserves $\mu^{[s]}$, and
this holds for every action of a group on a standard Borel space and every probability $\mu$. For
$i\in\nset s$, $\gamma\in\Gamma$ and $\beta\in\{0,1\}$ the side translation mapping $c$ to
$v\mapsto T_\gamma c_v$ if $[i\in v]=\beta$ and $v\mapsto c_v$ otherwise preserves $\mu^{[s]}$, and this
holds whenever every $T_\gamma$ is measurable and preserves $\mu$. For every permutation $\tau$ of
$\nset s$ the map $c\mapsto(c_{\tau(v)})_v$ preserves $\mu^{[s]}$.
\item If $\phi\colon\cube m\to\cube s$ is affine and injective, the image of $\mu^{[s]}$ under
$c\mapsto c\circ\phi$ is $\mu^{[m]}$.
\item If $H_1,H_2\subseteq\cube s$ are downsets, then $\mathcal X_{H_1}$ and $\mathcal X_{H_2}$ are
conditionally independent given $\mathcal X_{H_1\cap H_2}$ under $\mu^{[s]}$.
\item If $s\ge1$ and $g_v\colon X\to\C$ is measurable with $\abs{g_v}\le1$ for $v\in\cube s$, then
$\abs{\int\prod_vg_v(c_v)\,d\mu^{[s]}(c)}^{2^s}\le\Bs s(g_\vo)$.
\item For every $\mathcal X_{\cube s^*}$-measurable $g\colon X^{\cube s}\to\R$ integrable for
$\mu^{[s]}$, the conditional expectation $\Ex(g\mid\mathcal X_{\{\vo\}})$ under $\mu^{[s]}$ agrees
almost everywhere with an $\mathcal X_{\cube s^*}$-measurable function.
\item Let $\iota\colon\{0,1,2\}^{\nset s}\to\cube{2s}$ send $t$ to the vertex
$\{i:t_i=1\}\cup\{s+i:t_i=2\}$. For permutations $\tau_0,\dots,\tau_{s-1}$ of $\{0,1,2\}$, the image
of $\mu^{[2s]}$ under $c\mapsto c\circ\iota$ is invariant under $c\mapsto\big(c_{(\tau_i(t_i))_i}\big)_t$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Reflections and side translations pass through the relative square. For the transposition of the
last two coordinates, \cref{lem:cube-measure}(b) twice writes integrals as double limits
over $(H,K)=(E_i,E_j)$ of the parallelogram averages
$A_{H,K}(a,b,c,d)=\Ex_{h\in H,h'\in K}\int a\,(b\circ T_{h'})(c\circ T_h)(d\circ T_{h+h'})\,d\lambda$.
For $H\le H'$ and $\Delta=A_{H,K}-A_{H',K}$, Cauchy--Schwarz for the orthogonal projection given by
the difference of the two averaging projections gives
\[
\abs{\Delta(a,b,c,d)}^2\le\abs{\Delta(a,b,\bar a,\bar b)}\,\abs{\Delta(\bar c,\bar d,c,d)},
\]
and likewise with the middle vertices interchanged. The diagonal averages
$A_{H,K}(a,\bar a,\bar a,a)$ are nonnegative and decreasing in each subgroup (\cref{lem:facts}(a)),
hence jointly convergent, so by the two estimates all averages are jointly Cauchy and the two iterated
limits, the two sides of the symmetry, agree. Other transpositions follow by induction on $s$ through the relative square.
(b) An injective affine map composes permutations, reflections, face inclusions
(\cref{lem:cube-measure}(a)) and duplications of a coordinate, and \cref{lem:cube-measure}(b) for
products of one function at each of the two diagonal positions gives the opposite diagonal coordinates
of the last two relative squares the law of the preceding one.
(c) Call a set of vertices \emph{good} if any two downsets contained in it are conditionally
independent given their intersection; by induction on $\card H$ every downset $H$ is good, which gives
(c) for $H=H_1\cup H_2$. Splitting at the last coordinate: for $T$ in the lower face, the averaging
operators preserve the coordinate algebra of $T$, so the relative-square formula makes the lower face
conditionally independent of the two copies of $T$ given its lower copy. By the union rule
\texttt{hasCondIndepSubsets\_union} (batch \texttt{B0182}), in a lattice of index sets such as the
downsets, two good members $A,B$ conditionally independent given $A\cap B$ have a good union. For
principal $H=\{w:w\le v\}$, two downsets in $H$ either include one equal to $H$ or have a union
properly inside $H$, covered by induction. A nonempty non-principal $H$ is, for some coordinate $i$,
the union of the proper downsets $C=H\cap\{v:i\notin v\}$ and $B=\{v\in H:v\triangle\{i\}\in H\}$;
moving $i$ to the last coordinate by (a), $B$ consists of the two copies of $C\cap B$, so the splitting
makes $C$ and $B$ conditionally independent given $C\cap B$, and the union rule applies.
(d) Double the face through $\vo$ $s$ times by Cauchy--Schwarz and apply \cref{lem:cube-measure}(d).
(f) The corners $00,10,01$ of the last two directions integrate products to the symmetric
$\int\prod_{i<3}\Ex(g_i\mid\mathcal I)$ (\cref{lem:cube-measure}(b) twice); move positions by (a).
(e) Let $s\ge1$. By (b) and the exchange of the symbols $0$ and $2$ as in (f), the sets $A=\{(v,\nset s\setminus v)\}$ and
$B=\{(\emptyset,\nset s\setminus v)\}$ carry copies of $\mu^{[s]}$ forming the two faces through their
common origin $o'=(\emptyset,\nset s)$, so by (c) a function read on $A\setminus\{o'\}$ has the same
conditional expectation given $B$ as given $o'$, and (c) for the downset $D=\{(a,b):b\ne\nset s\}$,
with $D\cap B=B\setminus\{o'\}$, makes it measurable on $B\setminus\{o'\}$: this is (e) on the copy $B$.
\end{proof}

\subsection{Vertex algebras and conditional laws}\label{sec:model-laws}

For $d\in\N$ let $\Fsig d$ be the family of measurable $A\subseteq X$ such that
$\{c:c_\vo\in A\}$ agrees $\mu^{[d+1]}$-almost everywhere with a set in $\mathcal X_{\cube{d+1}^*}$;
it is a $\sigma$-algebra. For $n\in\N$ let $K_n(x)$ be the conditional law of
$(c_v)_{v\in\cube n^*}$ given $c_\vo=x$ under $\mu^{[n]}$, a Markov kernel from $X$ to
$X^{\cube n^*}$, of which we fix a version.

\begin{lemma}\label{lem:vertex}
\begin{enumerate}[label=(\alph*)]
\item $\Fsig d\subseteq\Fsig{d+1}$ for every $d\in\N$, every action of a group on a standard Borel
space $X$ and every probability $\mu$ on $X$.
\end{enumerate}
Let $(\Gamma,X,\mu)$ satisfy the standing hypotheses and $d,n\in\N$.
\begin{enumerate}[label=(\alph*),resume]
\item For bounded measurable $f\colon X\to\R$,
$\Ex(f(c_\vo)\mid\mathcal X_{\cube{d+1}^*})=\Ex(f\mid\Fsig d)(c_\vo)$ $\mu^{[d+1]}$-almost everywhere.
\item Let $v\in\cube n$ with $\card v=d+1$ and $a\colon X\to[0,1]$ measurable. Then
$\Ex(a\mid\Fsig d)(c_v)$ agrees $\mu^{[n]}$-almost everywhere with an
$(\Fsig d)_{\{w:w<v\}}$-measurable function, and for every downset $S\subseteq\cube n$ with $v\notin
S$ and $\{w:w<v\}\subseteq S$, $\Ex(a(c_v)\mid\mathcal X_S)=\Ex(a\mid\Fsig d)(c_v)$ almost everywhere.
\item Let $S\subseteq\cube n$ be a downset and $u\in S$ with $\card w\le d+1$ for all $w\in S$ with
$u\le w$. For every $\mathcal X_{\{u\}}$-measurable $f\colon X^{\cube n}\to\R$ integrable for
$\mu^{[n]}$, $\Ex\big(f\mid(\Fsig d)_{\{u\}}\vee\mathcal X_{S\setminus\{u\}}\big)
=\Ex\big(f\mid(\Fsig d)_{\{u\}}\big)$ almost everywhere.
\item If the action has order at most $k$, there is a measurable $F\colon X^{\cube{k+1}^*}\to X$ with
$F((c_v)_{v\ne\vo})=c_\vo$ for $\mu^{[k+1]}$-almost every $c$, and a measurable map $r$ to $X$ from
the measures on $X^{\cube{k+1}^*}$, with the $\sigma$-algebra generated by the evaluations
$\nu\mapsto\nu(B)$ at measurable $B$, such that $r(K_{k+1}(x))=x$ for $\mu$-almost every $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Restrict along a face. (b) The projections onto $\mathcal X_{\{\vo\}}$ and
$\mathcal X_{\cube{d+1}^*}$ commute by \cref{lem:cube-symmetry}(e), with common range on functions of
$c_\vo$ that of $\Fsig d$. (c) On the principal face below $v$ (\cref{lem:cube-symmetry}(b)), reflected so that $v$ becomes the
origin, (b) gives $\Ex(a(c_v)\mid\mathcal X_{\{w:w<v\}})=\Ex(a\mid\Fsig d)(c_v)$, and downset
independence (\cref{lem:cube-symmetry}(c)) passes from $\{w:w<v\}$ to $S$. As on that face the conditional expectation of a function of one vertex given the others is its
$\Fsig d$-projection (reflection and (b)), replacing the factors of products one at a time by their
projections shows that $\Ex(a\mid\Fsig d)(c_v)$ is $(\Fsig d)_{\{w:w<v\}}$-measurable. (d) If $u$ is maximal in $S$, either $S=\{u\}=\{\vo\}$, or, with $e=\card u-1\le d$, (c) at $e$
makes the conditional law of the coordinate at $u$ given the others of $S$ depend only on its
$\Fsig e$-factor, hence, as $\Fsig e\subseteq\Fsig d\subseteq\mathcal X$, only on $(\Fsig d)_{\{u\}}$. Otherwise remove a maximal
$w>u$ from $S$, with $e=\card w-1\le d$: by (c) and (a) the conditional expectation of an indicator at
$w$ given $\mathcal X_{S\setminus\{w\}}$ is $(\Fsig e)_{\{x:x<w\}}$-measurable, hence measurable for
$(\Fsig d)_{\{u\}}\vee\mathcal X_{S\setminus\{u,w\}}$, so the conditional expectation in (d) is
unchanged; iterate.
(e) For a Borel embedding $a\colon X\to[0,1]$ and $b=\Ex(a\mid\Fsig k)$, (b) gives
$\Bs{k+1}(a-b)=0$, so $a=b$ almost everywhere by order; invert $a$ on its range. As $F$ pushes
$K_{k+1}(x)$ to $\delta_x$ for almost every $x$, $r$ is a left inverse of $x\mapsto\delta_x$ composed
with this push-forward.
\end{proof}

Fix a countable sequence $(A_i)_{i\in\N}$ of measurable sets generating the measurable sets of $X$
and put $A_t=\bigcap_{i\in t}A_i$ for finite $t\subseteq\N$, so $A_\emptyset=X$. For $n\in\N$ let
$R_n$ be the set of pairs $(\gamma,t)$ with $\gamma\in\Gamma$ and $t$ a map from $\cube n^*$ to the
finite subsets of $\N$, define $\zeta_n\colon X\to[0,1]^{R_n}$ by
$\zeta_n(x)(\gamma,t)=K_n(T_\gamma x)\big(\prod_{v\in\cube n^*}A_{t_v}\big)$, let $Z_n$ be the support
of $(\zeta_n)_*\mu$, and let $\Gamma$ act on $[0,1]^{R_n}$ by $(T_\gamma\zeta)(\delta,t)=
\zeta(\delta+\gamma,t)$. For an injective affine $\phi\colon\cube m\to\cube n$ with $\phi(\vo)=\vo$
let $e\colon\cube m^*\to\cube n^*$ be its restriction and $p_e\colon[0,1]^{R_n}\to[0,1]^{R_m}$,
$p_e(\zeta)(\gamma,t)=\zeta(\gamma,t')$, where $t'_{e(v)}=t_v$ and $t'_w=\emptyset$ for $w\notin e(\cube
m^*)$.

\begin{proposition}\label{prop:corner-laws}
Let $(\Gamma,X,\mu)$ satisfy the standing hypotheses and $m,n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $Z_n$ is compact, and $T_\gamma Z_n\subseteq Z_n$ and $T_\gamma$ is continuous on $Z_n$ for
every $\gamma$.
\item If the action has order at most $k$, there are measurable $\pi\colon X\to Z_{k+1}$ and
$\sigma\colon Z_{k+1}\to X$ with $\sigma(\pi x)=x$ and $\pi(x)=\zeta_{k+1}(x)$ for almost every $x$,
$\pi(T_\gamma x)=T_\gamma\pi(x)$ for almost every $x$ for each $\gamma$, and $\supp\pi_*\mu=Z_{k+1}$.
\item For $\phi$ and $e$ as above, $p_e(Z_n)=Z_m$.
\end{enumerate}
Suppose moreover that the action is ergodic.
\begin{enumerate}[label=(\alph*),resume]
\item For every $z\in Z_n$ there is exactly one probability $\rho_z$ on $X^{\cube n^*}$ whose
coordinates all have law $\mu$ and with $\rho_z\big(\prod_vT_\gamma^{-1}A_{t_v}\big)=z(\gamma,t)$ for
all $(\gamma,t)\in R_n$.
\item The map $z\mapsto\rho_z$ is injective on $Z_n$; for measurable $B_v\subseteq X$ the map
$z\mapsto\rho_z(\prod_vB_v)$ is continuous on $Z_n$; and if $\pi\colon X\to Z_n$ agrees almost
everywhere with $\zeta_n$, then $\rho_{\pi(x)}=K_n(x)$ for almost every $x$.
\end{enumerate}
\end{proposition}
\begin{proof}
Invariance of the cube law (\cref{lem:cube-measure}(c)) and uniqueness of disintegration give
$K_n(T_\gamma x)=(T_\gamma^{\times\cube n^*})_*K_n(x)$ off one null set for all $\gamma$; hence $\zeta_n(x)(\gamma,t)=K_n(x)\big(\prod_vT_\gamma^{-1}A_{t_v}\big)$ and
$\zeta_n(T_\gamma x)=T_\gamma\zeta_n(x)$ almost everywhere. (a) $Z_n$ is closed, and
$T_\gamma$ permutes coordinates and maps $Z_n$ into itself, as $\zeta_n$ is equivariant almost everywhere and $\mu$ invariant. (b) By \cref{lem:vertex}(e), $x$ is almost everywhere a
measurable function of $K_{k+1}(x)$, hence of $\zeta_{k+1}(x)$; modify $\zeta_{k+1}$ on a null set.
(c) By \cref{lem:cube-symmetry}(b), $p_e\circ\zeta_n=\zeta_m$ almost everywhere, and $p_e$ is
continuous. (d) Embed $X$, with Borel image, into a compact Boolean product by a countable separating
family of measurable sets containing all $T_\gamma^{-1}A_i$; the couplings with all marginals the image of
$\mu$ form a compact set, each charging only the product of the Borel images, and the rectangles are
clopen, so the rectangle values of couplings with marginals $\mu$ form a compact subset of
$[0,1]^{R_n}$. By ergodicity and the two-vertex marginals
(\cref{lem:cube-measure}(e), \cref{lem:cube-symmetry}(b)), $K_n(x)$ has marginals $\mu$ for almost
every $x$, so $Z_n$ lies in that compact set, which is existence; the rectangles with $\gamma=0$
generate, which is uniqueness. (e) The rectangle values give injectivity. For a further
rectangle $\prod_vB_v$ the compact set of values of the enlarged family maps continuously and, by
uniqueness, bijectively onto the old one, so the added coordinate is continuous; the last assertion is
the formula for $\zeta_n$.
\end{proof}

\begin{proposition}\label{prop:corner-transport}
Let $(\Gamma,X,\mu)$ satisfy the standing hypotheses with an ergodic action, let $d,m,n\in\N$ and
let $\rho_z$, $z\in Z_n$, be as in \cref{prop:corner-laws}(d).
\begin{enumerate}[label=(\alph*)]
\item If $\iota\colon\cube m\to\cube n^*$ is injective and affine as a map into $\cube n$, the image
of $\rho_z$ under $c\mapsto c\circ\iota$ is $\mu^{[m]}$ for every $z\in Z_n$.
\item If $S,T\subseteq\cube n$ are downsets with $S\cap T=\{\vo\}$, then $\mathcal X_{S\setminus\{\vo\}}$
and $\mathcal X_{T\setminus\{\vo\}}$ are independent under every $\rho_z$.
\item Let $u\in\cube n^*$, $S\subseteq\cube n$ a downset with $u\in S$ and $\card w\le d+1$ for all
$w\in S$ with $u\le w$, and $f\colon X\to\R$ measurable and integrable with $\Ex(f\mid\Fsig d)=0$.
Then $\Ex_{\rho_z}\big(f(c_u)\mid\mathcal X_{S\setminus\{\vo,u\}}\big)=0$ $\rho_z$-almost everywhere
for every $z\in Z_n$.
\item For $\phi$ and $e$ as above and $z\in Z_n$ there is $y\in Z_m$ such that the image of $\rho_z$
under $c\mapsto c\circ e$ is $\rho_y$.
\end{enumerate}
\end{proposition}
\begin{proof}
We prove (a) to (c) for $\rho_{\zeta_n(x)}=K_n(x)$, almost every $x$; they extend to all $z\in Z_n$ by
continuity on rectangles, full support (\cref{prop:corner-laws}(e)) and the generating-class theorem. (a) An injective affine cube avoiding the origin has a coordinate
identically one, or two complementary coordinates; translating the indicated side, resp.\ both, by
$T_\gamma$ (\cref{lem:cube-symmetry}(a)) and then all vertices by $T_\gamma^{-1}$ moves the origin and
fixes the embedded cube, so its conditional law given $c_\vo$ is invariant, hence constant by
ergodicity, and equal to $\mu^{[m]}$ by \cref{lem:cube-symmetry}(b). (b) This is
\cref{lem:cube-symmetry}(c). (c) For almost every $x$ this is \cref{lem:vertex}(d); in the extension
the integral of $f(c_u)$ over a rectangle is continuous in $z$ for simple $f$, hence for integrable
$f$, every $\rho_z$ having marginals $\mu$. (d) Take $y=p_e(z)$ and use \cref{prop:corner-laws}(c).
\end{proof}

\subsection{Uniqueness on the support}\label{sec:model-support}

\begin{lemma}\label{lem:corner-dependence}
Let $(\Gamma,X,\mu)$ satisfy the standing hypotheses with an ergodic action, let $k\in\N$,
$z\in Z_{k+1}$ and $u\in\cube{k+1}^*$. Then every set of $(\Fsig k)_{\{u\}}$ lies in the relative
completion for $\rho_z$ of $(\Fsig k)_{\cube{k+1}^*\setminus\{u\}}$.
\end{lemma}
\begin{proof}
Strong induction on $k$. For $k=0$, $\Fsig0$ is trivial modulo $\mu$ by ergodicity and
\cref{lem:cube-measure}(e), so the assertion holds as $\rho_z$ has marginals $\mu$. Let $k\ge1$, $n=k+1$, and take $y\in Z_{2n}$ with $p_L(y)=z$ (\cref{prop:corner-laws}(c)), so
$\rho_y$ restricts to $\rho_z$ on $L(\cube n^*)$ (\cref{prop:corner-transport}(d), and the uniqueness in \cref{prop:corner-laws}(d)). Fix $i\in u$ and put
$T=L(\cube n^*)\cup R(\cube n^*)$, $w=L(u)$ and $S=T\cup\{(a,b)\ne\vo:i\notin a,\ \card a+\card b<n\}$.
As the coordinates of $\rho_y$ omit the origin, \cref{prop:corner-transport}(b),(c) are applied below
with the origin adjoined and then deleted from the coordinate algebras. First, the $\Fsig k$-coordinate at $w$ is measurable, modulo $\rho_y$, for the $\Fsig k$-coordinates
at $S\setminus\{w\}$: on an injective affine $n$-cube avoiding $\vo$ the $\Fsig k$-coordinate
at each vertex is determined by the others (\cref{prop:corner-transport}(a),
and \cref{lem:vertex}(c) at the top after a reflection), and for $j\in s\subseteq\nset n$ the cube
$v\mapsto(v\cap s,(v\setminus s)\cup(\{j\}\setminus v))$ has top $(s,\nset n\setminus s)$, its vertex
$\nset n\setminus\{j\}$ is the top for $s\setminus\{j\}$, and its other vertices have weight $<n$; this
yields the tops for $s\not\ni i$ from $R(\vone)$, and then, at the vertex $u$ of the cube for
$s=\nset n$, $j=i$, the coordinate at $w$.

Now remove the vertices of $S\setminus T$ in decreasing order. A maximal $x\in S\setminus T$ has
weight $d+1\le k$, does not dominate $w$, its left block omitting $i$, and is dominated by no element
of $T$, both its blocks being nonempty: the weight hypothesis of \cref{prop:corner-transport}(c). By the
induction hypothesis on the principal face below $x$ (\cref{prop:corner-transport}(d)) its
$\Fsig d$-coordinate is measurable modulo null sets for those at its strict predecessors, all retained;
with \cref{prop:corner-transport}(c) and $\Fsig d\subseteq\Fsig k$ (\cref{lem:vertex}(a)), the conditional
expectation of an indicator at $x$ given the other coordinates is measurable for the retained $\Fsig k$-coordinates
other than $w$, and testing against products eliminates $x$. Iterating leaves
$T\setminus\{w\}$, and \cref{prop:corner-transport}(b) removes $R(\cube n^*)$.
\end{proof}

\begin{proposition}\label{prop:support-uniqueness}
Let $(\Gamma,X,\mu)$ satisfy the standing hypotheses with an ergodic action, let $n\in\N$ and let
$\pi\colon X\to Z_n$ be measurable with $\pi(x)=\zeta_n(x)$ for almost every $x$. If $c,c'$ lie in the
support of the image of $\mu^{[n]}$ under $c\mapsto\pi\circ c$ and $c_v=c'_v$ for every
$v\ne\vone$, then $c=c'$.
\end{proposition}
\begin{proof}
Let $I=\{(a,b):a\ne\emptyset\}$. Under $\mu^{[2n]}$ the right face $y=(c_{R(b)})_b$ has law
$\mu^{[n]}$ (\cref{lem:cube-symmetry}(b)), and $\kappa(y)$ is the conditional law of $(c_w)_{w\in I}$
given $y$.

Step 1. Let $W$ be the support of the law, for $y$ distributed by $\mu^{[n]}$, of the pair of
$\pi\circ y$ and the values of $\kappa(y)$ on the rectangles $\prod_{w\in I}A_{t_w}$; it is compact, with first projection the support of the image of $\mu^{[n]}$ under $y\mapsto\pi\circ y$.
Each $c_w$, $w\in I$, is independent of the right face (\cref{lem:cube-symmetry}(a),(c),
ergodicity), so $\kappa(y)$ has marginals $\mu$ almost surely, and as in
\cref{prop:corner-laws}(d) every $\omega=(\xi,r)\in W$ determines a probability $\lambda_\omega$ on
$X^I$ with marginals $\mu$ and rectangle values $r$, continuous in $\omega$ on each rectangle and equal
to $\kappa(y)$ at the point of $y$.

Step 2. The section $s_w(v)=(v,w\setminus v)$, $w\in\cube n$, is an injective affine
map $\cube n\to\cube{2n}$ with $s_w(\emptyset)=R(w)$ whose image meets $R(\cube n)$ only in $R(w)$. A
permutation of the symbols $00,10,01$ at the positions of $w$ carries the faces $\{(v,\emptyset)\}$
and $\{(\emptyset,v)\}$ to image and right face, so these are conditionally independent over $R(w)$
(\cref{lem:cube-symmetry}(c),(f)). Hence $\kappa(y)$ maps to $K_n(y_w)=\rho_{\pi(y_w)}$
(\cref{prop:corner-laws}(e)) almost surely, and by continuity on rectangles, for all
$\omega=(\xi,r)\in W$ and $w$,
\[
\big(c\mapsto(c_{s_w(v)})_{v\in\cube n^*}\big)_*\lambda_\omega=\rho_{\xi_w}.
\]

For $j\in\N$ put
\[
\Dtri j=\{(a,b)\in I:a\cap b=\emptyset,\ \card a+\card b\le j\}.
\]
For $n=2$ the diagram shows the vertex $(a,b)$ of $\cube4$ in row $a$ and column $b$: $R$ marks the
right face, a vertex of $I$ with $a\cap b=\emptyset$ carries its weight, and $\times$ marks $a\cap b\ne\emptyset$. The thick dashed line is the image of
$s_{\nset2}$, and the thin dotted square is the transversal cube $t(v)=(v,\{0\}\setminus v)$ of
\cref{lem:corner-dependence} for $s=\nset2$, $j=0$.
\begin{center}
\begin{tikzpicture}[x=1.5cm,y=0.9cm]
\node at (0,3.8) {$\emptyset$}; \node at (1,3.8) {$\{0\}$};
\node at (2,3.8) {$\{1\}$}; \node at (3,3.8) {$\{0,1\}$};
\node at (-0.9,3) {$\emptyset$}; \node at (-0.9,2) {$\{0\}$};
\node at (-0.9,1) {$\{1\}$}; \node at (-0.9,0) {$\{0,1\}$};
\node at (-0.9,3.8) {$a\backslash b$};
\draw[dashed,line width=1.4pt] (3,3) -- (2,2) -- (1,1) -- (0,0);
\draw[dotted,line width=0.6pt] (1,3) -- (0,2) -- (0,0) -- (1,1) -- cycle;
\node[right,font=\scriptsize] at (3.25,3) {$s_{\nset2}(\emptyset)$};
\node[below,font=\scriptsize] at (0,-0.25) {$s_{\nset2}(\vone)=t(\vone)$};
\node[right,font=\scriptsize] at (1.2,2.75) {$t(\emptyset)$};
\node[fill=white,inner sep=1pt] at (0,3) {$\vo$};
\node[fill=white,inner sep=1pt] at (1,3) {$R$};
\node[fill=white,inner sep=1pt] at (2,3) {$R$};
\node[fill=white,inner sep=1pt] at (3,3) {$R$};
\node[fill=white,inner sep=1pt] at (0,2) {$1$};
\node[fill=white,inner sep=1pt] at (1,2) {$\times$};
\node[fill=white,inner sep=1pt] at (2,2) {$2$};
\node[fill=white,inner sep=1pt] at (3,2) {$\times$};
\node[fill=white,inner sep=1pt] at (0,1) {$1$};
\node[fill=white,inner sep=1pt] at (1,1) {$2$};
\node[fill=white,inner sep=1pt] at (2,1) {$\times$};
\node[fill=white,inner sep=1pt] at (3,1) {$\times$};
\node[fill=white,inner sep=1pt] at (0,0) {$2$};
\node[fill=white,inner sep=1pt] at (1,0) {$\times$};
\node[fill=white,inner sep=1pt] at (2,0) {$\times$};
\node[fill=white,inner sep=1pt] at (3,0) {$\times$};
\end{tikzpicture}
\end{center}

Step 3. Let $d\in\N$, $\omega\in W$, $u\in\Dtri{d+1}$,
$U\subseteq X$ measurable and $A\in\mathcal X_{\Dtri{d+1}\setminus\{u\}}$. Then
\[
\lambda_\omega(\{c_u\in U\}\cap A)=\int_A\mu(U\mid\Fsig d)(c_u)\,d\lambda_\omega(c).
\]
Indeed $S=R(\cube n)\cup\{w:\card w\le d+1\}$ is a downset containing $\Dtri{d+1}$ in which every
$w\ge u$ has $\card w\le d+1$, as $u\notin R(\cube n)$. \Cref{lem:vertex}(d)
for $\mu^{[2n]}$, conditioned on the right face and extended to all $\omega$ by continuity as in Step 2
(for a $[0,1]$-valued representative of $\mu(U\mid\Fsig d)$, approximated uniformly by simple
functions, all $\lambda_\omega$ having marginals $\mu$), gives
$\Ex_{\lambda_\omega}(f(c_u)\mid\mathcal X_{(S\cap I)\setminus\{u\}})=0$ for $f=\ind U-\mu(U\mid\Fsig d)$.
So if $\lambda_\omega$ and $\lambda_{\omega'}$ agree on $(\Fsig d)_{\Dtri{d+1}}$,
they agree on $\mathcal X_{\Dtri{d+1}}$: add the ordinary coordinates one at a time, replacing
$\ind U(c_u)$ in a rectangle by $\mu(U\mid\Fsig d)(c_u)$ under both measures.

Step 4. Let $\omega=(\xi,r)$, $\omega'=(\xi',r')\in W$ with $\xi_w=\xi'_w$ for $w\ne\vone$,
$\lambda=\lambda_\omega$ and $\lambda'=\lambda_{\omega'}$. Then $(\Fsig d)_{\Dtri{d+1}}$ lies in the relative
completion for $\lambda+\lambda'$ of $\mathcal X_{\Dtri d}$ for every $d$. Let $u=(a,b)\in\Dtri{d+1}$ with
$\card a+\card b=d+1$; we induct on $\card b$, and $b\ne\vone$ as $a\ne\emptyset$ and $a\cap b=\emptyset$.
For $\beta=a\cup b$, \cref{prop:corner-transport}(d) for the principal face of $\cube n$ onto
$\{t:t\subseteq\beta\}$ gives the image of $\rho_{\xi_b}$ as some $\rho_{y'}$, $y'\in Z_{d+1}$, and
\cref{lem:corner-dependence} in dimension $d+1$ puts the $\Fsig d$-coordinate at $a$ in the
$\rho_{y'}$-completion of those at the other nonempty $t\subseteq\beta$. By Step 2 with $w=b$,
$\rho_{\xi_b}=\rho_{\xi'_b}$ serving both $\lambda$ and $\lambda'$, the $\Fsig d$-coordinate at $u=s_b(a)$ lies
in the completion for $\lambda+\lambda'$ of those at $s_b(t)=(t,b\setminus t)$, $\emptyset\ne t\subseteq\beta$,
$t\ne a$. These lie in $I$, with disjoint blocks and weight $\card b+\card{t\setminus b}\le\card b+\card a$,
with equality only if $a\subseteq t$, and then $t\cap b\ne\emptyset$ and $\card{b\setminus t}<\card b$; so each lies in $\Dtri d$ or
has a smaller right block.

Step 5. By induction on $j$, $\lambda$ and $\lambda'$ agree on $\mathcal X_{\Dtri j}$: $\Dtri0=\emptyset$,
and agreement on $\mathcal X_{\Dtri d}$ extends to its completion for $\lambda+\lambda'$, hence to
$\mathcal X_{\Dtri{d+1}}$ by Steps 4 and 3. As $s_\vone(v)=(v,\nset n\setminus v)\in\Dtri n$ for $v\ne\emptyset$, Step 2 gives
$\rho_{\xi_\vone}=\rho_{\xi'_\vone}$, so $\xi_\vone=\xi'_\vone$ by \cref{prop:corner-laws}(e) and
$\xi=\xi'$. Step 1 provides such $\omega,\omega'$ with first components the $c,c'$ of the
statement, so $c=c'$.
\end{proof}

\begin{proof}[Proof of \cref{prop:model}]
(a) Take $Z=Z_{k+1}$ with $\pi,\sigma$ from \cref{prop:corner-laws}(a),(b); $Z$ is metrisable since
$R_{k+1}$ is countable, and uniqueness is \cref{prop:support-uniqueness} with $n=k+1$.

(b) Induct on $n$. For measurable $s,t\subseteq X^{\cube n}$, up to null sets
$\bigcup_{\gamma}T_\gamma^{-1}t=\{\Ex(\ind t\mid\mathcal I_n)>0\}$ (\cref{lem:cube-measure}(c),
$\Gamma$ countable), so the relative square gives $s\times t$ mass zero exactly when every
$s\cap T_\gamma^{-1}t$ is null. Applied to preimages under $c\mapsto\pi\circ c$ of a countable base of
open rectangles, with the equivariance of $\pi$, this makes the support in dimension $n+1$ the
closure of the joins of $c$ and $T_\gamma c$, $c$ in the support in dimension $n$, $\gamma\in\Gamma$,
that is $C^{n+1}(Z)$. Full support and ergodicity give a dense orbit.

(c) The axioms other than completion follow by substitution and closure. The pointwise closure $E^n$
of the arrays $(T_{a+h_v})_{v\in\cube n}$, $a\in\Gamma$, $h\in\Gamma^n$, is a compact right-topological
semigroup under composition at each vertex, mapping $C^n(Z)$ into itself. For an idempotent $e\in E^n$
and $w\in\cube n$, the arrays equal to $e_w$ on the face $\{v:v_i=0\}$ of $\cube{k+1}$ and to the
identity elsewhere, applied for $i=0,\dots,k$ to the constant cube at $x$, give a cube equal to $x$ at
$\vone$ and to $e_wx$ elsewhere, so $e_wx=x$ by uniqueness of completion. So every idempotent is the
identity, and every $f\in E^n$ has a left inverse, as $E^nf$ contains one. Fix $z$ with dense
orbit and a corner $c$ of dimension $n+1$. A left inverse of an element of $E^n$ carrying the constant
cube at $z$ to a lower face $\{v:v_i=0\}$ of $c$ gives, with coordinate $i$ forgotten, $g\in E^{n+1}$
with $g_v(c_v)=z$ whenever $v_i=0$. To keep a treated face $\{v_j=0\}$, replace $g$ by $rg$ with $r$ a
left inverse of $g\circ P_j$, where $P_jv$ is $v$ with coordinate $j$ set to $0$; $rg$ is the identity
on $\{v_j=0\}$ and still sends the current face to $z$. In the correction $g\leftarrow rg$ every earlier
face on which $g$ is the identity is kept, as $g\circ P_j$, hence $r$, is the identity there; so
successive corrections give $f\in E^{n+1}$ with $f_v(c_v)=z$ for $v\ne\vone$, and a left inverse of $f$
applied to the constant cube at $z$ agrees with $c$ off $\vone$. The same argument applies to the cubes
of $\overline{Hz}$, which lie in $C^n(Z)$, and in dimension zero gives $z\in\overline{Hy}$ for
$y\in\overline{Hz}$.
\end{proof}

\section{Sufficiency: prime fields and cyclic extensions}\label{sec:cyclic}

\subsection{Prime fields and coprime sums}

For a group $V$ acting on a topological space $Y$ and $d\in\N$, $\Pol d$ is the set of locally
constant $Q\colon Y\to\T$ such that $v\mapsto Q(T_vy)$ is a polynomial of degree at most $d$ on $V$
for every $y\in Y$. For a subgroup $K$ of the acting group, an event $A$ is \emph{$K$-invariant} if
it is measurable and $T_\gamma^{-1}A=A$ almost everywhere for $\gamma\in K$.

\begin{lemma}\label{lem:approx}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For any action of $\Gamma$ on a set $X$ with a countably generated $\sigma$-algebra and a
probability measure $\mu$: if every bounded measurable $u\colon X\to\C$ with
$\int u\,\overline{\e\circ P}\,d\mu=0$ for all polynomials $P$ of degree at most $k$ of the action
vanishes almost everywhere, the action is Abramov of order at most $k$.
\item Let $\mu$ be a probability measure on $X$, $\mathcal P$ a set of measurable maps $X\to\T$ that
contains $0$ and is closed under subtraction, $u\colon X\to\C$ bounded measurable with
$\int u\,\overline{\e\circ Q}\,d\mu=0$ for all $Q\in\mathcal P$, and $\mathcal G$ a family of
measurable sets such that every measurable set agrees almost everywhere with a set of the
$\sigma$-algebra generated by $\mathcal G$, and for all $A\in\mathcal G$ and $\epsilon>0$ there are
$n\in\N$, $c\in\C^n$ and $R_0,\dots,R_{n-1}\in\mathcal P$ with
$\nrm{\ind A-\sum_ic_i\,\e\circ R_i}_{L^2(\mu)}<\epsilon$. Then $u=0$ almost everywhere.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) As the $\sigma$-algebra is countably generated, the phases of countably many polynomials $P_n$ of degree at most $k$
of the action are dense among all such phases. For bounded measurable $g$, which suffice, and
$\Phi=(P_n)_n\colon X\to\T^\N$, $g$ minus a bounded version of $\Ex(g\mid\Phi)$ is orthogonal to every
phase, hence $0$, and by the Stone--Weierstrass theorem the characters of $\T^\N$, which pull back to
phases of polynomials of degree at most $k$, span a dense subspace of $L^2(\Phi_*\mu)$.
(b) The measurable $B$ with $\int_Bu\,\overline{\e\circ Q}\,d\mu=0$ for all $Q\in\mathcal P$ form a
$\lambda$-system containing $X$, closed under intersection with each $A\in\mathcal G$ by the
approximation of $\ind A$, as $\mathcal P$ is closed under subtraction. By the $\pi$-$\lambda$ theorem it contains the $\sigma$-algebra
generated by $\mathcal G$, hence every measurable set up to a null set, and $Q=0$ gives $u=0$ almost
everywhere.
\end{proof}

\begin{lemma}\label{lem:invariant-event}
Let $k\in\N$, let $\Gamma$ be a group, $(X,\mu)$ an ergodic standard Borel $\Gamma$-system of order
at most $k$, $K\le\Gamma$ and $A\subseteq X$ a $K$-invariant event. Suppose that
\begin{enumerate}[label=(\alph*)]
\item there are a countable group $\Gamma'$ and an injective homomorphism $\iota\colon\Gamma'\to\Gamma$
with $\Gamma=\iota(\Gamma')+K$ such that every ergodic standard Borel $\Gamma'$-system of order at most
$k$ on $\R^{\Gamma'}$, with the product $\sigma$-algebra and the shift action, is Abramov of order at most $k$; or
\item $\Gamma$ and $X$ are small, $\Gamma$ is countable, $m\Gamma=0$ for some $m\ge1$, and $\AbB k(\Gamma/K)$ holds.
\end{enumerate}
Then for every $\epsilon>0$ there are $n\in\N$, $c\in\C^n$ and polynomials $R_0,\dots,R_{n-1}$ of
degree at most $k$ of the action with $\nrm{\ind A-\sum_ic_i\,\e\circ R_i}_{L^2(\mu)}<\epsilon$.
\end{lemma}
\begin{proof}
In case (b) put $\Gamma'=\Gamma$ and $\iota=\id$. The map
$\pi(x)=(\ind A(T_{\iota(a)}x))_{a\in\Gamma'}$ into $\R^{\Gamma'}$ with the shift action
(\cref{def:auxiliary}(b)) is measurable, satisfies $\pi(T_{\iota(b)}x)=T_b\pi(x)$ and, as $A$ is
$K$-invariant and $\Gamma'$ countable, $\pi(T_\delta x)=\pi(x)$ almost everywhere for $\delta\in K$.
So $\nu=\pi_*\mu$ is a standard Borel $\Gamma'$-system, ergodic since the preimage of a
$\Gamma'$-invariant set is $\Gamma$-invariant, and of order at most $k$: for bounded measurable $g$ and
finite $H\le\Gamma'$, $\cav s(\iota(H),g\circ\pi)$ for $\mu$ equals $\cav s(H,g)$ for $\nu$, so $0\le\Bs{k+1}(g\circ\pi)\le\Bs{k+1}(g)$ by
\cref{lem:facts}(a), and $\Bs{k+1}(g)=0$ forces $g=0$ $\nu$-almost everywhere. A polynomial $Q$ of
degree at most $k$ for $\nu$ gives one, $Q\circ\pi$, for $\mu$, as $\pi(T_{\gamma_S}x)=T_{a_S}\pi(x)$
almost everywhere when $\gamma_l=\iota(a_l)+\delta_l$ with $\delta_l\in K$.

In case (a), $\nu$ is Abramov of order at most $k$ by hypothesis. In case (b), $\Gamma$ has an
exhaustion (the subgroups generated by initial segments of an enumeration) and $K$ fixes $\nu$-almost
every point; letting $\Gamma/K$ act through representatives on the conull invariant set of these
points, and trivially elsewhere, gives an ergodic system of order at most $k$
(\cref{lem:reduction-facts}(f)), Abramov by $\AbB k(\Gamma/K)$, whose polynomials are polynomials for
$\Gamma$, as $T_{\gamma+K}=T_\gamma$ almost everywhere. In both cases an approximation of the indicator
of $\{y:y_0=1\}$ in $L^2(\nu)$ composed with $\pi$ approximates $\ind A$.
\end{proof}

\begin{proposition}\label{prop:elementary}
Let $k\in\N$ and let $\Gamma$ be a small group.
\begin{enumerate}[label=(\alph*)]
\item If $\Gamma$ is countable, $p$ is a prime, $p\Gamma=0$ and $k\le p+2$, then $\AbB k(\Gamma)$.
\item Let $Z$ be a small compact Hausdorff space on which $\Gamma$ acts by continuous maps such that
$(C^n(Z))_n$ is a nilspace of step at most $k$, $p$ a prime with $k\le p+2$, $H\le\Gamma$ with
$pH=0$, and $z\in Z$. For $x\ne y$ in $\overline{Hz}$ some $Q\in\Pol k$ for $H$ acting on
$\overline{Hz}$ has $Q(x)\ne Q(y)$.
\item If $\Gamma$ is countable and $m\Gamma=0$ for some $m\ge1$, $\Gamma=H+K$ with $aH=bK=0$ for coprime $a,b\ge1$, and
$\AbB k(H)$, $\AbB k(K)$ hold, then $\AbB k(\Gamma)$.
\item Let $k\ge2$, and let $\AbB k(G)$ hold for every prime $p$, $r\ge2$ with $k\le p+2$ and small
countable infinite $G$ with $p^rG=0$ and $pG$ finite. Then $\AbB k(G)$ holds for every small countable
$G$ killed by some $m\ge1$ such that $\pim Gp$ is finite and $k\le p+2$ for each prime $p$ with
$\prim Gp$ infinite.
\end{enumerate}
\end{proposition}
\begin{proof}
A countable group killed by some $m\ge1$ has an exhaustion, as in the proof of
\cref{lem:invariant-event}. Let a group $H$ with $mH=0$ act by
continuous maps on a compact Hausdorff space $Y$ whose dynamical cubes $C^n_H(Y)$ form a nilspace.
For $z\in Y$, $a\in H$ and $h\in H^n$ the cube $v\mapsto T_{a+h_v}z$ extends to the morphism $x\mapsto T_{a+\sum_i\rep{x_i}h_i}z$ on
$\Dcube1{\Cy m^n}$. The morphisms from $\Dcube1{\Cy m^n}$ into $(C^n_H(Y))_n$ form a compact subset of $Y^{\Cy m^n}$, so their
restrictions to the Boolean vertices form a closed set, which contains every generating dynamical cube
and hence all of $C^n_H(Y)$: the nilspace is weakly $m$-homogeneous.

(b) By \cref{prop:model}(c), for $Z$ and then for $H$ on $\overline{Hz}$, the latter is a
nilspace of step at most $k$ with closed cubes on which each $T_h$ is a translation of height one. It
is weakly $p$-homogeneous by the first paragraph, hence $p$-homogeneous by
\texttt{weaklyHomogeneousNilspaces} (batch \texttt{B0058} of \cite{clarelab2026math}), and by
\cref{prop:finite-quotients}(a),(c) a locally constant morphism $\psi$ into a finite
$p$-homogeneous nilspace of step at most $k$ separates $x$ and $y$. As $k\le p+2$, this nilspace has
an injective morphism $f$ into some $\Dcube kA$ by \texttt{subabelianHomogeneousNilspaces} (batch
\texttt{B0063}). A homomorphism
$\chi\colon A\to\T$ with $\chi(f\psi x)\ne\chi(f\psi y)$ exists as $\T$ is divisible, and
$\chi\circ f\circ\psi\in\Pol k$, as the maps $S\mapsto T_{h_S}y'$ with $y'\in\overline{Hz}$ and $h\in
H^n$ are dynamical cubes.

(a) For $\Gamma=\Lm p$, $k\le1$ is \cref{lem:reduction-facts}(b),(c). For $k\ge2$ and an ergodic standard Borel
$\Gamma$-system of order at most $k$ with the model $Z$, $\pi$, $\sigma$ of \cref{prop:model}, (b) with
$H=\Gamma$ and the Stone--Weierstrass theorem make the span of the phases $\e\circ Q$, $Q\in\Pol k$,
dense in $L^2(\pi_*\mu)$; each $Q\circ\pi$ is a polynomial of degree at most $k$ of the action, and
$\sigma\circ\pi=\id$ pulls the approximation back. A general $\Gamma$ is a quotient of $\Lm p$,
which, acting through the quotient map, has the same invariant sets, polynomials and, by
\cref{lem:reduction-facts}(f), $\Bs{k+1}$.

(c) Let $(X,\mu)$ be an ergodic standard Borel $\Gamma$-system of order at most $k$ with the model
$Z$, $\pi$, $\sigma$ of \cref{prop:model}. First, let $y\in\overline{Hz}\cap\overline{Kz}$, $z\in Z$; we show $y=z$. By compactness a pointwise limit $(f,f')$ of pairs $(T_h,T_h|_{\overline{Hz}})$,
$h\in H$, has $f(z)=y$; $f'$ is the restriction of $f$, and both are translations of height one, as
the cube conditions are closed. On $(C^n_H(\overline{Hz}))_n$, of step at most $k$ by
\cref{prop:model}(c) and weakly $a$-homogeneous by the first paragraph, every translation $\alpha$ of
height one has $\alpha^{a^k}=\id$: if a translation $\beta$ of height one has $\beta(x)=\tau+x$ with
$\tau$ in the top structure group, preservation of parallel pairs gives $\beta(\theta+x)=\theta+\beta(x)$
for $\theta$ in that group, hence $\beta^j(x)=j\tau+x$; and by induction on the step, through the
canonical factors to which $\alpha$ descends, $\beta=\alpha^{a^{k-1}}$, again a translation of height
one, has this form with $a\tau=0$, so $\alpha^{a^k}(x)=\beta^a(x)=x$. Thus $f^{a^k}(z)=z$, and likewise
a limit $g$ of translations by $K$ has $g(z)=y$ and $g^{b^k}(z)=z$. By induction on the step of $Z$
through its factor of step $k-1$, $f(z)=g(z)=\tau+z$ with $\tau$ in the top structure group and
$a^k\tau=b^k\tau=0$; as $a^k$ and $b^k$ are coprime, $\tau=0$ and $y=z$.

The open saturations $HU=\bigcup_{h\in H}T_hU$ and $KU$, $U$ in a countable base of $Z$, separate
points, as for $z'\ne z$ one orbit closure of $z$ omits $z'$; so they generate the Borel
$\sigma$-algebra of $Z$, and every measurable $E\subseteq X$, agreeing almost everywhere with
$\pi^{-1}(\sigma^{-1}E)$, agrees almost everywhere with a set of the $\sigma$-algebra generated by the
invariant events $\pi^{-1}(HU)$, $\pi^{-1}(KU)$. \Cref{lem:invariant-event}(a), with $\Gamma'=K$,
resp.\ $H$, the inclusion as $\iota$ and $\AbB k(K)$, resp.\ $\AbB k(H)$, approximates their
indicators, and \cref{lem:approx}(b),(a) finish the proof.

(d) Induct strongly on $m$. Finite $G$, in particular $m=1$, is \cref{lem:reduction-facts}(e).
Otherwise write $m=p^rb$ with $p$ prime and $p\nmid b$. If $b=1$, then $G=\prim Gp$ is infinite, so
$pG$ is finite and $k\le p+2$, and (a) ($r=1$) or the hypothesis ($r\ge2$) applies. If $b>1$, then
$G=\ker p^r+\ker b$ by B\'ezout, both subgroups satisfy the conditions with smaller annihilators,
and (c) applies.
\end{proof}

For a countable discrete abelian group killed
by $m$, Jamneshan, Shalom and Tao write an ergodic system of order $k\ge1$ as a generalised product of
ergodic systems of order $k$ of its Sylow subgroups, over the primes dividing $m$
\cite[Theorem~2.3, p.~18]{JSTDisconnected}.

\subsection{Extending phases across a cyclic direction}

We write $\Pol d(V,X)$ for $\Pol d$ of a group $V$ acting on $X$, and $\Delta_vR(x)=R(v+x)-R(x)$. A map $f\colon\cube n\to G$
to a group has \emph{Boolean degree at most $e$} if $f(S)=\sum_{U\subseteq S}\alpha_U$ for some
$\alpha_U\in G$ with $\alpha_U=0$ whenever $\card U>e$.

\begin{lemma}\label{lem:times-p-degree}
Let $p$ be a prime, $V$ a small group killed by $p$, $G$ a small group, $d\in\N$ and $P\colon V\to G$
a polynomial of degree at most $d$. Then $pP$ has degree at most $d+1\tm p$.
\end{lemma}
\begin{proof}
We induct on $d$, the case $d=0$ being clear. For $d+1$, each $p\Delta_vP$ has degree at most
$d+1\tm p$ by induction, which gives the claim if $d+1\ge p$. If $d+1<p$, each $p\Delta_vP$ is
constant and, as $pv=0$,
\[
P(x)=P(x+pv)=\sum_{i=0}^{p}\binom pi\Delta_v^iP(x).
\]
Here $\Delta_v^pP=0$, and for $2\le i<p$ the term vanishes as $p\mid\binom pi$ and
$p\Delta_v^iP=\Delta_v^{i-1}(p\Delta_vP)=0$; so $p\Delta_vP=0$ and $pP$ is constant.
\end{proof}

\begin{lemma}\label{lem:return-difference}
Let $V$ be a small group acting on a small topological space $X$ such that $x\mapsto v+x$ is
continuous for every $v\in V$, let $j\in\N$ and let $\tau\colon X\to X$ be continuous with
$\tau(v+x)=v+\tau(x)$ for all $v,x$ and $R\circ\tau=R$ for all $R\in\Pol e$ with $e<j$. Then
$P\circ\tau-P\in\Pol{d\tm j}$ for every $d\in\N$ and $P\in\Pol d$.
\end{lemma}
\begin{proof}
We induct on $d$, the case $d=0$ being clear. Let $P\in\Pol{d+1}$, so that $\Delta_vP\in\Pol d$. If
$d<j$, then $\Delta_vP\circ\tau=\Delta_vP$, that is $P(\tau(v+x))-P(v+x)=P(\tau x)-P(x)$, so
$P\circ\tau-P$ is constant on every orbit and lies in $\Pol0$. If $d\ge j$, then
$\Delta_v(P\circ\tau-P)=(\Delta_vP)\circ\tau-\Delta_vP\in\Pol{d-j}$ by induction for every $v$, so
$P\circ\tau-P\in\Pol{d+1-j}$.
\end{proof}

\begin{proposition}\label{prop:eigenphase}
Let $p$ be a prime, $k,r\in\N$ with $k\le p+2$, let $V$ be a small group killed by $p$ acting on a
small topological space $X$ such that $x\mapsto v+x$ is continuous for every $v\in V$, and let $z\in
X$ have dense orbit $V+z$. Suppose that for all $x\ne y$ in $X$ there is $Q\in\Pol k$ with $Q(x)\ne
Q(y)$. Then for every continuous $T\colon X\to X$ with $T(v+x)=v+T(x)$ for all $v,x$ and
$T^{p^r}=\id$ there are $R\in\Pol k$ and $b\in\T$ such that $R(Tx)=R(x)+b$ for all $x$, and
$T^n=\id$ for every $n\in\N$ with $nb=0$.
\end{proposition}

\begin{proof}
\emph{Step 1.} By \cref{lem:times-p-degree} on each orbit, $pR\in\Pol{d+1\tm p}$ for
$R\in\Pol d$, and every $R\in\Pol0$ is the constant $R(z)$, being continuous and constant on the dense orbit
$V+z$.

\emph{Step 2.} For $R\colon X\to G$ and $a\in V^n$ let $\dif aR(x)=\dif aR_x(0)$, where
$R_x(v)=R(v+x)$. If $R$ has degree at most $e$ on every orbit, each map $S\mapsto R(a_S+x)$ on
$\cube n$ has Boolean degree at most $e$, with coefficients $\alpha_U=\dif{a|_U}R(x)$; conversely, a locally constant $R\colon X\to\T$ for which these maps have
Boolean degree at most $k$ for all $x$ and $a\in V^{k+1}$ lies in $\Pol k$, as $\dif aR(x)$ is the
coefficient $\alpha_{\nset{k+1}}$.

\emph{Step 3: induction on $r$, for all $T$.} If $T=\id$, in particular if $r=0$, take $R=0$, $b=0$.
Let $T^{p^{r+1}}=\id$, $T\ne\id$, and $j$ least such that some $Q_0\in\Pol j$ has
$Q_0\circ T\ne Q_0$; $j\le k$ by the separation hypothesis, and $T$ fixes $\Pol e$ for $e<j$. By \cref{lem:return-difference},
$Q_0\circ T-Q_0$ is a constant $c_0\ne0$, and $Q_0(T^nx)=Q_0(x)+nc_0$ gives $p^{r+1}c_0=0$; for the
least $i$ with $p^{i+1}c_0=0$, $Q=p^iQ_0\in\Pol j$ and $c=p^ic_0$ have $Q\circ T-Q=c\ne0$ and $pc=0$. The induction hypothesis for $T^p$ gives
$P\in\Pol k$ and $t\in\T$ with $P\circ T^p=P+t$ such that $nt=0$ implies $T^{pn}=\id$. If $t=0$, then
$T^p=\id$ and $R=Q\in\Pol k$, $b=c$ work, since $nc=0$ implies $p\mid n$. If $t\ne0$, Step 4 gives $R\in\Pol k$ and $b\in\T$ with $pb=t$ and $R\circ T=R+b$; then $b\ne0$
and $p^{r+1}b=0$, as $R(T^nx)=R(x)+nb$, so $nb=0$ forces $p\mid n$ and $(n/p)t=0$, whence $T^n=\id$.

\emph{Step 4}, with $j$, $Q$, $c$, $P$ and $t\ne0$ as in Step 3. \emph{Case $j\le p$.} Put $A=Q-Q(z)\in\Pol j$; then
$A\circ T-A=c$. If $j<p$, then $pA\in\Pol0$ by Step 1, so $pA=pA(z)=0$. If $j=p$, then $pA\in\Pol1$,
$p^2A\in\Pol0$ vanishes, and $pA\circ T=pA$ as $pc=0$. Write $pA=\rep{u}/p$ with $u\colon X\to\F_p$
locally constant, $u\circ T=u$ and $u(v+x)=\ell(v)+u(x)$ for a homomorphism $\ell$. By \texttt{hasPadicDegree\_val} and \texttt{HasPadicDegree.isNonclassicalPoly} (batch
\texttt{B0057} of \cite{clarelab2026math}) at $i=1$, the map $a\mapsto\rep{a}/p^2\in\T$ on $\F_p$
has degree at most $p$, and so has $v\mapsto\rep{u(v+x)}/p^2$; so $A-\rep{u}/p^2\in\Pol p$ is killed
by $p$ and has displacement $c$ under $T$. In both cases we have $Q'\in\Pol j$ with $pQ'=0$ and
$Q'\circ T-Q'=c$. Write $Q'=\rep{q'}/p$ with $q'\colon X\to\F_p$ locally
constant and of degree at most $j$ on every orbit, and $c=\rep{\beta}/p$ with $\beta\in\F_p^\times$.
Then $q=-\beta^{-1}q'$ has the same properties and $q(Tx)+1=q(x)$.

Choose $b$ with $pb=t$ and put
\[
R(x)=P\big(T^{\rep{q(x)}}x\big)-\rep{q(x)}b.
\]
As $P\circ T^p=P+pb$, $P(T^nx)-nb$ depends only on $n$ modulo $p$, and $\rep{q(Tx)}+1\equiv q(x)$
gives $R(x)=P(T^{\rep{q(Tx)}}(Tx))-\rep{q(Tx)}b-b=R(Tx)-b$; $R$ is locally constant as $q$ and each
$P\circ T^n$ are. For the degree fix $x$ and $a\in V^{k+1}$ and write
$q(a_S+x)=\sum_{U\subseteq S}\beta_U$ with $\beta_U\in\F_p$, $\beta_U=0$ for $\card U>j$. With
$l(S)=\sum_{U\subseteq S}\rep{\beta_U}\in\N$ we have $l(S)\equiv q(a_S+x)$ modulo $p$, hence
$R(a_S+x)=P(T^{l(S)}(a_S+x))-l(S)b$, and $S\mapsto l(S)b$ has Boolean degree at most $j\le k$. We show, by
induction on a finite set $\mathcal U$ of subsets of $\nset n$ and for all $d$ and $P'\in\Pol d$ at
once, that for $a\in V^n$ and $m_U\in\N$ with $m_U=0$ whenever $\card U>j$ the map
\[
S\mapsto P'\big(T^{\sum_{U\in\mathcal U,\,U\subseteq S}m_U}(a_S+x)\big)
\]
has Boolean degree at most $d$. For $\mathcal U=\emptyset$ this is Step 2. Adding $U$ to $\mathcal U$
turns the value $P'(y(S))$ given by $\mathcal U$ into $P'(T^{m_U\ind{U\subseteq S}}y(S))$, which is
$P'(y(S))$ if $\card U>j$ or $d<j$ (then $m_U=0$, resp.\ $P'\circ T^{m_U}=P'$), and otherwise
$P'(y(S))+\ind{U\subseteq S}\,(P'\circ T^{m_U}-P')(y(S))$, where $P'\circ T^{m_U}-P'\in\Pol{d-j}$ by
\cref{lem:return-difference}; by the induction hypothesis the second summand has Boolean degree at
most $d-j+\card U\le d$. Taking all $U$, $m_U=\rep{\beta_U}$ and $d=k$ gives $R\in\Pol k$ by Step 2.

\emph{Case $j>p$ and $k+1-p<j$.} Put $g=P\circ T-P$. By \cref{lem:return-difference}, $g\in\Pol{k-j}$, and $k-j<j$, so
$g\circ T=g$. By Step 1, $pP\in\Pol{k+1-p}$ with $k+1-p<j$, so $pP\circ T=pP$, that is $pg=0$. Then
$t=P(T^pz)-P(z)=pg(z)=0$, a contradiction.

\emph{Case $j>p$ and $k+1-p\ge j$.} Then $p+1\le j\le k+1-p\le3$, so $p=2$, $j=3$ and $k=4$. Now
$g=P\circ T-P\in\Pol1$ by \cref{lem:return-difference}, $g\circ T=g$, and $2g(x)=g(Tx)+g(x)=P(T^2x)-P(x)=t$. So
$g-g(z)\in\Pol1$ is killed by $2$ and, as above, equals $\rep{L}c$ with $L\colon X\to\F_2$ locally
constant, of degree at most $1$ on every orbit, and $L\circ T=L$.
Put $Q_1=Q-Q(z)\in\Pol3$. By Step 1 applied three times, $8Q_1\in\Pol0$, so $8Q_1=0$. We show below that $\rep{L}D\in\Pol{e+1}$ whenever $D\in\Pol e$ and $2^{e+1}D=0$. Then
\[
R=P-\rep{L}Q_1\in\Pol4,\qquad b=g(z),
\]
satisfy $2b=t$ and $R(Tx)=P(x)+g(x)-\rep{L(x)}(Q_1(x)+c)=R(x)+g(x)-(g(x)-g(z))=R(x)+b$.

For the claim we induct on $e$. If $e=0$, then $D=D(z)=\rep{\alpha}/2$ with $\alpha\in\F_2$, and
$\rep{L}D=\rep{\alpha L}/2$, the image of $L$ under a homomorphism $\F_2\to\T$, has degree at most
$1$ on every orbit. For $e+1$, $\rep{L}D$ is locally constant; fix $v\in V$. Then $L(v+x)-L(x)$ does not depend on $x$, as its image in $\T$ lies in $\Pol0$,
and $2^{e+1}D\in\Pol0$ is constant by Step 1. If $L(v+x)=L(x)$ for all $x$, then
$\Delta_v(\rep{L}D)=\rep{L}\Delta_vD$ with $\Delta_vD\in\Pol e$ killed by $2^{e+1}$. Otherwise
\[
\Delta_v(\rep{L}D)(x)=D(v+x)-\rep{L(x)}\big(D(v+x)+D(x)\big),
\]
where $D(v+\cdot)\in\Pol{e+1}$, and $D(v+\cdot)+D=\Delta_vD+2D\in\Pol e$ is killed by
$2^{e+1}$, as $2^{e+1}D$ is constant and $2^{e+2}D=0$. In both cases the induction hypothesis gives $\Delta_v(\rep{L}D)\in\Pol{e+1}$, so
$\rep{L}D\in\Pol{e+2}$.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:cyclic-abramov}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $r\ge2$ and $2\le k\le p+2$. Let $G$ be a small countable group killed by
$p^r$ which has an element $t$ such that for every $x\in G$ there is $n\in\N$ with $p(x-nt)=0$. Then
$\AbB k(G)$.
\item Let $m\ge1$, $p,k\in\N$, and let $\Gamma$ be a small countable group killed by $m$ such that
the set $\{p\gamma:\gamma\in\Gamma\}$ is finite. If $\AbB k(G)$ holds for every small countable group
$G$ killed by $m$ which has an element $t$ as in (a), then $\AbB k(\Gamma)$.
\end{enumerate}
\end{proposition}
\end{samepage}

\begin{proof}
(a) Let $(X,\mu)$ be an ergodic standard Borel $G$-system of order at most $k$ ($G$ has an
exhaustion) with the model $Z$, $\pi$, $\sigma$ and a
point $z$ of dense orbit (\cref{prop:model}); put $H=\{x\in G:px=0\}$ and $W=\overline{H+z}$,
minimal by \cref{prop:model}(c). If $x,\gamma+x\in W$, then $W=\overline{H+x}$ by minimality and
$\gamma+W=\overline{H+(\gamma+x)}\subseteq W$. Every point of $Z$ is $it+y$
with $0\le i<p^r$ and $y\in W$, as these points form a compact set containing every
$\gamma+z=n't+((\gamma-nt)+z)$, where $\gamma-nt\in H$ and $n'\equiv n$ modulo $p^r$.
Let $d>0$ be least with $dt+W\subseteq W$; if $x,nt+x\in W$, minimality at
$d\lfloor n/d\rfloor t+x$ gives $(n\bmod d)t+W\subseteq W$, so $d\mid n$. The map $T(y)=dt+y$ on $W$
is continuous, commutes with $H$ and has $T^{p^r}=\id$, and $\Pol k(H,W)$ separates points of $W$ by
\cref{prop:model}(c) and \cref{prop:elementary}(b), so \cref{prop:eigenphase} gives $R\in\Pol k(H,W)$
and $b$ with $R\circ T=R+b$ such that $lb=0$ implies $T^l=\id$. Choose $a$ with $da=b$ and $c$ with $nc=0$ exactly when $d\mid
n$, and put
\[
P(it+y)=R(y)+ia,\qquad Q(it+y)=ic\qquad(i\in\N,\ y\in W).
\]
They are well defined ($it+x=jt+y$ with $j\le i$ gives $i-j=dl$, $y=T^lx$ and
$R(y)=R(x)+(i-j)a$) and locally constant, as $(i,y)\mapsto it+y$ is a closed continuous surjection
from $\{0,\dots,p^r-1\}\times W$. For $\gamma\in G^{k+1}$ with $\gamma_l=g_l+e_lt$,
$g_l\in H$, $e_l\in\N$, $P(\gamma_S+it+y)=R(g_S+y)+(i+e_S)a$, whose alternating sum vanishes
as $R$ has degree at most $k$ on $H$-orbits and $k\ge1$; so $P,Q\in\Pol k(G,Z)$. As every
element of $pG$ is $(pn)t$ for some $n$, and $P$, $Q$ agreeing at $x=it+y$ and $nt+x$ gives $n=dl$,
$lb=na=0$, $T^ly=y$ and $nt+x=x$, $P$ and $Q$ separate points in $pG$-orbits.

Let $\mathcal G$ consist of the $pG$-invariant events and the sets $\{R'=a'\}$, $R'$ a polynomial
of degree at most $k$ of the action, $a'\in\T$. For Borel $B\subseteq Z$ and $u\in\T^2$ let
$A_u=\{(P,Q)=u\}$. By the separation,
\[
B=\bigcup_{u:A_u\ne\emptyset}\Big(A_u\cap\bigcup_{\delta\in pG}(\delta+\cdot)^{-1}(B\cap A_u)\Big).
\]
The inner unions are $pG$-invariant and the outer union is finite, $P$ and $Q$ being locally constant
on the compact $Z$; as $P\circ\pi$ and $Q\circ\pi$ are polynomials of degree at most $k$, $\pi^{-1}B$ lies in the $\sigma$-algebra generated
by $\mathcal G$, and every measurable $E\subseteq X$ agrees almost everywhere with
$\pi^{-1}(\sigma^{-1}E)$. \Cref{lem:invariant-event}(b) with $\AbB k(G/pG)$ from \cref{prop:elementary}(a) approximates the
$pG$-invariant events, and the characters $\e(n\,\cdot)$ approximate $\ind{\{a'\}}$ in $L^2(R'_*\mu)$
(Stone--Weierstrass), $nR'$ being a polynomial. \Cref{lem:approx}(b),(a) finish the proof.

(b) Let $(X,\mu)$ be an ergodic standard Borel $\Gamma$-system of order at most $k$ and $H=p\Gamma$.
For measurable $A$ and a character $\chi$ of $H$ put $K_\chi=\ker\chi$ and
$f_\chi=\Ex_{h\in H}\overline{\chi(h)}\,\ind A\circ T_h$; then $f_\chi\circ T_h=\chi(h)f_\chi$ and
$\sum_\chi f_\chi=\ind A$, so $A$ lies in the $\sigma$-algebra generated by the level sets of the
$f_\chi$, which are $K_\chi$-invariant events. As $\chi(H)$ is generated by some $\chi(pt_0)$, every
$x\in\Gamma$ has $p(x-nt_0)\in K_\chi$ for some $n$, so $\AbB k(\Gamma/K_\chi)$ holds by hypothesis with
$t=t_0+K_\chi$, and \cref{lem:invariant-event}(b) and \cref{lem:approx}(b),(a) finish the proof.
\end{proof}

\section{Large quotients and the finite obstruction}\label{sec:patterns}

This section proves \cref{thm:descent,thm:quotient-failure} and the finite obstruction
\cref{prop:obstruction}, which makes the primary bounds of \cref{thm:B} necessary.

\subsection{Allowed triples and pattern laws}\label{sec:patterns-laws}

Fix a prime $p$ and $q\ge1$. Let $E=\Cy{p^2}\times\Cy p\times\Cy{p^2}$, with elements
$V=(V_1,V_2,V_3)$, $\Phi(u,v,w)=\rep[p^2]w/p^2+\rep[p]{\digit(u)\,v}/p\in\T$ with
$\digit(u)=\lfloor\rep[p^2]u/p\rfloor\bmod p$, and $\e\Phi w=(\e(\Phi(w(t))))_t\in\C^{\Cy q^M}$ for
$w\colon\Cy q^M\to E$. An \emph{affine family} $R$ is a sequence of subgroups $R_r$ of $E^{\Cy q^r}$
with $Q(\phi(\cdot)+c)\in R_r$ for all $Q\in R_{r'}$, homomorphisms $\phi\colon\Cy q^r\to\Cy q^{r'}$ and
$c\in\Cy q^{r'}$. Let $\Dpat jM$ be the group of the maps
$t\mapsto\sum_{S\subseteq\nset j}(-1)^{j-\card S}Q(t,\ind S)$ on $\Cy q^M$ with $Q\in R_{M+j}$, where
$\ind S\in\Cy q^j$ is the indicator vector of $S$. The family is \emph{admissible for
$(p,q,a,b,k)$} if for every $M$ the constant maps $(1,0,0)$, $(0,1,0)$, $(0,0,p)$ lie in $\Dpat aM$,
$\Dpat bM$, $\Dpat kM$; each $V\in R_M$ has $\ell\colon\Cy q^M\to\Cy{p^2}$ with $(0,0,\ell)\in\Dpat aM$
and $\ell(t)\bmod p=V_2(t)-V_2(0)$ for all $t$; and for $V\in R_M$ the maps $\rep[p^2]{V_1}/p^2$,
$\rep[p]{V_2}/p$, $\rep[p^2]{V_3}/p^2$ from $\Cy q^M$ to $\T$ are polynomials of degree at most $k$. In the
\emph{field family} ($q=p$, $k\ge p+3$), $V\in R_r$ if $\rep[p^2]{V_1}/p^2$ and $\rep[p^2]{V_3}/p^2$ have degree
at most $p+1$ and $k$, and $V_2=J\bmod p$ for some $J\colon\Cy p^r\to\Z$ with $p^{j+1}\mid\dif hJ(x)$
for all $x$ whenever $j\in\N$, $h\in(\Cy p^r)^t$ and $t>k-p-1+j(p-1)$. In the \emph{square family} ($q=p^2$,
$k\ge2$) the two degrees are $1$ and $k$, and $V_2=\ell\bmod p$ for a polynomial
$\ell\colon\Cy{p^2}^r\to\Cy{p^2}$ of degree at most $k-1$. They are admissible for $(p,p,2,k-p-1,k)$
and $(p,p^2,1,k-1,k)$ respectively (\texttt{PrimeField.admissible} and
\texttt{PrimeSquare.admissible} of batch \texttt{B0057} of \cite{clarelab2026math}).

Let $V\colon\Cy q^n\to E$, $h\in(\Cy q^n)^M$ and $\rho_y(t)=V(y+\sum_it_ih_i)$ for $y\in\Cy q^n$,
$t\in\Cy q^M$. The \emph{pattern law} $\lambda_{h,V}$ is the law of $(\rho_{c_0+c'_S})_{S\in\cube{k+1}}$
for independent uniform $c_0\in\Cy q^n$ and $c'\in(\Cy q^n)^{k+1}$. For $\rho\colon\Cy q^M\to E$ the
\emph{model law} $\mu_\rho$ is the law of $(\rho+\kappa_{\le S})_{S\in\cube{k+1}}$, where
$\kappa_{\le S}=\sum_{I\subseteq S}\kappa_I$ for independent $\kappa_I$ uniform in
$\Dpat1M\cap\Dpat{\card I}M$. Let $\Delta_h(V)=\sum_\omega\abs{\lambda_{h,V}(\omega)-\mu_{\rho_0}(\omega)}$
over all $\omega\colon\cube{k+1}\to E^{\Cy q^M}$.

For $k,a,b\in\N$, $C\in\R$ is a \emph{cube correlation constant} for $(p,k,a,b)$ if the following
holds for every small finite group $X$, nonincreasing subgroups $F_j\le X$ ($j\in\N$) with $F_1=X$,
$\Theta\colon X\to\T$, $f_0\colon X\to\C$ with $\abs{f_0}=1$, $z\in F_k$, subgroup $K$, $\beta\in
F_b\cap K$ with $p\beta=0$, $\delta\colon X\to F_a\cap K$ and $y\colon X\to\Cy p$: if
$\delta(w+\kappa)=\delta(w)$, $y(w+\beta)=y(w)+1$, $f_0(w+z)=\e(1/p)f_0(w)$ and
$\Theta(w+p\delta(w))=\Theta(w+\rep[p]{y(w)}z)$ for all $w\in X$ and $\kappa\in K$, then
\[
\Big\lvert\Ex_{w\in X}f_0(w)\overline{\e(\Theta(w))}\Big\rvert\le
C\,\Ex_\kappa\Big\lvert\e\Big(\sum_{S\in\cube{k+1}}(-1)^{k+1-\card S}\Theta(\kappa_{\le S})\Big)-1\Big\rvert
\]
for independent uniform $\kappa_I\in F_{\card I}$.

Batch \texttt{B0057} proves the following.
\begin{enumerate}[label=(\roman*)]
\item If $k,a,b\ge1$, $k+1\le pa+b$ and $k+1\le a+pb$, a cube correlation constant $C\ge0$ for
$(p,k,a,b)$ exists (\texttt{exists\_cubeCorrelationBound}).
\item The \emph{model estimate}: if $k,a,b\ge1$, $C$ is a cube correlation constant for $(p,k,a,b)$,
$R$ is admissible for $(p,q,a,b,k)$, $\rho_0\in R_M$ and $\theta\colon\C^{\Cy q^M}\to\T$, then
\begin{equation*}
\Big\lvert\Ex_{x\in\Dpat1M}\e(\Phi(\rho_0(0)+x(0)))\overline{\e(\theta(\e\Phi(\rho_0+x)))}\Big\rvert
\le C\,\Ex_\kappa\Big\lvert\e\Big(\sum_{S}(-1)^{k+1-\card S}\theta(\e\Phi(\rho_0+\kappa_{\le S}))\Big)-1\Big\rvert,
\end{equation*}
with $\kappa$ as in the model law (\texttt{AdmissibleFamily.norm\_expect\_le\_of\_cubeCorrelationBound}).
\item $\abs{\Ex_xf(x)\overline{\e(P(x))}}\le\unorm f{k+1}$ for $f\colon G\to\C$ and $P$ of degree at
most $k$ on a finite group $G$ (\texttt{norm\_expect\_mul\_conj\_le\_gowersNorm}).
\end{enumerate}

\subsection{The obstruction}\label{sec:patterns-obstruction}

\begin{lemma}\label{lem:separation}
Let $V$ be a finite group, $e\in\N$ and $P\colon V\to\T$ a polynomial of degree at most $e+1$ with
$\Ex_{x\in V}\abs{\e(P(x))-1}<2^{-e}$. Then $P(x)=P(0)$ for all $x\in V$.
\end{lemma}
\begin{proof}
By induction on $e$: each difference $P(\cdot+y)-P$ has degree at most $e$ and, by the triangle
inequality, $\Ex_x\abs{\e(P(x+y)-P(x))-1}<2^{1-e}$, so it is constant, by its degree if $e=0$. Hence
$L=P-P(0)$ is a homomorphism $V\to\T$, and if $L\ne0$ then $\Ex\e(L)=0$ and
$\Ex\abs{\e(P)-1}\ge\abs{\e(P(0))\Ex\e(L)-1}=1$, a contradiction.
\end{proof}

For a second-countable compact abelian group with Haar probability, Eisner and Tao show that a
polynomial $\phi$ of degree at most $d\ge1$ with $\nrm{\e(\phi)-1}_{L^2}<2^{-d+1/2}$ is constant
\cite[Lemma~2.1, p.~13]{EisnerTao}.

\begin{theorem}\label{thm:descent}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $G,H$ be small finite groups, $\pi\colon G\to H$ a surjective homomorphism, $\ell\in\N$,
$P\colon G\to\T$ a polynomial of degree at most $\ell+1$ and $F\colon H\to\C$ a map with
$\Ex_{x\in G}\abs{\e(P(x))-F(\pi x)}<2^{-\ell}$. Then there is a polynomial $Q\colon H\to\T$ of
degree at most $\ell+1$ with $P(x)=Q(\pi x)$ for all $x\in G$.
\item Let $\ell\in\N$, $k=\ell+1$ and $P(x)=\big(\prod_{i\in\nset k}\rep{x_i}\big)/2\bmod1$ for
$x\in\Cy2^k$. Then $P$ is a polynomial of degree at most $k$,
$\Ex_{x\in\Cy2^k}\abs{\e(P(x))-1}=2^{-\ell}$, and there is no map $Q\colon\Cy2^\ell\to\T$ with
$P(x)=Q\big((x_{i+1})_{i\in\nset\ell}\big)$ for all $x\in\Cy2^k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $u=\Ex_{x\in G}\abs{\e(P(x))-F(\pi x)}<2^{-\ell}$ and $h\in\ker\pi$. As
$F(\pi(x+h))=F(\pi x)$, the triangle inequality and translation by $h$ give
$\Ex_x\abs{\e(P(x+h)-P(x))-1}\le2u$. The map $D=P(\cdot+h)-P$ has degree at most $\ell$, since
$\dif gD=\dif{(h,g_0,\dots,g_\ell)}P$ for $g\in G^{\ell+1}$; so $D$ is constant, if $\ell=0$ by its
degree and if $\ell\ge1$ by \cref{lem:separation} with $e=\ell-1$, as $2u<2^{1-\ell}$. Hence
\begin{equation*}
P(x+h)-P(x)=P(h)-P(0)\qquad(x\in G,\ h\in\ker\pi).\tag{$\dagger$}
\end{equation*}
By ($\dagger$) at $x=h'\in\ker\pi$, $\chi(h)=P(h)-P(0)$ is a homomorphism $\ker\pi\to\T$. If
$\chi\ne0$, then $\Ex_{h\in\ker\pi}\e(\chi(h))=0$, so
$\Ex_{h\in\ker\pi}\e(P(x+h))=\e(P(x))\Ex_{h\in\ker\pi}\e(\chi(h))=0$ for every $x$ by ($\dagger$);
averaging over the translates by $\ker\pi$, which fix $F\circ\pi$, gives
$\Ex_xF(\pi x)\overline{\e(P(x))}=0$, hence
$1=\abs{\Ex_x(\e(P(x))-F(\pi x))\overline{\e(P(x))}}\le u<1$, a contradiction. So $\chi=0$, and
$P$ is constant on the fibres of $\pi$. For $s\colon H\to G$ with $\pi\circ s=\id$ put $Q=P\circ s$;
then $P=Q\circ\pi$, and for $y\in H$ and $g\in H^{\ell+2}$ the points $s(y)+\sum_{i\in S}s(g_i)$ and
$s(y+g_S)$ lie in one fibre for every $S$, so $\dif gQ(y)=\dif{(s(g_i))_i}P(s(y))=0$.

(b) As representatives in $\Cy2$ multiply, $P=\psi\circ\prod_{i\in\nset k}x_i$ with
$\psi(a)=\rep a/2$, the homomorphism $\psi$ composed with a product of $k$ coordinate homomorphisms
$\Cy2^k\to\Cy2$, so $P$ has degree at most $k$ (\texttt{isNonclassicalPoly\_prod\_hom} of batch
\texttt{B0057} and \cref{def:finite}). As $\e(P(x))=-1$ at $x=(1,\dots,1)$ and $1$ elsewhere, the
mean is $2/2^k=2^{-\ell}$, and $(1,1,\dots,1)$ and $(0,1,\dots,1)$ have the same tail
$(x_{i+1})_{i\in\nset\ell}$ and the values $1/2$ and $0$.
\end{proof}

For a field $\F$ of prime order and assuming their Theorem~1.7 through order $d-1$, Green and Tao
show that a polynomial $\F^n\to\F$ of degree at most $d>1$ that agrees, except on a set of
probability less than a small $\sigma_d$, with a function measurable for a factor of degree $d-1$, regular with respect to
a sufficiently fast growing function, is measurable for that factor
\cite[Proposition~5.1, p.~13]{GreenTaoDistribution}.

\begin{corollary}\label{cor:descent-dichotomy}
Let $G,H$ be small finite groups, $\pi\colon G\to H$ a surjective homomorphism, $\ell\in\N$, and
$P\colon G\to\T$ a polynomial of degree at most $\ell+1$.
\begin{enumerate}[label=(\alph*)]
\item Either there is exactly one map $Q\colon H\to\T$ with $P=Q\circ\pi$, it is a polynomial of
degree at most $\ell+1$ and $\Ex_x\abs{\e(P(x))-\e(Q(\pi x))}=0$; or every $F\colon H\to\C$ has
$\Ex_x\abs{\e(P(x))-F(\pi x)}\ge2^{-\ell}$.
\item If $c\in\C$ and $\Ex_x\abs{\e(P(x))-c}<2^{-\ell}$, then $P$ is constant.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) If some $F$ has error below $2^{-\ell}$, \cref{thm:descent}(a) gives a polynomial $Q$ of degree
at most $\ell+1$ with $P=Q\circ\pi$; every $Q'$ with $P=Q'\circ\pi$ equals $Q$ as $\pi$ is onto, and
$\e\circ Q$ has error $0$. (b) is \cref{thm:descent}(a) for $H=\{0\}$ and $F=c$.
\end{proof}

For a prime $p$ and $k\in\N$ let $b_i=\lfloor\binom pi/p\rfloor$ for $1\le i<p$, let $B_j=p2^{j-p}$
for $j\ge p$ and $B_j=2^{j-1}+\sum_{i=2}^{p-1}b_iB_{i+j-1}$ for $1\le j<p$ (a recursion, as
$i+j-1>j$), and for $M,\gamma\in\N$ put
\[
\begin{gathered}
\Cpk pk=\frac p4\Big(2^{p+k+1}\Big(1+B_1\sum_{i=1}^{p-1}b_i2^{i-1}\Big)+p(p-1)2^{k+2}\Big),\qquad
\cpk pk=\frac1{2(2+2^{k+2}\Cpk pk)},\\
\Eexp M=\sum_{d\in\nset k}(d+1)(2k+4)(M+2k+4)^d,\qquad
\Dgam\gamma=5k^2(2k+4)^k+4k+15+\gamma,\\
\Tst M=8(1+2\Cpk pk)^2(M+1)^2(M+2k+4)\,p^{M+2k+4+5\Eexp M},\qquad
\Dtest=\lceil\log\Tst0/\log p\rceil.
\end{gathered}
\]
For $q\ge1$, $n,M\in\N$, $g\in(\Cy q^n)^M$ and $f_0\colon\Cy q^n\to\C$ we
write
$\Wt g^{(q)}f_0(y)=\big(f_0(y+\sum_{i\in\nset M}t_ig_i)\big)_{t\in\Cy q^M}$.

\begin{lemma}\label{lem:translated-family}
Let $p$ be a prime, $e,k,a,b\ge1$, $q=p^e$, $k+1\le pa+b$ and $k+1\le a+pb$, let $R$ be an affine
family admissible for $(p,q,a,b,k)$, and let $M,n\in\N$ and $\eta\in\R$ with $\Tst M\le\eta p^n$.
Then there are $f_0\colon\Cy q^n\to\C$ with $\abs{f_0(y)}=1$ for all $y$, a polynomial
$P_{00}\colon\Cy q^n\to\T$ of degree at most $k$ with
$\abs{\Ex_yf_0(y)\overline{\e(P_{00}(y))}}\ge1/p$, and a set $H_0\subseteq(\Cy q^n)^M$ with
$\card{H_0}\ge(1-\eta)q^{nM}$, such that for every $g\in H_0$, every integer $j$ with $1\le j\le M$,
every polynomial $Q\colon\Cy q^n\to\T$ of degree at most $k$ with
$\abs{\Ex_yf_0(y)\overline{\e(Q(y))}}\ge1/j$ and every map $F'\colon\C^{\Cy q^M}\to\C$,
\[
\Ex_{y\in\Cy q^n}\abs{\e(Q(y))-F'(\Wt g^{(q)}f_0(y))}\ge\cpk pk/j .
\]
\end{lemma}
\begin{proof}
Write $C=\Cpk pk$, $c=\cpk pk$ and $r=M+2k+4$. We combine four inputs, proved in batches
\texttt{B0133}, \texttt{B0131} and \texttt{B0057} of \cite{clarelab2026math}.

(1) $C\ge0$ is a cube correlation constant for $(p,k,a,b)$. Given the data of the definition, let
$\xi$ be the expectation on its right side, $\epsilon=2^{k+1}\xi$ and $\sigma(\phi)=\Ex_w\abs{\e(\phi(w))-1}$. As $\delta$ is constant on the cosets of $K$, the maps $w\mapsto w+m\delta(w)+n\beta$
are bijective, so $\sigma(\dif\delta^i\dif\beta^j\Theta)\le\epsilon$ if $i+j\le k+1\le ia+jb$,
$\sigma(\dif v\dif z\Theta)\le\epsilon$ for $v\in F_1$, and each further difference along $\delta$ or $\beta$ at
most doubles $\sigma$. For $\Psi(w)=\dif\beta\Theta(w+p\delta(w))-\dif\beta\Theta(w)$, the binomial expansions of the
shifts by $p\delta(w)$ and by $p\beta=0$ and the recursion defining $B_j$ give $\sigma(\Psi)\le2^p(1+B_1\sum_{0<i<p}b_i2^{i-1})\epsilon$. For
$A=\Ex_wf_0(w)\overline{\e(\Theta(w))}$, translation by $z$ and the three relations of the definition give
$\abs A\,\sigma(\Psi-1/p)\le2p(p-1)\epsilon$; with $4/p\le\abs{\e(1/p)-1}\le\sigma(\Psi)+\sigma(\Psi-1/p)$ and
$\abs A\le1$ this is $\abs A\le C\xi$.

(2) Let $L$ be the number of families $(\kappa_I)_{I\subseteq\nset{k+1}}$ with
$\kappa_I\in\Dpat1M\cap\Dpat{\card I}M$, the parameters of the model law. Then $L\le p^{5\Eexp M}$,
and for every real $\tau>0$ some $V\in R_n$ satisfies
\[
\Big(1-\frac{2Lrp^r}{p^n\tau^2}\Big)q^{nM}\le\card{\{g\in(\Cy q^n)^M:\Delta_g(V)\le\tau\}}.
\]
Both rest on the surjectivity of cube maps: if $g\in(\Cy q^{n'})^M$ and $c,\tilde c\in(\Cy q^{n'})^{k+2}$
together have a left inverse over $\Cy q$, restriction along $g$ and the M\"obius coefficients at $c$
and $\tilde c$ map $R_{n'}$ onto $R_M$ times two copies of the set of parameters. On $\Cy q^r$ this
realises every parameter by some $W\in R_r$ of degree at most $k$ vanishing on the span of the first
$M$ coordinate vectors, determined by its $\Eexp M$ mixed differences at $0$ in $E$, of order $p^5$;
so $L\le p^{5\Eexp M}$. For fixed $g$, the mean over $V\in R_n$ of
$\sum_\omega(\lambda_{g,V}(\omega)-\mu_{\rho_0}(\omega))^2$ is a mean over $c,\tilde c$ of products of
centred pattern indicators, $0$ when $(g,c,\tilde c)$ has a left inverse and at most $2$ otherwise,
with probability at most $rp^r/p^n$; Cauchy--Schwarz over the at most $L$ tables carrying both laws
and Markov's inequality, for a $V$ whose mean over $g$ is at most $2rp^r/p^n$, give the bound.

(3) For $u,v\in\Cy p$ let $z_{u,v}=(p\rep[p]u,v,0)\in E$. If $V\in R_n$, then $V+z_{u,v}\in R_n$, as
$R_n$ is a group containing $\Dpat an\ni(1,0,0)$ and $\Dpat bn\ni(0,1,0)$, and $\Delta_g(V+z_{u,v})=\Delta_g(V)$, both laws being
translated by $z_{u,v}$. For every $V\colon\Cy q^n\to E$ some $u,v$ satisfy
$\abs{\Ex_y\e(\Phi(V(y)+z_{u,v}))\overline{\e(\rep[p^2]{V_3(y)}/p^2)}}\ge1/p$: as
$\digit(V_1+p\rep[p]u)=\digit(V_1)+u$, these $p^2$ averages add up to the average of
$\sum_{u',v'\in\Cy p}\e(\rep[p]{u'v'}/p)=p$.

(4) If $V'\in R_n$, $g\in(\Cy q^n)^M$, $\tau\in\R$ and $\Delta_g(V')\le\tau$, then with
$f'=\e\circ\Phi\circ V'$, for every polynomial $Q\colon\Cy q^n\to\T$ of degree at most $k$ and every
$F'\colon\C^{\Cy q^M}\to\C$,
\[
\Big\lvert\Ex_yf'(y)\overline{\e(Q(y))}\Big\rvert-(1+2C)\tau\le
(2+2^{k+2}C)\Ex_y\abs{\e(Q(y))-F'(\Wt g^{(q)}f'(y))};
\]
this is \eqref{eq:obstruction} for the identity of $\Cy q^n$ with $1+2C$ in place of $1+C$, as
proved in batch \texttt{B0057}.

Let $\tau=1/(2(1+2C)(M+1))$, take $V$ from (2) and let $H_0=\{g:\Delta_g(V)\le\tau\}$. As
$1/\tau^2=4(1+2C)^2(M+1)^2$, the loss in (2) is at most $\Tst M/p^n\le\eta$. Choose $u,v$ by (3) for
$V$ and put $V'=V+z_{u,v}$, $f_0=\e\circ\Phi\circ V'$ and $P_{00}=\rep[p^2]{V_3}/p^2$, of degree at
most $k$ by admissibility. Then $\abs{f_0}=1$, the correlation bound holds, and for $g\in H_0$,
$j$, $Q$ and $F'$ as in the statement, (4) for $V'$ and $(1+2C)\tau\le1/(2j)$ bound the expectation
below by $1/(2j(2+2^{k+2}C))=c/j$.
\end{proof}

\begin{lemma}\label{lem:lift-failure}
Let $q,k\ge1$, $n,M\in\N$, $\eta,w\in\R$ and $a\colon\N\to\R$, and let $f_0\colon\Cy q^n\to\C$,
$P_{00}\colon\Cy q^n\to\T$ and $H_0\subseteq(\Cy q^n)^M$ satisfy the conclusion of
\cref{lem:translated-family} with $w$ in place of $1/p$ and $a(j)$ in place of $\cpk pk/j$. Let
$m\ge1$, let $G$ be a small finite group and $\varpi\colon G\to\Cy q^n$ a surjective homomorphism.
Then there is $f\colon G\to\C$ with $\abs{f(x)}=1$ for all $x$ such that some polynomial $P_0\colon G\to\T$ of degree at most $k$ has
$w\le\abs{\Ex_xf(x)\overline{\e(P_0(x))}}$, $w\le\unorm f{k+1}$, and some $H\subseteq G^M$ with
$\card H\ge(1-\eta)\card G^M$ satisfies, for every $h\in H$, every integer $j$ with $1\le j\le M$,
every polynomial $P\colon G\to\T$ of degree at most $k$ with
$\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/j$ and every map $F\colon\C^{\Cy m^M}\to\C$,
$\Ex_x\abs{\e(P(x))-F(\Wt hf(x))}\ge\min(a(j),2^{1-k})$.
\end{lemma}
\begin{proof}
Put $f=f_0\circ\varpi$, $P_0=P_{00}\circ\varpi$ and $H=(\varpi^M)^{-1}(H_0)$, $\varpi^M$ acting
coordinatewise. Then $\abs f=1$, and $P_0$ has degree at most $k$, as
$\dif h(P_{00}\circ\varpi)(x)=\dif{\varpi h}P_{00}(\varpi x)$. As all fibres of $\varpi$ have
$\card{\ker\varpi}$ elements, $\Ex_{x\in G}\phi(\varpi x)=\Ex_y\phi(y)$ for every $\phi$, which gives
the correlation bound, $\card H/\card G^M=\card{H_0}/q^{nM}\ge1-\eta$, and with (iii) of
\cref{sec:patterns-laws} $\unorm f{k+1}\ge w$.

Let $h\in H$, $g=\varpi^Mh\in H_0$, and $j$, $P$, $F$ as in the statement. For
$F'(z)=F\big((z_{(\rep[m]{s_i}\bmod q)_i})_{s\in\Cy m^M}\big)$ and $A(y)=F'(\Wt g^{(q)}f_0(y))$ we have
$F(\Wt hf(x))=A(\varpi x)$, as $\varpi(x+\sum_i\rep[m]{s_i}h_i)=\varpi x+\sum_i(\rep[m]{s_i}\bmod q)g_i$.
By \cref{cor:descent-dichotomy}(a) with $\ell=k-1$, either $\Ex_x\abs{\e(P(x))-A(\varpi x)}\ge2^{1-k}$,
or $P=Q\circ\varpi$ for a polynomial $Q\colon\Cy q^n\to\T$ of degree at most $k$, and then equal
fibres give $\abs{\Ex_yf_0(y)\overline{\e(Q(y))}}=\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/j$, so
$\Ex_x\abs{\e(P(x))-A(\varpi x)}=\Ex_y\abs{\e(Q(y))-F'(\Wt g^{(q)}f_0(y))}\ge a(j)$ by the
hypothesis at $g$. So the error of $F$ is at least $\min(a(j),2^{1-k})$.
\end{proof}

\begin{theorem}\label{thm:quotient-failure}
Let $p$ be a prime and $r,k\in\N$ with $r=1$ and $k\ge p+3$, or $r\ge2$ and $k\ge2$; write
$C=\Cpk pk$ and $c=\cpk pk$. Let $\gamma\in\N$ with $(1+2C)^2\le2^\gamma$, let $M,n\in\N$ and
$\eta\in\R$ with $\Tst M\le\eta p^n$ or $p^{\Dgam\gamma(M+1)^{k-1}}\le\eta p^n$, let $m\ge1$, let $G$ be
a small finite group and $\pi\colon G\to\Cy{p^r}^n$ a surjective homomorphism. Then there is
$f\colon G\to\C$ with $\abs{f(x)}=1$ for all $x$ such that
\begin{enumerate}[label=(\alph*)]
\item some polynomial $P_0\colon G\to\T$ of degree at most $k$ has
$\abs{\Ex_xf(x)\overline{\e(P_0(x))}}\ge1/p$;
\item $\unorm f{k+1}\ge1/p$;
\item there is a set $H\subseteq G^M$ with $\card H\ge(1-\eta)\card G^M$ such that for every $h\in H$,
every integer $j$ with $1\le j\le M$, every polynomial $P\colon G\to\T$ of degree at most $k$ with
$\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/j$ and every map $F\colon\C^{\Cy m^M}\to\C$,
\[
\Ex_{x\in G}\abs{\e(P(x))-F(\Wt hf(x))}\ge c/j .
\]
\end{enumerate}
\end{theorem}

Li proves the failure on $(\Z/q\Z)^n$, for $q=p$, $k\ge p+3$ and for $q=p^2$, $k\ge2$, with $\abs f=1$,
correlation and $U^{k+1}$ norm at least $1/p$ and the constants $\Cpk pk$, $\cpk pk$ and the test
$\Tst M$ above \cite[Theorem~1.1 and the definitions before it, p.~3]{LiFinite}, and with dimension
$D(M+1)^{k-1}+\log_p(1/\eta)$ for some $D=D(p,k,\gamma)$ \cite[Corollary~1.2 and the text after it, p.~3]{LiFinite}.
\Cref{thm:quotient-failure} transfers the failure to every finite group with a surjection onto
$\Cy{p^r}^n$, simultaneously against all its polynomials and for every decoder modulus $m$.

\begin{proof}
In both cases $k\ge2$. The second test implies the first, for every real $\eta$: with
$Y=(M+1)^{k-1}\ge M+1$, $M+2k+4\le(2k+4)(M+1)$ gives $\Eexp M\le k^2(2k+4)^kY$, and $8\le p^3$,
$(1+2C)^2\le2^\gamma\le p^\gamma$, $(M+1)^2\le p^{2M}$ and $M+2k+4\le p^{M+2k+4}$ give
$\Tst M\le p^{4M+4k+11+\gamma+5\Eexp M}\le p^{\Dgam\gamma Y}$.
If $r=1$ let $q=p$ and take the field family, if $r\ge2$ let $q=p^2$ and take the square family
(\cref{sec:patterns-laws}); as $p\ge2$, and $k-p-1\ge2$ in the first case,
\cref{lem:translated-family} with the first test gives $f_0$, $P_{00}$ and $H_0$ on $\Cy q^n$. Reduction modulo $q$ in each coordinate,
composed with $\pi$, is a surjective homomorphism $\varpi\colon G\to\Cy q^n$, and batch
\texttt{B0133} of \cite{clarelab2026math} proves $2^{-(p^2+4p+2k+2)}\le c\le2^{-(2k+5)}$, so
$0<c/j\le2^{1-k}$ for $j\ge1$. \Cref{lem:lift-failure} for $\varpi$, with $w=1/p$, $a(0)=0$ and
$a(j)=c/j$ for $j\ge1$, gives $f$ with (a), (b) and one set $H$ for (c), with the lower bound
$\min(c/j,2^{1-k})=c/j$.
\end{proof}

\begin{proposition}\label{prop:obstruction}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $q,k,a,b\ge1$, let $R$ be admissible for $(p,q,a,b,k)$ and let $C\ge0$ be a cube
correlation constant for $(p,k,a,b)$. Let $n,M\in\N$, $V\in R_n$, $h\in(\Cy q^n)^M$ and $\tau\in\R$
with $\Delta_h(V)\le\tau$; let $G$ be a finite group, $\pi\colon G\to\Cy q^n$ a surjective
homomorphism, $P\colon G\to\T$ a polynomial of degree at most $k$ and $F\colon\C^{\Cy q^M}\to\C$ any
map. With $\rho_y$ as in \cref{sec:patterns-laws} for $V$ and $h$, the table read by $F$ at $x\in G$ is
\[
\e\Phi\rho_{\pi x}=\big(\e(\Phi(V(\pi x+\textstyle\sum_it_ih_i)))\big)_{t\in\Cy q^M},
\]
and
\begin{equation}\label{eq:obstruction}
\Big\lvert\Ex_{x\in G}\e(\Phi(V(\pi x)))\overline{\e(P(x))}\Big\rvert-(1+C)\tau\le
(2+C2^{k+2})\Ex_{x\in G}\big\lvert\e(P(x))-F(\e\Phi\rho_{\pi x})\big\rvert.
\end{equation}
\item Let $q=p^e$ with $e\ge1$, let $k,a,b\ge1$ with $k+1\le pa+b$ and $k+1\le a+pb$, and let an
admissible family for $(p,q,a,b,k)$ exist. Let $m\ge1$ and let $(G_i)_{i\in I}$ be a family of
small finite groups with $I$ small such that for every $n\in\N$ some $G_i$ has a surjective
homomorphism onto $\Cy q^n$. Then $\SI mk(G_\bullet)$ fails.
\item Let $m\ge1$, $k\ge2$ and let $(G_i)_{i\in I}$ be a family of small finite groups killed by $m$,
with $I$ small, such that $\SI mk(G_\bullet)$ holds. Then for every prime $p$ dividing $m$ the
numbers $\card{\pim{(G_i)}p}$ ($i\in I$) are bounded, and so are the numbers $\card{\prim{(G_i)}p}$
if $p+2<k$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By affine invariance $\rho_0\in R_M$. For every $\theta\colon\C^{\Cy q^M}\to\T$,
\begin{equation*}
\Big\lvert\Ex_{y}\e(\Phi(\rho_y(0)))\overline{\e(\theta(\e\Phi\rho_y))}\Big\rvert\le(1+C)\tau+
C\,\Ex_{c_0,c'}\Big\lvert\e\Big(\sum_S(-1)^{k+1-\card S}\theta(\e\Phi\rho_{c_0+c'_S})\Big)-1\Big\rvert
=:(1+C)\tau+C\xi'.
\tag{$\ast$}
\end{equation*}
Indeed, for $\abs g\le1$ the expectations of $g$ under the pattern law and the model law differ by at
most $\Delta_h(V)\le\tau$. For
$g_1(\omega)=\e(\Phi(\omega(\emptyset)(0)))\overline{\e(\theta(\e\Phi\omega(\emptyset)))}$ they are the
left sides of $(\ast)$ and of the model estimate (ii), and for $g_2-1$, where
$g_2(\omega)=\abs{\e(\sum_S(-1)^{k+1-\card S}\theta(\e\Phi\omega(S)))-1}\in[0,2]$, this bounds the
expectation on the right of (ii) by $\xi'+\tau$; as $C\ge0$, (ii) gives $(\ast)$.

Let $u$ be the expectation on the right of \eqref{eq:obstruction}, choose $\theta(o)\in\T$ with
$\abs{z-\e(\theta(o))}\le2\abs{z-F(o)}$ whenever $\abs z=1$, and let
$U(x)=\e(\theta(\e\Phi\rho_{\pi x}))$, so that $\Ex_x\abs{\e(P(x))-U(x)}\le2u$ and the left side of
\eqref{eq:obstruction} plus $(1+C)\tau$ is at most $\abs{\Ex_x\e(\Phi(V(\pi x)))\overline{U(x)}}+2u$.
As $\pi$ and $\pi^{k+2}$ carry uniform measure to uniform measure, this absolute value is the left
side of $(\ast)$, and $\xi'$ is the mean over uniform $c\in G^{k+2}$ of
$\abs{\e(\sum_S(-1)^{k+1-\card S}\theta(\e\Phi\rho_{\pi x_S}))-1}$, $x_S=c_0+\sum_{i\in S}c_{i+1}$.
Subtracting the alternating sum of $P$ at the $x_S$, which vanishes, gives
$\xi'\le\sum_S\Ex_c\abs{\e(P(x_S))-U(x_S)}\le2^{k+2}u$, so the left side of \eqref{eq:obstruction}
is at most $C2^{k+2}u+2u$.

(b) Suppose $\SI mk(G_\bullet)$ holds, fix an admissible $R$ and let $c=\cpk pk$, so that
$0<c/j\le2^{1-k}$ for $j\ge1$ (proof of \cref{thm:quotient-failure}). Apply $\SI mk(G_\bullet)$
with $\eta=1/p$ and the positive nonincreasing $\epsilon(j)=c/(2(j+1))$, let $M$ be the number it
gives, and take $n$ with $4\Tst M<p^n$ and a surjective homomorphism $\pi\colon G_i\to\Cy q^n$. \Cref{lem:translated-family} with $1/4$ in place of $\eta$ and
\cref{lem:lift-failure} with $w=1/p$, $a(0)=0$ and $a(j)=c/j$ for $j\ge1$ give $f\colon G_i\to\C$
with $\abs f=1$, $\unorm f{k+1}\ge1/p$ and a set $H$ of at least $\frac34\card{G_i}^M$ tuples, which
meets the set of at least $\frac12\card{G_i}^M$ tuples given by $\SI mk(G_\bullet)$; at a common
tuple the witnesses $j$, $P$, $F$ of the latter have $1/j\le\abs{\Ex_xf(x)\overline{\e(P(x))}}$ and
error at most $c/(2(j+1))<c/j=\min(c/j,2^{1-k})$, against \cref{lem:lift-failure}.

(c) If the numbers $\card{\pim{(G_i)}p}$ are unbounded, \cref{lem:surjections}(d) gives surjections
of the $G_i$ onto every $\Cy{p^2}^n$, and (b) for the square family ($p,k\ge2$) contradicts
$\SI mk(G_\bullet)$. If $p+2<k$ and the numbers $\card{\prim{(G_i)}p}$ are unbounded,
\cref{lem:surjections}(c) gives surjections onto every $\Cy p^n$, and (b) for the field family
($k\ge p+3$) contradicts it.
\end{proof}

\begin{corollary}\label{cor:centred-test}
Let $p$ be a prime, $k\in\N$ and
$\Tstc M=8(1+\Cpk pk)^2(M+1)^2(M+2k+4)\,p^{M+2k+4+5\Eexp M}$ for $M\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $k\ge1$, let $q,e,a,b$ and $R$ be as in \cref{lem:translated-family}, $M,n\in\N$ and $\eta\in\R$ with
$\Tstc M\le\eta p^n$, $m\ge1$, $G$ a small finite group and $\varpi\colon G\to\Cy q^n$ a surjective
homomorphism. Then there is $f\colon G\to\C$ with $\abs{f(x)}=1$ for all $x$ satisfying (a)--(c) of
\cref{thm:quotient-failure}. The conclusion of \cref{thm:quotient-failure} also holds under its
hypotheses on $p,r,k,M,m,G,\pi$ when $\Tstc M\le\eta p^n$, with no condition on $\gamma$.
\item Some $\gamma\in\N$ has $(1+2\Cpk pk)^2\le2^\gamma$. Under the hypotheses of
\cref{thm:quotient-failure} on $p,r,k,\gamma,M,m,G$, for every real $\rho>0$, every $n\in\N$ with
$n\ge\Dgam\gamma(M+1)^{k-1}+\log(1/\rho)/\log p$ and every surjective homomorphism
$G\to\Cy{p^r}^n$ the conclusion of \cref{thm:quotient-failure} holds with $\eta=\rho$. The same
holds under the hypotheses on $p,r,k,M,m,G$ alone when $n\ge\Dtest(M+1)^{k-1}+\log(1/\rho)/\log p$.
\item Under the hypotheses of \cref{thm:quotient-failure} there is $f\colon G\to\C$ with
$\abs{f(x)}=1$ for all $x$ and $\unorm f{k+1}\ge1/p$ such that at most $\eta\card G^M$ tuples
$h\in G^M$ admit an integer $j$ with $1\le j\le M$, a polynomial $P\colon G\to\T$ of degree at most
$k$ with $\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/j$ and a map $F\colon\C^{\Cy m^M}\to\C$ with
$\Ex_x\abs{\e(P(x))-F(\Wt hf(x))}\le\cpk pk/(2(j+1))$.
\item Let $l\ge1$, let $v$ be the exponent of $p$ in $l$, let $G$ be a small finite group killed by
$l$, and let $\gamma,M,\eta,n,m$ be as in \cref{thm:quotient-failure}. If $k\ge p+3$ and
$\card{\prim Gp}>p^{v(n\tm1)}$, or if $k\ge2$, $v\ge1$ and $\card{\pim Gp}>p^{(v-1)(n\tm1)}$, then
there is $f\colon G\to\C$ with $\abs{f(x)}=1$ for all $x$ satisfying (a)--(c) of
\cref{thm:quotient-failure}.
\item Let $k\ge1$, let $q,e,a,b$ and $R$ be as in \cref{lem:translated-family}, $M\ge1$, $n\in\N$ and
$\lambda,\eta\in\R$ with $\lambda>0$ and
$2(1+\Cpk pk)^2M^2\lambda^{-2}(M+2k+4)\,p^{M+2k+4+5\Eexp M}\le\eta p^n$. Then the conclusion of
\cref{lem:translated-family} holds with $(1-\lambda)/((2+2^{k+2}\Cpk pk)j)$ in place of $\cpk pk/j$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Run the proof of \cref{lem:translated-family} with $\tau=1/(2(1+\Cpk pk)(M+1))$, so that the
loss in (2) is at most $\Tstc M/p^n\le\eta$, and with \eqref{eq:obstruction} for $V'$ and the
identity of $\Cy q^n$ in place of (4): its left side is at least $1/j-(1+\Cpk pk)\tau\ge1/(2j)$.
Then \cref{lem:lift-failure} with $a(0)=0$ and $a(j)=\cpk pk/j\le2^{1-k}$ for $j\ge1$ gives the first statement, and the families and reductions of the
proof of \cref{thm:quotient-failure} give the second.
(b) Such $\gamma$ exist as the powers of $2$ are unbounded. The condition on $n$ is equivalent to
$p^{\Dgam\gamma(M+1)^{k-1}}\le\rho p^n$, the second test. With
$Y=(M+1)^{k-1}\ge M+1$, the bounds $\Eexp M\le Y\Eexp0$, $M+2k+4\le(M+1)(2k+4)$ and
$(M+1)^3\le p^{3M}$ give $\Tst M\le\Tst0^Y\le p^{\Dtest Y}$, and the same computation turns the
condition with $\Dtest$ into the first test.
(c) Such tuples lie outside the set $H$ of \cref{thm:quotient-failure}(c), as
$\cpk pk/(2(j+1))<\cpk pk/j$.
(d) \Cref{lem:surjections}(c), resp.\ (d), with $l$ in place of $m$ and $N=n$, gives a surjective
homomorphism $G\to\Cy p^n$, resp.\ $G\to\Cy{p^2}^n$, to which \cref{thm:quotient-failure} applies
with $r=1$, resp.\ $r=2$.
(e) Run the proof of (a) with $\tau=\lambda/((1+\Cpk pk)M)$: the loss in (2) is at most $\eta$ by
the test, and $1/j-(1+\Cpk pk)\tau\ge(1-\lambda)/j$ for
$1\le j\le M$.
\end{proof}

\section{An Abramov shift with a non-Abramov factor}\label{sec:shift}

This section proves \cref{thm:C} and the clauses (a)--(c) of \cref{thm:A}. The construction follows the
suggestion of \cite[Remark~5.11, pp.~52--53]{JSTFive} to take a generic ergodic component of Haar
measure on a space of morphisms.

We keep the notation of \cref{sec:patterns-laws}. Let $p$ be a prime, $q\ge1$, and let $R$ be an
affine family. Let $\Omega=E^{\Lm q}$, $E$ discrete, carry the product topology, its Borel
$\sigma$-algebra and the shift action of $\Lm q$ (\cref{def:auxiliary}(b)). Let
$\iota_n\colon\Cy q^n\to\Lm q$ extend by zero, $V_n=V\circ\iota_n$ for $V\in\Omega$, and
\[
Y=\{V\in\Omega:V_n\in R_n\text{ for all }n\},\qquad
D=\{V\in Y:V_M\in\Dpat1M\text{ for all }M\}.
\]
Let $\Haar_Y,\Haar_D$ be the normalised Haar measures of these compact groups, as measures on
$\Omega$, and $\nu_\omega$ the image of $\Haar_D$ under $u\mapsto\omega+u$. For $M\le n$ let
$h=(e_0,\dots,e_{M-1})$ consist of the first $M$ standard basis vectors of $\Cy q^n$. For $s\in\N$ let $\lambda^s_{h,W}$ and $\mu^s_\rho$ be defined as $\lambda_{h,W}$ and $\mu_\rho$ with
$\cube s$ in place of $\cube{k+1}$, and for $\varpi\colon\cube s\to E^{\Cy q^M}$ put
$Z^{s,\varpi}_{M,n}(V)=\lambda^s_{h,V_n}(\varpi)-\mu^s_{V_M}(\varpi)$; here $\rho_0=V_M$, so
$\sum_\varpi\abs{Z^{k+1,\varpi}_{M,n}(V)}=\Delta_h(V_n)$.

\begin{lemma}\label{lem:haar-coset}
Let $p$ be a prime, $q\ge1$, and let $R$ be an affine family.
\begin{enumerate}[label=(\alph*)]
\item $Y$ and $D$ are closed subgroups of $\Omega$, and $T_\gamma V\in Y$ and $T_\gamma V-V\in D$
for all $V\in Y$ and $\gamma\in\Lm q$. For every $\omega\in Y$, $\nu_\omega$ is a probability measure
invariant under every $T_\gamma$.
\item If $q=p^e$ with $e\ge1$, $a,b,k\in\N$ and $R$ is admissible for $(p,q,a,b,k)$, there is $\omega\in Y$ such that $\nu_\omega$-almost every $V$ lies in $Y$ and satisfies
$Z^{s,\varpi}_{M,n}(V)\to0$ as $n\to\infty$ for $s\in\{0,k+1\}$, every $M\in\N$ and every
$\varpi\colon\cube s\to E^{\Cy q^M}$.
\item If $\omega\in Y$ and $\nu_\omega$-almost every $V$ satisfies the convergence of (b) for $s=0$,
every $M$ and every $\varpi$, then the shift action is ergodic for $\nu_\omega$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The defining conditions restrict finitely many coordinates, so $Y$ and $D$ are closed subgroups.
For $V\in Y$, every map $t\mapsto V(\phi(t)+c)$ with $\phi\colon\Cy q^r\to\Lm q$ a homomorphism lies
in $R_r$, being an affine restriction of some $V_N$. With $\phi=\iota_n$, $c=\gamma$ this gives
$T_\gamma V\in Y$, and $Q(t,u)=V(\iota_M(t)+u\gamma)$ lies in $R_{M+1}$ with
$Q(\cdot,1)-Q(\cdot,0)=(T_\gamma V-V)_M$, so $T_\gamma V-V\in D$. Thus $T_\gamma$ is a continuous
automorphism of $D$ and preserves $\Haar_D$, and
$T_\gamma(\omega+u)=\omega+(T_\gamma\omega-\omega)+T_\gamma u$ shows that $\nu_\omega$ is invariant.

(b) For $W\in R_n$ and $M\le n$ let $W_M(t)=W(t,0)$. As $W\in R_n$ is the image of
$W\circ\varrho_n\in Y$, $\varrho_n\colon\Lm q\to\Cy q^n$ the projection onto the first $n$
coordinates, $V\mapsto V_n$ takes $\Haar_Y$ to the uniform measure on $R_n$. Let $\chi_W(c)$ be the
indicator that the pattern $(\rho_{c_0+c'_S})_S$ of $W\in R_n$ at $c=(c_0,c')$ is $\varpi$, minus
$\mu^s_{W_M}(\varpi)$; then
$\int(Z^{s,\varpi}_{M,n})^2d\Haar_Y=\Ex_{c,\tilde c}\Ex_{W\in R_n}\chi_W(c)\chi_W(\tilde c)$. The
pattern at $c$ is $(W_M+\kappa_{\le S})_S$ for the M\"obius coefficients
$\kappa_I\in\Dpat1M\cap\Dpat{\card I}M$ of $S\mapsto\rho_{c_0+c'_S}-\rho_0$. If the $M+2(s+1)$ vectors
$(h,c,\tilde c)$ have a left inverse $(P_0,P_1,P_2)$ over $\Cy q$, reading off the coordinates
along $h$, $c$ and $\tilde c$, then
$W\mapsto(W_M,\kappa(W,c),\kappa(W,\tilde c))$ maps $R_n$ onto $R_M\times\mathcal K\times\mathcal K$,
$\mathcal K=\prod_I(\Dpat1M\cap\Dpat{\card I}M)$. Indeed $\rho'\circ P_0$ realises $W_M=\rho'$ with
vanishing coefficients. For nonempty $I$ and
$\kappa_I=\sum_{K\subseteq I}(-1)^{\card I-\card K}Q(\cdot,\ind K)$, $Q\in R_{M+\card I}$, put
$W'(y)=\sum_{K\subseteq I}(-1)^{\card I-\card K}Q(P_0y,\sigma_K(P_1y))$, $\sigma_K$ keeping the
coordinates along $c'_i$, $i\in K$, and setting the others to $0$; for $I=\varnothing$, using
$\kappa_\varnothing=Q(\cdot,1)-Q(\cdot,0)\in\Dpat1M$ with $Q\in R_{M+1}$, put
$W'(y)=Q(P_0y,\pi_0(P_1y))-Q(P_0y,0)$, $\pi_0$ the coordinate along $c_0$. Then $W'\in R_n$ by affine
invariance and $W'=0$ where $P_1=0$, so $W'_M=0$ and its coefficients along $\tilde c$ vanish, while
by inclusion and exclusion its coefficients along $c$ are $\kappa_I$ at $I$ and $0$ elsewhere.
Exchanging $c$ and $\tilde c$ and summing realises every triple. Given $W_M$ the two centred indicators are thus independent, each of mean zero, and the
inner average vanishes; without a left inverse it is at most $1$. Independent reductions modulo $p$
give a left inverse, and adding the $2(s+1)$ reduced vectors one at a time, each lies in the span of the previous ones with probability at
most $p^{M+2(s+1)-n}$, so
\[
\int\big(Z^{s,\varpi}_{M,n}\big)^2d\Haar_Y\le 2(s+1)\,p^{M+2(s+1)-n},
\]
which is summable in $n$, so $Z^{s,\varpi}_{M,n}\to0$ $\Haar_Y$-almost everywhere for each of the
countably many $(s,M,\varpi)$. Let $\mathcal N$ be a measurable $\Haar_Y$-null set containing these
failures and $\Omega\setminus Y$. By Tonelli's theorem and the invariance of $\Haar_Y$ under
$D\subseteq Y$, $\int\nu_\omega(\mathcal N)\,d\Haar_Y(\omega)=\Haar_Y(\mathcal N)=0$; choose $\omega\in Y$
with $\nu_\omega(\mathcal N)=0$.

(c) For $N\in\N$, $\mathcal T\subseteq E^{\Cy q^N}$ and $C=\{V:V_N\in\mathcal T\}$ let $\ell(V)$ be the probability that $V_N+\kappa\in\mathcal T$ for
$\kappa$ uniform in $\Dpat1N$. For $s=0$ the pattern of $V_n$ at $c_0$ is $(T_{\iota_n(c_0)}V)_N$, so
$\abs{\Ex_x\ind C(T_{\iota_n(x)}V)-\ell(V)}\le\sum_\varpi\abs{Z^{0,\varpi}_{N,n}(V)}\to0$ almost surely,
and $\ell(V)=\ell(\omega)$ almost surely since $V_N-\omega_N\in\Dpat1N$. For an invariant event $B$,
$\int\ind B\cdot\ind C\circ T_\gamma\,d\nu_\omega=\nu_\omega(B\cap C)$; averaging over
$\gamma\in\iota_n(\Cy q^n)$ and dominated convergence give
$\nu_\omega(B\cap C)=\nu_\omega(B)\ell(\omega)=\nu_\omega(B)\nu_\omega(C)$. These cylinders form a
$\pi$-system generating the $\sigma$-algebra, as $\Lm q=\bigcup_N\iota_N(\Cy q^N)$, so
$\nu_\omega(B)=\nu_\omega(B)^2$.
\end{proof}

\begin{theorem}\label{thm:shift}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $e\ge1$, $q=p^e$, and $a,b,k\ge1$ with $k+1\le pa+b$ and $k+1\le a+pb$. If
some affine family is admissible for $(p,q,a,b,k)$, then there is a factor map
(\cref{def:abramov}(b)) from an ergodic standard Borel $\Lm q$-system on a small set that is Abramov
of order at most $k$ to an ergodic standard Borel $\Lm q$-system on a small set that is of order at
most $k$ and not Abramov of order at most $k$.
\item Let $p$ be a prime and $e,k\in\N$ with $e=1$ and $p+3\le k$, or $2\le e$ and $2\le k$. Then the
conclusion of (a) holds with $\Lm{p^e}$ in place of $\Lm q$.
\item Let $\Gamma,\Gamma'$ be small groups, $\psi\colon\Gamma\to\Gamma'$ a surjective homomorphism and
$k\in\N$. If the conclusion of (a) holds with $\Gamma'$ in place of $\Lm q$, then
$\NAb k(\Gamma,\{\gamma:\psi(\gamma)=0\})$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $R$ be admissible, $\omega$ as in \cref{lem:haar-coset}(b) and $\nu=\nu_\omega$, an invariant
ergodic probability on the standard Borel space $\Omega$ by \cref{lem:haar-coset}(a),(c).

First, $(\Omega,\nu)$ is Abramov. The
continuous $P\colon\Omega\to\T$ whose alternating sums
$\sum_{S\subseteq\nset{k+1}}(-1)^{k+1-\card S}P(T_{\gamma_S}V)$ vanish for all $V\in Y$ and
$\gamma\in\Lm q^{k+1}$ form a group $L$ of polynomials of degree at most $k$ of the action, as $\nu(Y)=1$, so the
span of $\e\circ L$ is a $*$-algebra containing $1$. For $\delta\in\Lm q$ and $g$ one of
$(u,v,w)\mapsto\rep[p^2]u/p^2,\rep[p]v/p,\rep[p^2]w/p^2$, the map $V\mapsto g(V(\delta))$ lies in $L$,
since for $\delta$ and all $\gamma_i$ in $\iota_N(\Cy q^N)$ its alternating sum is one of the
polynomial $g\circ V_N$ of degree at most $k$. These maps separate points, so by the Stone--Weierstrass theorem the span of
$\e\circ L$ is dense in $C(\Omega)$, hence in $L^2(\nu)$.

Next, put $\Pi(V)=(\e(\Phi(V(\gamma))))_{\gamma\in\Lm q}\in\C^{\Lm q}$ and $\mu=\Pi_*\nu$. The map $\Pi$
is measurable and $\Pi\circ T_\gamma=T_\gamma\circ\Pi$ everywhere, so $\mu$ is an invariant
probability on the standard Borel space $\C^{\Lm q}$, $\Pi$ is a factor map, and $\mu$ is ergodic
as $\nu$ is. By \cref{lem:facts}(d),(e), $\mu$ has order at most $k$.

Finally, $\mu$ is not Abramov. Suppose it is, and let $g(x)=x_0$ if $\abs{x_0}\le1$ and $g(x)=0$
otherwise, so that $g(\Pi(V))=\e(\Phi(V(0)))$ has modulus $1$. If $g$ were orthogonal to
$\e\circ P$ for every polynomial $P$ of degree at most $k$, approximation by phases would give
$\int\abs g^2d\mu=0$; so fix $P$ with $\beta_0=\abs{\int g\,\overline{\e\circ P}\,d\mu}>0$. Let $C\ge0$
be a cube correlation constant for $(p,k,a,b)$ (input (i) of \cref{sec:patterns-laws}) and $K=2+C2^{k+2}$. The
conditional expectations of $\e\circ P$ on the $\sigma$-algebras of the coordinates in
$\iota_M(\Cy q^M)$ converge in $L^1(\mu)$, so there are $M$ and $F\colon\C^{\Cy q^M}\to\C$ such that
$H(x)=F((x_{\iota_M(t)})_t)$ is measurable and integrable with $\int\abs{\e\circ P-H}\,d\mu<\beta_0/(4K)$.
As $\nu$ is invariant and there are countably many tuples, for almost every $V\in Y$ and every $n$
the map $x\mapsto P(\Pi(T_{\iota_n(x)}V))$ is a polynomial of degree at most $k$ on $\Cy q^n$, and
for $n\ge M$, \eqref{eq:obstruction} for $V_n$, the identity of $\Cy q^n$, this polynomial, the
directions $h$ and the decoder $F$, which reads $H(\Pi(T_{\iota_n(x)}V))$, gives with
$\Delta_n(V)=\Delta_h(V_n)$
\[
\Big\lvert\Ex_{x}\e(\Phi(V(\iota_nx)))\overline{\e(P(\Pi T_{\iota_nx}V))}\Big\rvert
-(1+C)\Delta_n(V)\le K\,\Ex_x\abs{\e(P(\Pi T_{\iota_nx}V))-H(\Pi T_{\iota_nx}V)}.
\]
By invariance of $\nu$ the average inside the absolute value integrates to
$\int g\,\overline{\e\circ P}\,d\mu$, so the left side integrates to at least
$\beta_0-(1+C)\int\Delta_n\,d\nu$, and the right side to $K\int\abs{\e\circ P-H}\,d\mu<\beta_0/4$.
But $\Delta_n\le2$ tends to $0$ $\nu$-almost everywhere by the choice of $\omega$, so
$\int\Delta_n\,d\nu\to0$, a contradiction.

(b) For $e=1$ use the field family, admissible for $(p,p,2,k-p-1,k)$; for $e\ge2$ the square family,
admissible for $(p,p^2,1,k-1,k)$ (\cref{sec:patterns-laws}). The inequalities of (a) follow from $p\ge2$ and the bounds on $k$.
Apply (a) with $q=p$, resp.\ $q=p^2$, then (c) with the reduction $\psi\colon\Lm{p^e}\to\Lm q$ of each
entry, which is onto; a witness of $\NAb k(\Lm{p^e},\{\gamma:\psi(\gamma)=0\})$ gives the
conclusion of (a) for $\Lm{p^e}$.

(c) Let $\Gamma$ act through $\psi$; the kernel fixes every point. Since $\psi$ is onto, invariant
sets and polynomials of degree at most $k$ are the same for $\Gamma$ and $\Gamma'$ (tuples of
$\Gamma'$ lift), so ergodicity, the Abramov property and its failure pass to $\Gamma$. Order at most
$k$ for $\Gamma$ follows from \cref{lem:facts}(d) for the source and from \cref{lem:facts}(e) for the target.
\end{proof}

\subsection{Proof of Theorem C}\label{sec:proof-C}

Let $p$, $r$, $k$ be as in \cref{thm:C} and $\psi\colon\Gamma\to\Lm{p^r}$ surjective. By
\cref{thm:shift}(b) with $e=r$ the conclusion of \cref{thm:shift}(a) holds for $\Lm{p^r}$, and
\cref{thm:shift}(c) gives $\NAb k(\Gamma,\{\gamma:\psi(\gamma)=0\})$. \qed

\subsection{Proof of Theorem A}\label{sec:proof-A}

The common right side of \cref{thm:A}(a)--(c) is $\AdmG k(\Gamma)$ (\cref{def:abramov}(e)).

Step 1 (the countable case). Let $\Gamma$ be small, countable and killed by some $m\ge1$, and let
$k\in\N$. The subgroups generated by the first $n+1$ terms of an enumeration of $\Gamma$ are finite,
being finitely generated and killed by $m$, and exhaust $\Gamma$, so $\Ab k(\Gamma)\Leftrightarrow\AbB
k(\Gamma)$ by \cref{lem:reduction-facts}(a), and for $k\le1$ both hold by
\cref{lem:reduction-facts}(b),(c). Let $k\ge2$ and let $\AdmG k(\Gamma)$ hold. For a prime $p$, $r\ge2$
with $k\le p+2$ and a small countable group $G$ killed by $p^r$ with $pG$ finite,
\cref{prop:cyclic-abramov}(b) with $m=p^r$, whose hypothesis is supplied by
\cref{prop:cyclic-abramov}(a), gives $\AbB k(G)$; so \cref{prop:elementary}(d) gives
$\AbB k(\Gamma)$, hence $\Ab k(\Gamma)$.

Step 2 (subgroups inherit the criterion). Let $\Gamma$ be a group and $H\le\Gamma$ a subgroup. For
every prime $p$, $\prim Hp=H\cap\prim\Gamma p$ and $\pim Hp\subseteq\pim\Gamma p$, so $\AdmG k(\Gamma)$
implies $\AdmG k(H)$, and $H$ is killed by every $m$ that kills $\Gamma$.

\begin{proposition}\label{lem:dense-subgroup}\label{lem:indicator-coding}
Let $\Gamma$ act on a set $X$ with a $\sigma$-algebra and a measure $\mu$. Say that a subgroup
$H\le\Gamma$ \emph{approximates} the action if for every $\gamma\in\Gamma$, every finite family
$\mathcal E$ of measurable sets and every real $\epsilon>0$ some $\eta\in H$ has
$\mu(T_\eta^{-1}E\triangle T_\gamma^{-1}E)<\epsilon$ for all $E\in\mathcal E$.
\begin{enumerate}[label=(\alph*)]
\item If every $T_\gamma$ is measurable, $(T_\gamma)_*\mu=\mu$ for every $\gamma$, and $\mu$ is finite
with separable measure algebra, that is, there is a countable family $\mathcal D$ of measurable sets
such that for every measurable $B$ and every real $\epsilon>0$ some $D\in\mathcal D$ has
$\mu(B\triangle D)<\epsilon$, then some countable subgroup approximates the action.
\item If $H$ approximates the action and the action of $\Gamma$ is ergodic for $\mu$, so is the
action of $H$.
\item If every $T_\gamma$ is measurable, $(T_\gamma)_*\mu=\mu$ for every $\gamma$ and $H$ approximates
the action, then for every $n\in\N$, $\gamma\in\Gamma^n$, finite family $\mathcal E$ of measurable
sets and real $\epsilon>0$ there is $\eta\in H^n$ with
$\mu(T_{\eta_S}^{-1}E\triangle T_{\gamma_S}^{-1}E)\le\card S\,\epsilon$ for all $S\subseteq\nset n$ and
$E\in\mathcal E$, and every polynomial of degree at most $k$ of the action of $H$ is a polynomial of
degree at most $k$ of the action of $\Gamma$, for every $k\in\N$.
\item Let a group $H$ act on $X$, let $(a_j)_{j\in\N}$ be measurable sets, $Z=(\R^\N)^H$ with the
product $\sigma$-algebra and the shift $(T_\eta z)(\delta,j)=z(\delta+\eta,j)$, and
$\kappa\colon X\to Z$, $\kappa(x)(\eta,j)=\ind{a_j}(T_\eta x)$. Then $\kappa(T_\eta x)=T_\eta\kappa(x)$
and $\kappa(x)(0,j)=\ind{a_j}(x)$ for all $\eta,x,j$. If every $T_\eta$ is measurable, then $\kappa$ is
measurable, and if moreover $H$ is countable and $\mu$ is a probability measure with
$(T_\eta)_*\mu=\mu$ for all $\eta$, then $(Z,\kappa_*\mu)$ is a standard Borel $H$-system.
\item In (d), if every $T_\eta$ is measurable, $\mu$ is a probability measure such that for every
measurable $B$ and real $\epsilon>0$ some $a_j$ has $\mu(B\triangle a_j)<\epsilon$, and the shift
action on $(Z,\kappa_*\mu)$ is Abramov of order at most $k$, then the action on $(X,\mu)$ is Abramov
of order at most $k$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The map $\Phi(\gamma)=\big(\mu(T_\gamma^{-1}A\triangle B)\big)_{(A,B)\in\mathcal D^2}$ takes values in
the metrisable second countable space $\R^{\mathcal D^2}$, so $\Phi(\Gamma_0)$ is dense in $\Phi(\Gamma)$
for a countable $\Gamma_0\subseteq\Gamma$, and the subgroup $H$ generated by $\Gamma_0$ is countable.
Given $\gamma$, $\mathcal E$ and $\epsilon$, choose for $E\in\mathcal E$ sets $A_E,B_E\in\mathcal D$ with
$\mu(E\triangle A_E)<\epsilon/5$ and $\mu(T_\gamma^{-1}A_E\triangle B_E)<\epsilon/5$, and $\eta\in\Gamma_0$
with $\abs{\Phi(\eta)(A_E,B_E)-\Phi(\gamma)(A_E,B_E)}<\epsilon/5$ for all $E$; the triangle inequality
through $T_\eta^{-1}A_E$, $B_E$ and $T_\gamma^{-1}A_E$ and the invariance give
$\mu(T_\eta^{-1}E\triangle T_\gamma^{-1}E)<\epsilon$.

(b) If $\mu(T_\eta^{-1}B\triangle B)=0$ for all $\eta\in H$, then for $\gamma\in\Gamma$ and $\epsilon>0$
an $\eta\in H$ approximating $\gamma$ on $\{B\}$ gives $\mu(T_\gamma^{-1}B\triangle B)<\epsilon$. So
$B$ is invariant modulo null sets for $\Gamma$, and $\mu(B)=0$ or $\mu(X\setminus B)=0$.

(c) Choose $\eta_i\in H$ approximating $\gamma_i$ within $\epsilon$ on the sets
$T_{\gamma_T}^{-1}E$ ($T\subseteq\nset n$, $E\in\mathcal E$); induction on $\card S$ and the
invariance of $\mu$ give the bound $\card S\,\epsilon$. For a polynomial $P$ of degree at most $k$ of
the action of $H$ and $\gamma\in\Gamma^{k+1}$ let
$A(x)=\sum_{S\subseteq\nset{k+1}}(-1)^{k+1-\card S}P(T_{\gamma_S}x)$; for $\delta,\epsilon>0$ let $\mathcal E$ consist of
the preimages under $P$ of finitely many open balls of radius $\delta/2$ covering $\T$, and take
$\eta$ as above for the tolerance $\epsilon/N$, $N=2^{k+1}(\card{\mathcal E}+1)(k+2)$. Outside a set
of measure less than $\epsilon$ the alternating sum of $P$ at $\eta$ vanishes and $P(T_{\eta_S}x)$,
$P(T_{\gamma_S}x)$ share a ball for every $S$, so $A(x)$ lies within $2^{k+1}\delta$ of $0$; as
$\epsilon$ and $\delta$ are arbitrary, $A=0$ almost everywhere.

(d) The two identities are the laws of the action. Each coordinate $x\mapsto\ind{a_j}(T_\eta x)$ is
measurable, hence so is $\kappa$. If $H$ is countable, $Z$ is a countable product of copies of $\R$,
hence standard Borel, each shift permutes coordinates, and
$(T_\eta)_*\kappa_*\mu=(\kappa\circ T_\eta)_*\mu=\kappa_*\mu$.

(e) The functions $g\circ\kappa$, $g\in L^2(\kappa_*\mu)$, contain every
$c\ind{a_j}=(c\ind{\{z:z(0,j)=1\}})\circ\kappa$, so by the hypothesis on the $a_j$ their closure contains
every simple function and is $L^2(\mu)$. Given $f\in L^2(\mu)$ and $\epsilon>0$, approximate $f$ within
$\epsilon/2$ by some $g\circ\kappa$ and, the shift being Abramov, $g$ within $\epsilon/2$ by
$\sum_ic_i\,\e\circ Q_i$ with polynomials $Q_i$ of degree at most $k$ of the shift. By equivariance the
alternating sums of $P_i=Q_i\circ\kappa$ at $x$ are those of $Q_i$ at $\kappa(x)$, so each $P_i$, measurable
as $\kappa$ is, is a polynomial of degree at most $k$ of the action on $(X,\mu)$, and
$\nrm{f-\sum_ic_i\,\e\circ P_i}_{L^2(\mu)}<\epsilon$.
\end{proof}

Step 3 (sufficiency). Let $\Gamma$ be a small group killed by some $m\ge1$, $k\in\N$ with
$\AdmG k(\Gamma)$, and let $X$, $\mu$ and the action of $\Gamma$ be as in the definition of
$\AbS k(\Gamma)$ (\cref{def:abramov}(c)). By
\cref{lem:dense-subgroup}(a),(b) some countable subgroup $H$ approximates the action, and the action
of $H$ is ergodic. It has order at most $k$: if $f$ is essentially bounded with $\Bs{k+1}(f)=0$ for
$H$ and $g$ is a bounded representative, then $\Bs{k+1}(g)$ for $\Gamma$ lies between $0$
(\cref{lem:facts}(a)) and the infimum of the cube averages of $g$ over the finite subgroups of $H$,
which is $0$, so $g$ and $f$ vanish almost everywhere. By Steps 2 and 1, $\Ab k(H)$ holds. A
countable family $\mathcal D$ as in \cref{def:abramov}(c) is nonempty, as $X$ has an approximant, so
it is the range of a sequence $(a_j)_{j\in\N}$. For $\kappa$, $Z$ as in \cref{lem:dense-subgroup}(d)
for $H$ and $(a_j)$, and $\nu=\kappa_*\mu$, $(Z,\nu)$ is a standard Borel $H$-system, hence countably
generated, with $\kappa$ measurable and equivariant; it is ergodic, as preimages of invariant sets are
invariant modulo $\mu$-null sets, and of order at most $k$ by \cref{lem:facts}(e). By $\Ab k(H)$ it is Abramov of order at most $k$, by
\cref{lem:dense-subgroup}(e) so is the action of $H$ on $(X,\mu)$, and by \cref{lem:dense-subgroup}(c)
the polynomials in its approximating sums are polynomials of degree at most $k$ of the action of
$\Gamma$, so $\AdmG k(\Gamma)$ implies $\AbS k(\Gamma)$.

Step 4 (necessity). Let $\Gamma$ be a small group killed by some $m\ge1$, $k\ge2$, and let $p$ be a
prime with $\prim\Gamma p$ infinite. If $\pim\Gamma p$ is infinite, \cref{lem:surjections}(b) gives
a surjective homomorphism $\psi\colon\Gamma\to\Lm{p^2}$ and \cref{thm:C} with $r=2$ gives
$\NAb k(\Gamma,\{\gamma:\psi(\gamma)=0\})$. If $k\ge p+3$, \cref{lem:surjections}(a) gives a
surjective homomorphism $\psi\colon\Gamma\to\Lm p$ and \cref{thm:C} with $r=1$ gives the same. Such
a witness is one of $\NAb k(\Gamma,\emptyset)$, whose condition on fixed points is empty. So if $\NAb k(\Gamma,\emptyset)$ fails, $\AdmG k(\Gamma)$ holds;
for $k\le1$ it holds by definition.

Step 5 (conclusion). Let $\Gamma$ be a small group killed by some $m\ge1$ and $k\in\N$. If
$\AdmG k(\Gamma)$, then $\AbS k(\Gamma)$ by Step 3. If $\AbS k(\Gamma)$, then
$\Ab k(\Gamma)$, as the algebra generated by countably many generators is countable and approximates
every measurable set in measure. If $\Ab k(\Gamma)$, then $\NAb k(\Gamma,\emptyset)$
fails: in a witness the system $(X,\mu)$ is standard Borel, hence countably generated, ergodic and of
order at most $k$, so it is Abramov of order at most $k$, contrary to the definition. If
$\NAb k(\Gamma,\emptyset)$ fails, then $\AdmG k(\Gamma)$ by Step 4. This proves
\cref{thm:A}(a)--(c). \qed

\section{Sampling, limit and recovery}\label{sec:limit}

From a failure of $\SI mk$ this section builds an ergodic limit action of $\Lm m$
(\cref{prop:failed-limit}) and, under the primary bounds of \cref{thm:B}, a phase correlating with
its function at the origin (\cref{prop:limit-kernel}), read on the quotient of $\Lm m$ by the
kernel of the limit; \cref{sec:recover} returns to the finite groups and proves \cref{thm:B}.

\subsection{Sampled cube averages}\label{sec:limit-sampling}

Fix $m\ge1$, let $\D$ be the closed unit disk, give $\C^{\Cy m^t}$ the supremum metric, and regard
$\Wt hf(x)$, for a finite group $G$ killed by $m$, $f\colon G\to\C$ and $h\in G^t$, as a point of it.
The decoders of \cref{def:recovery} and of the $\epsilon$-witnesses below keep the Euclidean metric.
For $F\colon\C^{\Cy m^t}\to\C$ and $h'\in G^n$, $\Sigma_s(f,F;h,h')$ is $\Gav s(F\circ\Wt hf)$ with the
uniform directions replaced by $y_i=\sum_{j<t}\rep{c_{ij}}h_j+\sum_{j<n}\rep{c'_{ij}}h'_j$ and the
average taken over uniform $c\in\Cy m^{s\times t}$, $c'\in\Cy m^{s\times n}$. Given $a\colon\N\to\N$,
a finite $\mathcal S\subseteq\N$ and finite sets $\mathcal N_t$ of maps $\C^{\Cy m^t}\to\C$, a tuple
$h\in G^N$ is \emph{sampling} for $f$ if
$\abs{\Sigma_s(f,F;h_{<t},h_{[t,t+n)})-\Gav s(F\circ\Wt{h_{<t}}f)}\le1/t$ for all $t\ge1$ and
$n\ge a(t)$ with $t+n\le N$, $s\in\mathcal S$ and $F\in\mathcal N_t$; here $h_{<t}=(h_j)_{j<t}$ and
$h_{[t,t+n)}=(h_{t+j})_{j<n}$.

\begin{lemma}\label{lem:sampling}
Let $m\ge1$.
\begin{enumerate}[label=(\alph*)]
\item There are finite sets $\mathcal N_t$, $t\in\N$, of continuous $t$-Lipschitz maps
$\C^{\Cy m^t}\to\C$ bounded by $1$ on $\D^{\Cy m^t}$ such that for $t\ge1$ every $t$-Lipschitz $F$
with $\abs F\le1$ is within $1/t$ on $\D^{\Cy m^t}$ of some member of $\mathcal N_t$.
\item For every finite $\mathcal S\subseteq\N$ and finite sets $\mathcal N_t$ of maps
$\C^{\Cy m^t}\to\C$ bounded by $1$ on $\D^{\Cy m^t}$ there is $a\colon\N\to\N$ such that for every
finite group $G$ killed by $m$, $f\colon G\to\D$ and $N\in\N$, at most $\card G^N/4$ tuples in $G^N$
are not sampling for $f$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take a finite $1/(t+1)$-net of the compact set of $t$-Lipschitz maps $\D^{\Cy m^t}\to\D$ and
compose with the $1$-Lipschitz coordinatewise map $z\mapsto z/\max(1,\abs z)$. (b) A uniform
$y\in\Cy m^{r\times n}$ lacks a right inverse with probability at most $\sum_{p\mid m}rp^r/p^n$.
For $m=1$ every matrix has a right inverse and every group killed by $m$ is trivial. For $m>1$ and
$r>n$ the bound exceeds $1$. For $r\le n$, reduction modulo the prime divisors of $m$ gives the exact
probability $\prod_{p\mid m}\prod_{i<r}(1-p^{i-n})$ of a right inverse. A matrix with a right
inverse maps $G^n$ onto $G^r$. For fixed $t,s,F$ and $h\in G^t$,
$\Sigma_s-\Gav s$ averages over $(x,c,c')$ the summand minus its mean over $y\in G^s$. In its squared
modulus the cross term of two independent triples vanishes after averaging over $h'$ when the stacked
matrix of $c',c'_1$ has a right inverse, and has modulus at most $4$ otherwise. So the mean square is at most
$b_s(n)=4\sum_{p\mid m}2s\,p^{2s}/p^n\le b_s(0)2^{-n}$, and the error exceeds $1/t$ for a proportion at
most $t^2b_s(n)$ of $G^N$. With $2^{a(t)}\ge2^{t+4}t^2\card{\mathcal N_t}\sum_{s\in\mathcal S}b_s(0)$,
summing over $t$, $n\ge a(t)$, $s$ and $F$ gives at most $\sum_{t\in\N}2^{-t-3}=1/4$.
\end{proof}

\subsection{A limit of failed decodings}\label{sec:limit-failed}

Let $k\in\N$. For $\epsilon\colon\N\to\R$, a finite group $G$, $f\colon G\to\C$ and $M\in\N$, a tuple
$h\in G^M$ is an \emph{$\epsilon$-witness} for $f$ if some $j,P,F$ satisfy the conditions that
\cref{def:recovery}(b) imposes on them for this $h$. For $G$ killed by $m$ and $h\in G^M$ let
$L_h\colon\Lm m\to G$, $L_hv=\sum_{i<M}\rep{v_i}h_i$. For $f\colon G\to\D$ and a homomorphism
$L\colon\Lm m\to G$, the \emph{empirical law} $\nu_{f,L}$ is the law of $x\mapsto(f(x+Lv))_{v\in\Lm m}$
for uniform $x\in G$, on the compact metrisable space $\D^{\Lm m}$ with the shift action;
$\ev_0(\zeta)=\zeta(0)$.

\begin{proposition}\label{prop:failed-limit}
Let $m\ge1$, $k\in\N$ and let $(G_i)_{i\in I}$ be a family of small finite groups killed by $m$, $I$
small, such that $\SI mk(G_\bullet)$ fails. There are $\eta>0$, a nonincreasing $\epsilon\colon\N\to\R$
with $0<\epsilon(j)\le1/(j+1)$, finite sets $\mathcal N_t$ with the properties of
\cref{lem:sampling}(a), $a\colon\N\to\N$, $i\colon\N\to I$, a strictly increasing $M\colon\N\to\N$,
maps $f_j\colon G_{i(j)}\to\D$, tuples $h_j\in G_{i(j)}^{M_j}$ and a Borel probability $\nu$ on
$\D^{\Lm m}$ such that
\begin{enumerate}[label=(\alph*)]
\item for every $j$, $\unorm{f_j}{k+1}\ge\eta$, $h_j$ is not an $\epsilon$-witness for $f_j$, and
$h_j$ is sampling for $f_j$ with respect to $a$, $\{1,k+1\}$ and $(\mathcal N_t)$;
\item $\nu_{f_j,L_{h_j}}\to\nu$ weakly, $\nu$ is shift invariant, $(\D^{\Lm m},\nu)$ is an ergodic
standard Borel $\Lm m$-system and $\eta^{2^{k+1}}\le\Bs{k+1}(\ev_0)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Negating $\SI mk$ gives $\eta>0$ and a positive nonincreasing $\epsilon_0$ such that for every $M$
some $i$ and $f\colon G_i\to\D$ with $\unorm f{k+1}\ge\eta$ have fewer than $\card{G_i}^M/2$
$\epsilon_0$-witnesses, and $\epsilon(j)=\min(\epsilon_0(j),1/(j+1))$ has no more. With
$(\mathcal N_t)$ and $a$ from \cref{lem:sampling} for $\mathcal S=\{1,k+1\}$, some $h\in G_i^M$ is
sampling and no witness, as $1/2+1/4<1$. The laws $\nu_{f,L}$ are shift invariant, since $T_l$ moves
the orbit point at $x$ to that at $x+Ll$; by compactness a subsequence converges to an invariant $\nu$.

For finite $H\le\Lm m$, $\cav{k+1}(H,\ev_0)$ under $\nu_{f,L}$ is $\cav{k+1}(L(H),f)$ for $G$ acting
on itself, as $H^{k+1}\to L(H)^{k+1}$ is onto, hence at least
$\cav{k+1}(G,f)=\Re\Gav{k+1}(f)=\unorm f{k+1}^{2^{k+1}}$ by \cref{lem:facts}(a), as $\Gav{k+1}(f)$ is real
and nonnegative; being continuous in the law, this bound passes to $\nu$ and to the infimum.

Let $E_N$ consist of the sequences supported in $\nset N$ and
$W_t(\zeta)=(\zeta(\sum_{i<t}a_ie_i))_{a\in\Cy m^t}$, $e_i$ the standard generators of $\Lm m$. For $F\in\mathcal N_t$, splitting the
coefficients gives $\cav1(E_{t+n},F\circ W_t)=\Re\Sigma_1(f,F;h_{<t},h_{[t,t+n)})$ under
$\nu_{f,L_h}$, while $\Gav1(F\circ\Wt{h_{<t}}f)=\abs{\int F\circ W_t\,d\nu_{f,L_h}}^2$; with $n=a(t)$
and $M_j\to\infty$, $\Bs1(F\circ W_t)\le\abs{\int F\circ W_t\,d\nu}^2+1/t$. For measurable $\D$-valued
$g,g'$, $\Bs1$ and $\abs{\int\cdot\,d\nu}^2$ move by at most $2\nrm{g-g'}_{L^1(\nu)}$. A $\lambda$-Lipschitz
$F_0$ with $\abs{F_0}\le1$ on $\C^{\Cy m^{t_0}}$, read on the indices $a\in\Cy m^t$ with $a_i=0$ for
$i\ge t_0$, is $t$-Lipschitz for $t\ge\max(1,t_0,\lambda)$, hence $1/t$-close to some
$F\in\mathcal N_t$; so $\Bs1(F_0\circ W_{t_0})\le\abs{\int F_0\circ W_{t_0}\,d\nu}^2+5/t$ for all large $t$. Such functions
are $L^1(\nu)$-dense among measurable $\D$-valued ones: approximate by a function of finitely many
coordinates, then by a Lipschitz function on the compact block, and retract radially. For an
invariant event $A$ this gives $\nu(A)=\Bs1(\ind A)\le\nu(A)^2$.
\end{proof}

\subsection{A factor of bounded order}\label{sec:limit-factor}

Let $\Gamma$ act on $X$ by measurable maps preserving a probability measure $\mu$. For finite $H\le\Gamma$, $s\in\N$ and $G=(G_v)_{v\in\cube s}$, $G_v\colon X\to\C$, put
$\Dual H(G)(x)=\Ex_{h\in H^s}\prod_{v\ne\vo}\cj^{\card v}G_v(T_{h_v}x)$, let $\mathcal K^s_H$ be the
real convex hull of the $\Dual H(G)$ with $G_v$ measurable and $\abs{G_v}\le1$, and call
$u\colon X\to\C$ a \emph{dual limit} for $(H,s)$ if $\nrm{u-b}_{L^2(\mu)}$ is arbitrarily small for
$b\in\mathcal K^s_H$.

\begin{lemma}\label{lem:bounded-factor}
Let $\Gamma$, $X$ and $\mu$ be as above, $E_0\le E_1\le\dots$ finite subgroups of $\Gamma$ and
$t,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For finite subgroups $H\le H'$ and $s\in\N$, $\mathcal K^s_{H'}\subseteq\mathcal K^s_H$, and
$\Dual H(G)\,\Dual H(G')=\Ex_{r\in H^s}\Dual H\big((G_v\cdot G'_v\circ T_{r_v})_v\big)$.
\item For measurable $f\colon X\to\D$ there is a measurable $u\colon X\to\D$ that is a dual limit for
$(E_n,t+1)$ for every $n$, with $\Bs{t+1}(f)\le\Re\int fu\,d\mu$.
\item Let $(E_n)$ be an exhaustion and $u\colon X\to\D$ measurable and a dual limit for $(E_n,t+1)$
for every $n$. Then $\abs{\int wu\,d\mu}^{2^{t+1}}\le\Bs{t+1}(w)$ for every bounded measurable
$w\colon X\to\C$. If $\Gamma$ is countable and $t=k$, the image of $\mu$ under
$\pi(x)=(u(T_\gamma x))_{\gamma\in\Gamma}\in\D^\Gamma$ has order at most $k$ for the shift action.
\item Let $m\ge1$ and suppose that every Borel probability making $\D^{\Lm m}$ with the shift an
ergodic standard Borel $\Lm m$-system of order at most $k$ makes it Abramov of order at most $k$. Then
every $\nu$ making it an ergodic standard Borel $\Lm m$-system with $\Bs{k+1}(\ev_0)>0$ has a
polynomial $P$ of degree at most $k$ with $\int\ev_0\,\overline{\e\circ P}\,d\nu\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Split a uniform tuple in $H'^s$ as $h+r$, with $h\in H^s$, $r\in H'^s$ independent, and write
two independent tuples in $H^s$ as $h,h+r$. (b) The closures of $\mathcal K^{t+1}_{E_n}$ in the unit ball
of $L^2(\mu)$, cut by $\Re\int fv\,d\mu\ge\Bs{t+1}(f)$, contain $\Dual{E_n}(f,\dots,f)$ and decrease
by (a); their least-norm points converge (parallelogram identity) to a common point with a $\D$-valued
representative $u$. (c) Along $y\mapsto T_yx$, $y\in H$, $w\cdot\Dual H(G)$ averages to a
Gowers inner product, so the Gowers--Cauchy--Schwarz and Jensen inequalities give
$\abs{\int w\,\Dual H(G)\,d\mu}^{2^{t+1}}\le\cav{t+1}(H,w)$, which convexity, continuity and
\cref{lem:facts}(b) pass to $u$ and $\Bs{t+1}$. The $\D$-valued dual limits for every $(E_n,t+1)$
are closed under $T_\gamma$, conjugation and products (by (a)) and contain $1=\Dual H(1,\dots,1)$, so
every monomial $q$ in the coordinates $\zeta(\gamma)$ and their conjugates has $q\circ\pi$ among them.
If $\Bs{k+1}(g)=0$ for $\pi_*\mu$, then $\Bs{k+1}(g\circ\pi)=0$ for $\mu$ by equivariance, so
$\int g\,q\,d\pi_*\mu=0$ for these $q$, which span a dense subalgebra of $C(\D^\Gamma)$ by the
Stone--Weierstrass theorem; hence $g=0$ almost everywhere. (d) Take $u$ by (b) for $f=\ev_0$,
$t=k$ and $E_n$ the sequences supported in $\nset n$; by (c) and equivariance $\pi_*\nu$ is an ergodic
standard Borel system of order at most $k$, hence Abramov:
$\nrm{\ev_0-\sum_ic_i\,\e\circ P_i}_{L^2(\pi_*\nu)}<\Bs{k+1}(\ev_0)/2$. As $\ev_0\circ\pi=u$ and the
$-P_i\circ\pi$ are polynomials for $\nu$, vanishing correlations would give
$\Bs{k+1}(\ev_0)\le\Re\int\ev_0\,(u-\sum_ic_i\,\e(P_i\circ\pi))\,d\nu<\Bs{k+1}(\ev_0)/2$.
\end{proof}

\subsection{The limiting kernel}\label{sec:limit-kernel}

\begin{proposition}\label{prop:limit-kernel}
Let $m\ge1$, let $L_j\colon\Lm m\to H_j$, $j\in\N$, be homomorphisms to small finite groups, let
$\mathcal U$ be an ultrafilter on $\N$, and put $K=\{v\in\Lm m:\{j:L_jv=0\}\in\mathcal U\}$, a
subgroup, and $Q=\Lm m/K$. In (a) and (c) let moreover $k\in\N$, $H_j=G_{i(j)}$ for a family $(G_i)_{i\in I}$ of
small finite groups, $I$ small, and $i\colon\N\to I$, such that for every prime $p\mid m$ the numbers
$\card{\pim{(G_i)}p}$, $i\in I$, are bounded, and so are the numbers $\card{\prim{(G_i)}p}$ if
$p+2<k$.
\begin{enumerate}[label=(\alph*)]
\item For every prime $p$ with $\prim Qp$ infinite, $\pim Qp$ is finite and
$k\le p+2$.
\item Let $\mathcal U$ contain every cofinite subset of $\N$ and $f_j\colon H_j\to\D$ with $\nu_{f_j,L_j}\to\nu$ weakly.
Then every $\gamma\in K$ fixes $\nu$-almost every point of $\D^{\Lm m}$.
\item Let $k\ge2$ and let $\nu$ make $\D^{\Lm m}$ with the shift an ergodic standard Borel
$\Lm m$-system such that every $\gamma\in K$ fixes $\nu$-almost every point and
$\Bs{k+1}(\ev_0)>0$. Then $\int\ev_0\,\overline{\e\circ P}\,d\nu\ne0$ for some polynomial $P$ of
degree at most $k$ of the action.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) As $\mathcal U$ is closed under finite intersections, $K$ is a subgroup, $v+K=w+K$ if and only if
$\{j:L_jv=L_jw\}\in\mathcal U$, and $p^rv\in K$ implies $L_jv\in\prim{(H_j)}p$ for
$\mathcal U$-almost every $j$. The group $Q$ is killed by $m$.

We claim that if $\card{a\,\prim{(H_j)}p}\le C$ for all $j$, then $a\,\prim Qp$ is finite. Otherwise
take $x_0,\dots,x_C\in\Lm m$ with $x_l+K\in\prim Qp$ and the classes $ax_l+K$ distinct. The sets of $j$
where $L_jx_l$ is $p$-primary and, for $l\ne l'$, where $L_j(ax_l)\ne L_j(ax_{l'})$ lie in $\mathcal U$;
at any $j$ in their intersection, $aL_jx_0,\dots,aL_jx_C$ are $C+1$ distinct elements of
$a\,\prim{(H_j)}p$.

If $\prim Qp$ is infinite, then $p\mid m$, since otherwise its elements have order dividing $p^r$ and
$m$. The claim with $a=p$ makes $\pim Qp$ finite, and for $k>p+2$ the claim with $a=1$ would make
$\prim Qp$ finite.

(b) The set $Z_\gamma=\{\zeta:T_\gamma\zeta=\zeta\}$ is closed. If $L_j\gamma=0$, $T_\gamma$ fixes
every orbit point $(f_j(x+L_jv))_v$, so $\nu_{f_j,L_j}(Z_\gamma)=1$ for $\mathcal U$-almost
every $j$. As $\mathcal U$ refines the cofinite filter, the portmanteau theorem gives
$\nu(Z_\gamma)\ge\lim_{\mathcal U}\nu_{f_j,L_j}(Z_\gamma)=1$.

(c) Let $u,\pi$ be as in the proof of \cref{lem:bounded-factor}(d). Then $\nu'=\pi_*\nu$ is an
ergodic standard Borel $\Lm m$-system of order at most $k$, and each $\gamma\in K$ fixes
$\nu'$-almost every point, as $T_\gamma\pi=\pi T_\gamma$. As $K$ is countable, $Q$ acts through
representatives on the invariant conull set of points fixed by all of $K$, and trivially elsewhere;
$T_{\gamma+K}=T_\gamma$ almost everywhere, so this is an ergodic standard Borel $Q$-system, of order
at most $k$ by \cref{lem:reduction-facts}(f). As $Q$ is small, countable and killed by $m$, (a),
\cref{thm:A}(a) for countable groups and \cref{lem:reduction-facts}(a) give $\AbB k(Q)$, and a
polynomial of the $Q$-action is one of the $\Lm m$-shift, by its identity on the image in $Q$ of each
tuple. So $\nu'$ is Abramov of order at most $k$, and the last step of the proof of
\cref{lem:bounded-factor}(d), with $\nu'$ in place of $\pi_*\nu$, gives $P$.
\end{proof}

\subsection{Recovering a phase on the finite group}\label{sec:recover}

\subsubsection{Stability}

\begin{proposition}\label{prop:stability}
For $\epsilon\in\R$ put $\delta_0(\epsilon)=\epsilon^2/4$ and, for $r\in\N$,
\[
\delta_{r+1}(\epsilon)=\min\Big(\frac\epsilon2,\ \frac{\delta_r\big(\min(\epsilon^2/224,\,2^{-r}/8)\big)}{4(1+2^{r+2})}\Big).
\]
Let $d\in\N$ and let $\epsilon>0$ be real. Then $\delta_d(\epsilon)>0$, and for every small finite group
$V$ and every $u\colon V\to\C$ with $\abs{u(x)}\le1$ for all $x$ and
$1-\delta_d(\epsilon)\le\Re\Gav{d+1}(u)$ there is a polynomial $P\colon V\to\T$ of degree at most $d$ with
$\Ex_{x\in V}\abs{u(x)-\e(P(x))}\le\epsilon$.
\end{proposition}
\begin{proof}
Positivity of $\delta_d(\epsilon)$ holds by induction on $d$. For $\abs g\le1$, aligning $\e(\theta)$
with $\Ex g$ and the Cauchy--Schwarz inequality give $\Ex\abs{g-\e(\theta)}\le2(1-\abs{\Ex g})^{1/2}$;
as $\Gav1(u)=\abs{\Ex u}^2$, this is the case $d=0$. For the step to $d+1$ put
$\alpha=\min(\epsilon^2/224,2^{-d}/8)$, $\delta=\delta_{d+1}(\epsilon)$, $\beta=2\alpha$. The unit
part $v$ of $u$ ($v=u/\abs u$ where $u\ne0$, $v=1$ elsewhere) has $\Ex\abs{u-v}\le\delta$ and
$\Re\Gav{d+2}(v)\ge1-(1+2^{d+2})\delta$, by $\Re\Gav s(u)\le\Ex\abs u$ and
$\abs{\Gav s(u)-\Gav s(v)}\le2^s\Ex\abs{u-v}$. By $\Gav{d+2}(v)=\Ex_a\Gav{d+1}(v\,\overline{v(\cdot+a)})$
and Markov's inequality more than half of the $a$ satisfy the hypothesis at $(d,\alpha)$, and induction
gives $Q_a$ of degree at most $d$ with $\Ex_x\abs{v(x+a)-\e(-Q_a(x))v(x)}\le\alpha$. Every $h$ is $a+b$
with two such $a,b$, and $R_h(x)=-Q_a(x)-Q_b(x+a)$ has degree at most $d$ and
$\Ex_x\abs{v(x+h)-\e(R_h(x))v(x)}\le\beta$. The defect $R_{h+l}(x)-R_l(x+h)-R_h(x)$ has
$\Ex_x\abs{\e(\cdot)-1}\le3\beta<2^{-d}$, so it is a constant $c(h,l)$ by \cref{lem:separation} with
$e=d-1$ (trivially if $d=0$). Its lift $r(h,l)\in[-\frac12,\frac12)$ has $4\max\abs r\le3\beta<1$, so the
cocycle identity $c(h,l)+c(h+l,n)=c(l,n)+c(h,l+n)$ holds for $r$ in $\R$, and averaging over $n$ gives
$r(h,l)=b(h)+b(l)-b(h+l)$ with $b(h)=\Ex_nr(h,n)$. Then $S_h=R_h+b(h)$ satisfies
$S_{h+l}(x)=S_l(x+h)+S_h(x)$, and $\phi(x)=S_x(0)$ has degree at most $d+1$ and $\phi(\cdot+h)-\phi=S_h$.
By $\abs{\e(b)-1}\le2\pi\abs b$, $w=v\,\e(-\phi)$ moves by at most $(1+\frac32\pi)\beta<7\beta$ in mean
under every shift, so $1-\abs{\Ex w}\le7\beta$, and the mean-alignment estimate at the start of the proof gives $\theta$ with
$\Ex\abs{w-\e(\theta)}\le2(7\beta)^{1/2}\le\epsilon/2$. So $P=\phi+\theta$ works, as
$\Ex\abs{u-v}\le\delta\le\epsilon/2$.
\end{proof}

\subsubsection{From the limit to the finite groups}

\begin{theorem}\label{thm:recovery}\label{lem:recovery-reductions}
Let $m\ge1$ and $k\in\N$, and let $(G_i)_{i\in I}$ be a family of finite groups.
\begin{enumerate}[label=(\alph*)]
\item $\USI mk(G_\bullet)\Leftrightarrow\SI mk(G_\bullet)$.
\item $\SI m0(G_\bullet)$ holds, and if $I$ and the $G_i$ are small and the $G_i$ are killed by $m$,
then $\SI m1(G_\bullet)$ holds.
\item Let $I$ and the $G_i$ be small and the $G_i$ killed by $m$. Suppose that for every measure $\nu$
on $\D^{\Lm m}$ such that $(\D^{\Lm m},\nu)$ is a standard Borel $\Lm m$-system, ergodic, with
$\Bs{k+1}(\ev_0)>0$, there is a polynomial $P$ of degree at most $k$ of the action with
$\int\ev_0\,\overline{\e\circ P}\,d\nu\ne0$. Then $\SI mk(G_\bullet)$ holds. In particular
$\SI mk(G_\bullet)$ holds if for every measure $\nu$ on $\D^{\Lm m}$ such that $(\D^{\Lm m},\nu)$ is a
standard Borel $\Lm m$-system, ergodic and of order at most $k$, the action is Abramov of order at
most $k$.
\item Let $I$ and the $G_i$ be small, the $G_i$ killed by $m$, and $k\ge2$. Then $\SI mk(G_\bullet)$
holds if and only if for every prime $p$ dividing $m$ the numbers $\card{\pim{(G_i)}p}$, $i\in I$,
are bounded and, if $p+2<k$, the numbers $\card{\prim{(G_i)}p}$, $i\in I$, are bounded.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) $\USI mk$ implies $\SI mk$ by forgetting conditions. Conversely, apply $\SI mk$ to $\eta$ and
the positive nonincreasing $\epsilon'<\epsilon$ given by $\epsilon'(0)=\epsilon(0)/2$,
$\epsilon'(n+1)=\min(\epsilon'(n),\epsilon(n+1)/2)$. If $M\ge1$, replace $F$ by $\rho\circ F$, where
$\rho(z)=z/\max(1,\abs z)$ is $1$-Lipschitz, bounded by $1$ and has $\abs{\rho(z)-w}\le\abs{z-w}$
for $\abs w\le1$. If $M=0$, a qualifying $f$ would give $H$ with $\card H\ge1/2$ and hence
$1\le j\le0$; so no $f$ qualifies and $M=1$ works.

(b), first assertion. Given $\eta$ and $\epsilon$ take an integer $M>1/\eta$, $H=G_i^M$ and, for every
$h$, $j=M$, $P=0$ and $F=1$. As $\Gav1(f)=\abs{\Ex f}^2$, $\unorm f1=\abs{\Ex f}\ge\eta\ge1/M$, and
the error is $0<\epsilon(M)$.

(c) Suppose that $\SI mk(G_\bullet)$ fails, take $\epsilon$, $\mathcal N_t$, $a$, $f_l$,
$h_l\in G_{i_l}^{M_l}$ and $\nu$ as in \cref{prop:failed-limit}, indexed by $l$, and put
$\nu_l=\nu_{f_l,L_{h_l}}$. The hypothesis gives $P$; put
$c=\int\ev_0\,\overline{\e\circ P}\,d\nu\ne0$, choose an integer $j_0>4/\abs c$, let
$\drec=\delta_k(\epsilon(j_0))$ be the number of \cref{prop:stability} and
$\delta=\min\big(1/(4j_0),\,\drec/(3\cdot2^{k+1}+2)\big)$.

With $W_t$ and the density shown in the proof of \cref{prop:failed-limit} there are $t_0$, $L\ge0$ and
an $F_0\colon\C^{\Cy m^{t_0}}\to\C$, $L$-Lipschitz for the supremum metric, with $\abs{F_0}\le1$ and
$\int\abs{\e\circ P-F_0\circ W_{t_0}}\,d\nu<\delta$. Take an integer $t>\max(t_0,L,1/\delta)$ and
let $F(z)=F_0((z_{\bar a})_{a\in\Cy m^{t_0}})$, $\bar a$ the extension of $a$ by zeros; then $F$ is
$t$-Lipschitz, $\abs F\le1$ and $F\circ W_t=F_0\circ W_{t_0}$. Choose $F'\in\mathcal N_t$ within
$1/t\le\delta$ of $F$, and let $H\le\Lm m$ be the finite subgroup of sequences vanishing from index
$t+a(t)$ on. By \cref{lem:facts}(c), $\cav{k+1}(H,\e\circ P)\ge\abs{\int\e(P)\overline{\e(P)}\,d\nu}^{2^{k+1}}=1$;
since $\abs{\cav s(H,g)-\cav s(H,g')}\le2^s\int\abs{g-g'}$ for $\abs g,\abs{g'}\le1$,
$\cav{k+1}(H,F\circ W_t)\ge1-2^{k+1}\delta$, and
$\abs{\int\ev_0\,\overline{F\circ W_t}\,d\nu}\ge\abs c-\delta$. By weak convergence there is $l$ with $M_l\ge t+a(t)+j_0$ at which, for $\nu_l$, the
first quantity exceeds $1-2^{k+1}\delta-\delta$ and the second exceeds $\abs c-2\delta$.

Write $f=f_l$, $h=(h_{l,0},\dots,h_{l,t-1})$, $h'=(h_{l,t},\dots,h_{l,t+a(t)-1})$ and
$g=F\circ\Wt hf$. As in the proof of \cref{prop:failed-limit}, splitting the coefficients gives
$\cav{k+1}(H,F\circ W_t)=\Re\Sigma_{k+1}(f,F;h,h')$ for $\nu_l$. The sampling test gives
$\abs{\Sigma_{k+1}(f,F';h,h')-\Gav{k+1}(F'\circ\Wt hf)}\le1/t$, and replacing $F'$ by $F$ changes
each of the two averages by at most $2^{k+1}/t$. So
\[
\Re\Gav{k+1}(g)\ge1-2^{k+1}\delta-\delta-(2^{k+2}+1)\delta=1-(3\cdot2^{k+1}+2)\delta\ge1-\drec,
\]
and \cref{prop:stability} gives $P_l$ of degree at most $k$ on $G_{i_l}$ with
$\Ex\abs{g-\e(P_l)}\le\epsilon(j_0)$. As $\int\ev_0\,\overline{F\circ W_t}\,d\nu_l=\Ex_xf(x)\overline{g(x)}$, $\abs{\Ex_xf(x)\overline{\e(P_l(x))}}\ge\abs c-2\delta-\epsilon(j_0)\ge1/j_0$. Finally let
$\tilde F(w)=F((w_{\bar a})_{a\in\Cy m^t})$ for $w\in\C^{\Cy m^{M_l}}$. As the Euclidean norm dominates
the supremum norm, $\tilde F$ is $t$-Lipschitz, hence $M_l$-Lipschitz,
and $\tilde F(\Wt{h_l}f(x))=g(x)$ because $\sum_r\rep{\bar a_r}h_{l,r}=\sum_{r<t}\rep{a_r}h_{l,r}$.
So $j_0\le M_l$, $P_l$, $\tilde F$ make $h_l$ an $\epsilon$-witness for $f_l$, a contradiction. The hypothesis of
the second sentence of (c) is that of \cref{lem:bounded-factor}(d), whose conclusion is the hypothesis
of the first sentence.

(b), second assertion. By (c) it suffices that the hypothesis of its
first sentence holds for $k=1$; this is \cref{lem:reduction-facts}(d) with $f=\ev_0$, for the
exhaustion of $\Lm m$ by the sequences vanishing from index $n$ on.

(d) Necessity is \cref{prop:obstruction}(c). The proof of (c) uses its hypothesis only for the
limit $\nu$ of \cref{prop:failed-limit}, and for this $\nu$ \cref{prop:limit-kernel} gives $P$
under the bounds and $k\ge2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
By \cref{thm:recovery}(a) we may replace $\USI mk$ by $\SI mk$. If $k\le1$, both sides hold, the left
by \cref{thm:recovery}(b). If $k\ge2$, the right side is the condition of \cref{thm:recovery}(d).
\end{proof}

\subsubsection{Proof of \texorpdfstring{\cref{thm:A}(d)}{Theorem A(d)}}\label{sec:proof-A-family}

Let $m\ge1$ and let $\Gamma$ be a small group killed by $m$; the primary sets of
\cref{sec:conventions} are read for every $p\in\N$ by the same formulas. As $(n\bmod m)g=ng$, the map
$\Cy m^S\to\Gamma$, $a\mapsto\sum_{s\in S}\rep{a_s}s$, is a homomorphism, so every finite
$S\subseteq\Gamma$ lies in a finite subgroup. For a subgroup $H$, $\prim Hp=H\cap\prim\Gamma p$ and
$\pim Hp\subseteq\pim\Gamma p$; hence the numbers $\card{\prim Hp}$, $H$ a finite subgroup, are bounded
if and only if $\prim\Gamma p$ is finite, and the numbers $\card{\pim Hp}$ are bounded if and only if
$\pim\Gamma p$ is finite. For the last converse, if $\pim\Gamma p$ is infinite and $B\in\N$, choose
$B+1$ distinct $y_i\in\pim\Gamma p$ and preimages $x_i\in\prim\Gamma p$, $px_i=y_i$, and only then a
finite subgroup $H$ containing the $x_i$, which gives $y_i\in\pim Hp$ and so $\card{\pim Hp}>B$.
For a prime $p\nmid m$, $\prim\Gamma p\subseteq\{0\}$, as orders divide a power of $p$ and $m$. Now
\cref{thm:B} for the family $\Hfam\Gamma$, killed by $m$ with small index set, is clause (d) of
\cref{thm:A}; this is not circular, since the proof of \cref{thm:B} uses \cref{thm:A} only through
\cref{prop:limit-kernel}, that is, through \cref{thm:A}(a) for countable groups (Step 1 of
\cref{sec:proof-A}). For $k\le1$ both sides hold. For $k\ge2$ the right side of \cref{thm:B} says, by the bounds above, that for every prime $p\mid m$
the set $\pim\Gamma p$ is finite and, if $p+2<k$, so is $\prim\Gamma p$; as $\pim\Gamma p$ is the
image of $\prim\Gamma p$ under multiplication by $p$, this is the criterion of \cref{thm:A}.

\subsection{Consequences}\label{sec:range}

The following is the \emph{Borel form} of \cref{thm:A}: for $m\ge1$, a small group $\Gamma$ killed by
$m$ and $k\in\N$, each of $\AbB k(\Gamma)$ and
$\SI mk(\Hfam\Gamma)$ holds if and only if $\AdmG k(\Gamma)$ (\cref{def:abramov}(e)), the right side
of \cref{thm:A}, holds. Indeed, standard Borel systems are countably generated, so $\AdmG k(\Gamma)$
gives $\Ab k(\Gamma)$ by \cref{thm:A}(a), hence $\AbB k(\Gamma)$; conversely, $\AbB k(\Gamma)$ excludes
a witness of $\NAb k(\Gamma,\emptyset)$, whose system $X$ is standard Borel and not Abramov, so
\cref{thm:A}(c) gives $\AdmG k(\Gamma)$. The second equivalence is
\cref{thm:A}(d) with \cref{thm:recovery}(a).

\begin{corollary}\label{cor:factors}
Let $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $m\ge1$ and let $\Gamma$ be a small group killed by $m$. If $k\le1$ or $\Gamma$ is finite,
the four properties of \cref{thm:A} and $\AbB k(\Gamma)$ hold. If $k\le1$, $\USI mk(G_\bullet)$ holds
for every family $(G_i)_{i\in I}$ of small finite groups killed by $m$ with $I$ small. If $m=1$, the three properties
of \cref{cor:D} hold. If $\eta>1$, no $f\colon G\to\C$ on a finite group $G$ with
$\abs f\le1$ has $\unorm f{k+1}\ge\eta$, since $\unorm fs\le1$ for every $s\in\N$ whenever $\abs f\le1$.
\item Let $G$ be a finite group, $m\ge1$, $\eta>0$ and $M=\lceil1/\eta\rceil$, so that $M\ge1$. If
$k=0$, then for every $f\colon G\to\C$ with $\unorm f1\ge\eta$, with no bound on $\abs f$, and every
$h\in G^M$ there are a polynomial $P$ of degree at most $0$ and an $M$-Lipschitz
$F\colon\C^{\Cy m^M}\to\C$ with $\abs F\le1$ satisfying the two inequalities of
\cref{def:recovery}(a) with $j=M$ and mean absolute error $0$, and $F$ can be taken constant, hence
$0$-Lipschitz; the same holds with an $M$-Lipschitz $F$ at every order $k$, with
$\unorm f{k+1}\ge\eta$, if $G$ is trivial and $m=1$. If $\eta\le1$, the constant $f=\eta$ has
$\abs f\le1$ and $\unorm f{k+1}=\eta$, and $j\ge M$ whenever $j\ge1$ and
$\abs{\Ex_xf(x)\overline{\e(P(x))}}\ge1/j$ for some $P\colon G\to\T$. If $\abs f\le1$ and
$\unorm f{k+1}\ge1$, then for every $h\in G^1$ there are a polynomial $P$ of degree at most $k$ with
$f=\e\circ P$ and a $1$-Lipschitz $F$ with $\abs F\le1$ satisfying these inequalities for $M=j=1$
with mean absolute error $0$.
\item For a prime $p$, $\Ab k(\Lm p)\Leftrightarrow k\le p+2$ and
$\USI pk\big((\Cy p^n)_{n\in\N}\big)\Leftrightarrow k\le p+2$; in particular $\Ab4(\Lm2)$ and
$\USI24\big((\Cy2^n)_n\big)$ hold, and $\Ab5(\Lm2)$ and $\USI25\big((\Cy2^n)_n\big)$ fail.
\item Let $m\ge1$, $j\le k$, let $\Gamma$ be a small group killed by $m$ and $(G_i)_{i\in I}$ a
family of small finite groups killed by $m$ with $I$ small. Each of the four properties of
\cref{thm:A} at $k$ implies the same property at $j$, and $\USI mk(G_\bullet)$ implies
$\USI mj(G_\bullet)$. If the sizes $\card{G_i}$ are bounded, in particular if $I$ is finite,
$\USI mk(G_\bullet)$ holds. For a family of small finite groups killed by $m$ indexed by a disjoint
union $I_1\sqcup I_2$ of small sets, $\USI mk$ holds if and only if it holds for the subfamilies
indexed by $I_1$ and by $I_2$.
\item If $\Gamma$ is a small group killed by some integer $m\ge1$ and $F$ is a small finite group,
then each of $\Ab k$, $\AbS k$, $\AbB k$ and the failure of $\NAb k(\cdot,\emptyset)$ holds for
$\Gamma\times F$ if and only if it holds for $\Gamma$.
\item If $m\ge1$ and $(G_i)_{i\in I}$, $(F_i)_{i\in I}$ are families of small finite groups killed by $m$,
with $I$ small, such that $\card{F_i}$ is bounded in $i$, then $\USI mk\big((G_i\times F_i)_{i\in I}\big)\Leftrightarrow
\USI mk(G_\bullet)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a), (d) The right sides of \cref{thm:A,thm:B} are monotone in $k$, hold if $k\le1$, if $\Gamma$ is
finite or if the sizes $\card{G_i}$ are bounded, and split over $I_1\sqcup I_2$ as boundedness does;
\cref{thm:A,thm:B} and the Borel form give the assertions; for $m=1$, $\adm(1,k)$ holds; and
$\abs{\Gav s(f)}\le1$ if $\abs f\le1$.

(b) For $k=0$, or on the trivial group with $m=1$, $P=0$ and the constant $F=1$ work, as $\unorm f1=\abs{\Ex f}$
and, on the trivial group, $\unorm f{k+1}=\abs{f(0)}$. For the constant $\eta$,
$1/j\le\abs{\Ex_x\eta\,\overline{\e(P(x))}}\le\eta$. If $\abs f\le1$ and $\unorm f{k+1}\ge1$, then
$\Re\Gav{k+1}(f)=1$, so every cube product of $f$ of dimension $k+1$ is $1$; hence $f=\e\circ P$
with $P$ of degree at most $k$, and $F(z)=\rho(z_0)$, with $\rho$ as in the proof of
\cref{thm:recovery}(a) and $z_0$ the coordinate at $a=0$, works.

(c) This is \cref{cor:D} for $m=p$, as $\adm(p,k)$ holds if and only if $k\le p+2$.

(e), (f) For every $p$, $\prim{(\Gamma\times F)}p=\prim\Gamma p\times\prim Fp$ and
$\pim{(\Gamma\times F)}p=\pim\Gamma p\times\pim Fp$, where the second factors are finite and contain
$0$; so $\AdmG k(\Gamma\times F)\Leftrightarrow\AdmG k(\Gamma)$, and \cref{thm:A}(a)--(c) for
$\Gamma\times F$, killed by $m\card F$, and for $\Gamma$, with the Borel form for $\AbB k$, give (e).
In (f) the cardinalities in \cref{thm:B} change by factors between $1$ and the bound on
$\card{F_i}$, which preserves boundedness.
\end{proof}

The properties of \cref{thm:A} pass to subgroups: if $m\ge1$, $\Gamma$ is a small group killed by
$m$, $k\in\N$, $H$ is a subgroup of $\Gamma$ and $\Ab k(\Gamma)$ holds, then $\Ab k(H)$, $\AbS k(H)$,
$\AbB k(H)$ and $\USI mk(\Hfam H)$ hold and $\NAb k(H,\emptyset)$ fails. Indeed, $\AdmG k(\Gamma)$
holds by \cref{thm:A}(a), hence $\AdmG k(H)$ by Step 2 of \cref{sec:proof-A}, and \cref{thm:A} for
$H$ and the Borel form give the rest.

\subsubsection{Proof of Corollary D}\label{sec:proof-D}

Let $m\ge1$, $k\in\N$, and let $p$ denote primes. As $\Lm m$ is countable,
$\Ab k(\Lm m)\Leftrightarrow\AbB k(\Lm m)$ by \cref{lem:reduction-facts}(a), and
$\USI mk\Leftrightarrow\SI mk$ by \cref{thm:recovery}(a); $\SI mk$ passes to
reindexed families, and $(\Cy m^n)_{n\in\N}$ is $\TG m$
reindexed along $n\mapsto\Cy m^n$. If $k\ge2$ and $\adm(m,k)$ fails, then $q\mid m$ for some $q=p^2$, or some $q=p$
with $k\ge p+3$, and reduction modulo $q$ maps $\Lm m$ onto $\Lm q$ and $\Cy m^n$ onto $\Cy q^n$, so
\cref{cor:quotient-test} refutes $\Ab k(\Lm m)$ and $\USI mk$ for the powers, hence for $\TG m$.

Conversely let $\adm(m,k)$ hold. For $k\le1$, $\Ab k(\Lm m)$ holds by \cref{thm:A}(a). Otherwise
$m$ is squarefree and $k\le p+2$ for $p\mid m$, and by \cref{thm:A}(a) it suffices that
$p\mid m$ and $\pim{(\Lm m)}p=\{0\}$ whenever $\prim{(\Lm m)}p$ is infinite: for $p\nmid m$,
$\prim{(\Lm m)}p\subseteq\{0\}$; if $p\mid m$ and $p^nx=0$, then $y=px$ satisfies
$p^ny=0=(m/p)y$ with $p^n$ prime to $m/p$, so $y=0$. So $\AbB k(\Lm m)$ holds, and \cref{thm:recovery}(c) gives $\SI mk$ for every small family killed
by $m$. A failure for $\TG m$ would give $\eta,\epsilon$ and $\sigma(M)\in\TG m$ violating the
conclusion at each $M$, against $\SI mk$ for $(\sigma(j))_{j\in\N}$; by reindexing, $\SI mk$
holds for the powers.

The remaining properties of $\Lm m$ have the range of \cref{cor:D}: for $m\ge1$ and $k\in\N$, each
of $\AbS k(\Lm m)$, $\AbB k(\Lm m)$, $\USI mk(\Hfam{\Lm m})$ and the failure of
$\NAb k(\Lm m,\emptyset)$ holds if and only if $\adm(m,k)$ holds, since by \cref{thm:A} for $\Lm m$, killed by $m$, and the
Borel form each is equivalent to $\Ab k(\Lm m)$.

The annihilator may be chosen freely: if a small family $(G_i)_{i\in I}$ of small finite groups,
resp.\ a small group $\Gamma$, is killed by $m\ge1$ and by $m'\ge1$, then
$\USI mk(G_\bullet)\Leftrightarrow\USI{m'}k(G_\bullet)$, resp.\
$\USI mk(\Hfam\Gamma)\Leftrightarrow\USI{m'}k(\Hfam\Gamma)$, for every $k\in\N$. Indeed, for $p\nmid m$
every $\prim{(G_i)}p$ is $\{0\}$, so the right side of \cref{thm:B} does
not depend on $m$; and by \cref{thm:A}(d) both sides of the second
equivalence are equivalent to $\AdmG k(\Gamma)$.

Jamneshan, Shalom and Tao remark that the probability $1/2$ in their Conjecture~1.3 could be replaced
by any constant between $0$ and $1$ \cite[p.~4, after Conjecture~1.3]{JSTFive}; for $\USI mk$ this is
(a) below, and (b) excludes probability one.

\begin{corollary}\label{cor:probability}
Let $m\ge1$, $k\in\N$ and let $(G_i)_{i\in I}$ be a family of finite groups.
\begin{enumerate}[label=(\alph*)]
\item For real $\rho$ let $\USI mk^\rho(G_\bullet)$ be the property obtained from $\USI mk(G_\bullet)$
by replacing $\card H\ge\card{G_i}^M/2$ with $\card H\ge(1-\rho)\card{G_i}^M$. For every $\rho>0$,
$\USI mk(G_\bullet)$ implies $\USI mk^\rho(G_\bullet)$; so $\USI mk^\rho(G_\bullet)$ holds for every
small family of small finite groups killed by $m$ that satisfies the right side of \cref{thm:B}.
\item If $m=2$ and $k\ge1$, then $\USI mk^0$ fails for the family consisting of the single group
$\Cy2^{k+1}$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Given $\eta$ and $\epsilon$, let $M$ be given by $\USI mk$ and take $l\ge1$ with $2^{-l}\le\rho$.
Split $h\in G_i^{lM}$ into $l$ blocks in $G_i^M$; at most $(\card{G_i}^M/2)^l\le\rho\card{G_i}^{lM}$
tuples have no block in the set $H$ of $\USI mk$. For the others $j$ and $P$ of a block $b$ in $H$
serve, with its decoder read on the coefficient vectors supported in $b$, which is
$lM$-Lipschitz and bounded by $1$. The second assertion follows by \cref{thm:B}.

(b) Let $G=\Cy2^{k+1}$, $N=\card G\ge4$, $u=1/(N-1)\le1/3$, $f(0)=1$ and $f=-u$ elsewhere, so that
$\abs f\le1$, $\sum_xf(x)=0$ and $\eta=\unorm f{k+1}\ge(1+u)/N>0$, the correlation of $f$ with the
character $\e(\rep{x_0}/2)$ of degree at most $1\le k$. If $\USI 2k^0$ held at $\eta$ and
$\epsilon(j)=1/(5(j+1))$, the zero tuple would have data $j,P,F$ with mean absolute error $E$; its
table at $x$ has all entries $f(x)$, so $F$ takes one value $c$ at every $x\ne0$, and $\theta$ with
$\abs{w-\e(\theta)}\le2\abs{w-c}$ for $\abs w=1$ gives $S=\sum_{x\ne0}\abs{\e(P(x))-\e(\theta)}\le2NE$.
The identity of $P$ on the cube at $0$ spanned by the standard basis gives
$\abs{\e(P(0))-\e(\theta)}\le S$, and as $\sum_xf(x)=0$,
$\sum_xf(x)\overline{\e(P(x))}=(1+u)\,\overline{\e(P(0))-\e(\theta)}-u\sum_x\overline{\e(P(x))-\e(\theta)}$
has modulus at most $(1+3u)S\le4NE$; so the correlation is at most $4E<1/j$, a contradiction.
\end{proof}

\section{Sharp stability near one}\label{sec:stability}

This section determines, for small errors, the leading term of the supremum of the thresholds with
the property of \cref{prop:stability} (\cref{thm:stability-gap}). The proof expands the cube average
about the mean (\cref{lem:cube-expansion}) and tests the thresholds on one function on $\Cy2$
(\cref{lem:binary-phase}).

For a second-countable compact abelian group with Haar probability and $s\ge1$, Eisner and Tao show
that a function $f$ with $\nrm f_\infty\le1$ has $\unorm fs=1$ if and only if $f=\e(P)$ almost
everywhere for a polynomial $P$ of degree at most $s-1$, and that $\unorm fs\ge1-\alpha$ gives such a
$P$ with $\nrm{f-\e(P)}_{L^1}=o_{\alpha\to0;s}(1)$ \cite[Theorem~1.1(1),(2), p.~7]{EisnerTao}; by
\cite[Remark~1.6, p.~8]{EisnerTao} their rates are effective and polynomial in $\alpha$. Their
hypothesis bounds the loss $1-\unorm fs$ of the norm, whereas the hypotheses of
\cref{prop:stability,thm:stability-gap} bound, on finite groups, the loss
$1-\Re\Gav{d+1}(f)=1-\unorm f{d+1}^N$ of its $N$-th power, $N=2^{d+1}$.

\begin{lemma}\label{lem:cube-expansion}
Let $V$ be a finite group.
\begin{enumerate}[label=(\alph*)]
\item For $s\in\N$, distinct $S,T\subseteq\nset s$ and $f,g\colon V\to\R$,
$\Ex_{x\in V}\Ex_{h\in V^s}f(x+h_S)g(x+h_T)=(\Ex f)(\Ex g)$.
\item Let $0\le m\le1$, let $J$ be a finite set and $z\colon J\to\C$ with $\abs{m+z_i}\le1$ for all
$i$. Then
$2\big\lvert\prod_{i\in J}(m+z_i)-m^{\card J}-m^{\card J\tm1}\sum_{i\in J}z_i\big\rvert\le
\sum_{i\in J}\abs{z_i}\sum_{j\in J\setminus\{i\}}\abs{z_j}$.
\item Let $v\colon V\to\C$ with $\abs{v(x)}\le1$ for all $x$ and $\Ex v=m$ for a real $0\le m\le1$.
Then $\Ex_x\abs{v(x)-m}^2\le2(1-m)$, and
$\Re\Gav s(v)\le m^{2^s}+\tfrac12(2^s)^4(1-m)^2$ for every $s\in\N$.
\item $(2^s)^4\le4^{2^s}$ for $s\ge1$; $(1-a)^n\le1-na+\frac12n^2a^2$ for real $0\le a\le1$ and
$n\in\N$; and for $v,m$ as in (c), $d\in\N$ and $N=2^{d+1}$,
$N(1-m)-4^N(1-m)^2\le1-\Re\Gav{d+1}(v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Exchanging $(S,f)$ and $(T,g)$ if necessary, take $i\in T\setminus S$. Replacing $h_i$ by $h_i+t$
keeps $h_S$, replaces $h_T$ by $h_T+t$ and does not change the average over $h$; averaging over
$t\in V$ therefore replaces $g(x+h_T)$ by $\Ex g$, and the average of $f(x+h_S)$ over $x$ is $\Ex f$.

(b) Let $A_J$ be the expression inside the absolute value, and $n=\card J$. Then $A_\emptyset=0$, and for
$a\notin J$, expanding $\prod_{J\cup\{a\}}=(m+z_a)\prod_J$ gives
$A_{J\cup\{a\}}=(m+z_a)A_J+m^{n\tm1}z_a\sum_{i\in J}z_i$, also for $n=0$, where the sum vanishes. As
$\abs{m+z_a}\le1$ and $m^{n\tm1}\le1$, $2\abs{A_{J\cup\{a\}}}\le2\abs{A_J}+2\abs{z_a}\sum_{i\in J}\abs{z_i}$,
and the last term accounts for the ordered pairs containing $a$ on the right side. Induction on $J$.

(c) Put $w=v-m$ and $a=1-m$. Then $\Ex\abs w^2=\Ex\abs v^2-m^2\le1-m^2\le2a$. We prove the second
bound by induction on $s$, with $L=2^s$; for $s=0$, $\Gav0(v)=\Ex v=m$. For $h\in V^s$ let $c_h$ be the
average over $x$ of $\prod_{S\subseteq\nset s}\cj^{\card S}v(x+h_S)$; then $\Ex_hc_h=\Gav s(v)$ and
$\Gav{s+1}(v)=\Ex_h\abs{c_h}^2$. Apply (b) to the $L$ vertices with
$z_S=\cj^{\card S}w(x+h_S)=\cj^{\card S}v(x+h_S)-m$. The linear terms have average
$\cj^{\card S}\Ex w=0$ over $x$, so
\[
2\abs{c_h-m^L}\le\sum_{S\ne T}\rho_{ST}(h),\qquad\rho_{ST}(h)=\Ex_x\abs{w(x+h_S)}\abs{w(x+h_T)},
\]
the sum over ordered pairs of distinct vertices. The Cauchy--Schwarz inequality over the fewer than
$L^2$ pairs gives $4\abs{c_h-m^L}^2\le L^2\sum_{S\ne T}\rho_{ST}(h)^2$, and the Cauchy--Schwarz
inequality in $x$ and (a) for $\abs w^2$ give $\Ex_h\rho_{ST}(h)^2\le(\Ex\abs w^2)^2\le4a^2$. Hence
$\Ex_h\abs{c_h-m^L}^2\le L^4a^2$. Expanding $\abs{c_h}^2=\abs{m^L+(c_h-m^L)}^2$, the cross term averages
to $2m^L(\Re\Gav s(v)-m^L)\le L^4a^2$ by induction, so
$\Re\Gav{s+1}(v)\le m^{2L}+2L^4a^2\le m^{2L}+\frac12(2L)^4a^2$.

(d) At $s=1$ the first inequality is $16\le16$; passing from $s$ to $s+1$ multiplies the left side by
$16$ and squares the right side, which is at least $16$. The second follows by induction on $n$: multiplying
the bound at $n$ by $1-a\ge0$ leaves the margin $(a^2+n^2a^3)/2\ge0$ to the bound at $n+1$. For the third
let $N=2^{d+1}$, $K=4^N$ and $a=1-m$; by (c) and the second inequality at $n=N$,
$\Re\Gav{d+1}(v)\le1-Na+\frac12(N^2+N^4)a^2$, and $N^2\le N^4\le K$ by the first.
\end{proof}

\begin{lemma}\label{lem:binary-phase}
For real $t$ let $u_t\colon\Cy2\to\C$, $u_t(0)=\exp(it)$, $u_t(1)=\exp(-it)$.
\begin{enumerate}[label=(\alph*)]
\item $\Gav s(u_t)=1-(1-\cos(2^st))/2^s$ for every $s\in\N$, and
$\unorm{u_t}{d+1}^{2^{d+1}}=1-(1-\cos(2^{d+1}t))/2^{d+1}$ for every $d\in\N$.
\item Let $d\in\N$. Every polynomial $P\colon\Cy2\to\T$ of degree at most $d$ has
$2^d(P(1)-P(0))=0$, and $\Ex_x\abs{u_t(x)-\e(P(x))}\ge\sin t$ if $0<t\le\pi/2^{d+1}$.
\item $\Ex_x\abs{u_t(x)-\e(t/(2\pi))}=\sin t$ for $0\le t\le\pi$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The values of $u_t$ have modulus $1$, $u_t(x+1)=\overline{u_t(x)}$, $u_t^2=u_{2t}$ and
$\Ex u_t=\cos t$. We show by induction on $s$ that
$\prod_{S\subseteq\nset s}\cj^{\card S}u_t(x+h_S)$ equals $u_{2^st}(x)$ if $h_i=1$ for all $i$, and $1$
otherwise. For $s=0$ the product is $u_t(x)$. For $s+1$, write the direction tuple as $(h_0,h')$ with
$h'\in\Cy2^s$; the product is the product $\Pi$ for $h'$ at $x$ times the conjugate of $\Pi$ for $h'$ at
$x+h_0$. If $h'$ is not constant $1$, both are $1$. Otherwise it is
$u_{2^st}(x)\overline{u_{2^st}(x+h_0)}$, which is $\abs{u_{2^st}(x)}^2=1$ if $h_0=0$ and
$u_{2^st}(x)^2=u_{2^{s+1}t}(x)$ if $h_0=1$. Exactly one of the $2^s$ direction tuples is constant $1$,
so $\Gav s(u_t)=1-2^{-s}+2^{-s}\Ex u_{2^st}=1-(1-\cos(2^st))/2^s$. For $s\ge1$ and every $f$,
$\Gav s(f)=\Ex_h\abs{c_h}^2\ge0$ with $c_h$ as in the proof of \cref{lem:cube-expansion}(c) at $s-1$, so
$\unorm fs^{2^s}=\abs{\Gav s(f)}=\Re\Gav s(f)$; at $s=d+1$ this gives the second formula.

(b) For $d=0$, $P$ is constant and $P(1)-P(0)=0$. If $P$ has degree at most $d+1$, then $Q=P(\cdot+1)-P$ has degree at most
$d$, and $Q(1)-Q(0)=-2(P(1)-P(0))$, so $2^{d+1}(P(1)-P(0))=0$ by the case $d$. Hence
$\theta=P(0)-P(1)$ has a representative $j/2^d$ with $j\in\Z$. Put $A=\e(P(0))$ and $B=\e(P(1))$. Then
\[
2\Ex_x\abs{u_t(x)-\e(P(x))}=\abs{e^{it}-A}+\abs{A\bar Be^{-it}-A}\ge\abs{e^{it}-A\bar Be^{-it}}
=\abs{\e(t/\pi-\theta)-1}=2\abs{\sin(t-\pi j/2^d)}.
\]
Changing $j$ by $2^d$ does not change the last term, so let $0\le j<2^d$. If $j=0$ it is $2\sin t$, as
$0<t\le\pi/2$. If $j\ge1$, then $\pi j/2^d-t$ lies in $[t,\pi-t]$, since $t\le\pi/2^{d+1}$, and
$\abs{\sin y}\ge\sin t$ there.

(c) As $\e(t/(2\pi))=e^{it}$, the error is $\frac12\abs{e^{-it}-e^{it}}=\abs{\sin t}=\sin t$.
\end{proof}

\begin{theorem}\label{thm:stability-gap}
Let $d\in\N$, $N=2^{d+1}$ and $K=4^N$. For real $\epsilon$ let $\dstar d(\epsilon)$ be the supremum,
with the convention of \cref{sec:conventions}, of the set of real numbers $\delta\ge0$ such that for every small finite group $V$ and every
$u\colon V\to\C$ with $\abs{u(x)}\le1$ for all $x$ and $1-\delta\le\unorm u{d+1}^N$ there is a
polynomial $P\colon V\to\T$ of degree at most $d$ with $\Ex_{x\in V}\abs{u(x)-\e(P(x))}\le\epsilon$.
\begin{enumerate}[label=(\alph*)]
\item There is a real $\epsilon_0$ with $0<\epsilon_0<1$ such that for every real $\epsilon$ with
$0<\epsilon\le\epsilon_0$ the number $b=2^d\epsilon^2-K\epsilon^4$ satisfies $b\ge0$; for every small
finite group $V$ and every $u\colon V\to\C$ with $\abs{u(x)}\le1$ for all $x$ and
$1-b\le\unorm u{d+1}^N$ there is a polynomial $P\colon V\to\T$ of degree at most $d$ with
$\Ex_{x\in V}\abs{u(x)-\e(P(x))}\le\epsilon$; and
\[
b\le\dstar d(\epsilon)\le\frac{1-\cos(N\arcsin\epsilon)}N\le\frac{2^d\epsilon^2}{1-\epsilon^2}.
\]
\item For every real $t$ with $0<t\le\pi/N$ let $u_t\colon\Cy2\to\C$, $u_t(0)=\exp(it)$,
$u_t(1)=\exp(-it)$. Then $\unorm{u_t}{d+1}^N=1-(1-\cos(Nt))/N$, every polynomial $P\colon\Cy2\to\T$
of degree at most $d$ has $\Ex_x\abs{u_t(x)-\e(P(x))}\ge\sin t$, and
$\Ex_x\abs{u_t(x)-\e(t/(2\pi))}=\sin t$.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $S_d(\epsilon)$ for the set whose supremum is $\dstar d(\epsilon)$.

Normalisation. For $s\ge1$, $\unorm us^{2^s}=\Re\Gav s(u)$ (proof of \cref{lem:binary-phase}(a)). Let
$\abs u\le1$ and let $P$ of degree at most $d$ have $\Ex\abs{u-\e(P)}\le e_1<1$. Then
$\mu=\Ex u\overline{\e(P)}$ has $\abs{\mu-1}\le\Ex\abs{u\overline{\e(P)}-1}\le e_1$, so $m=\abs\mu$
satisfies $1-e_1\le m\le1$. Adding to $P$ the constant $\theta_0$ with $\e(\theta_0)=\mu/m$ gives a
polynomial $P'$ of degree at most $d$ with $\Ex u\overline{\e(P')}=m$, and $v=u\overline{\e(P')}$ has
$(\Ex\abs{u-\e(P')})^2\le\Ex\abs{v-1}^2=\Ex\abs v^2-2m+1\le2(1-m)$.

A sufficient threshold. Put $e_1=N/(2K)$, so $0<e_1\le\frac14$ as $2N\le N^4\le K$ by $N\ge2$ and
\cref{lem:cube-expansion}(d), and let $\delta_1=\delta_d(e_1)>0$ be the number of
\cref{prop:stability}. Let $\epsilon>0$ with $2^d\epsilon^2\le\delta_1$, let $V$ be a small finite group
and $\abs u\le1$ with $D'=1-\Re\Gav{d+1}(u)\le b=N\epsilon^2/2-K\epsilon^4$. As $D'\le\delta_1$,
\cref{prop:stability} gives $P$ with $\Ex\abs{u-\e(P)}\le e_1$; take $P'$, $m$ and $v$ as above and
$a=1-m\in[0,e_1]$. Since $P'$ has degree at most $d$, every cube product of $\e(P')$ of dimension $d+1$
is $\e(\pm\dif h P'(x))=1$, so $\Gav{d+1}(v)=\Gav{d+1}(u)$, and \cref{lem:cube-expansion}(d) gives
$Na-Ka^2\le D'$. From $Ka\le Ke_1=N/2$ we get $Ka^2\le Na/2$, hence $0\le Na/2\le D'$ and
$a\le2D'/N\le\epsilon^2$; then $Ka^2\le K\epsilon^4$ and $Na\le D'+K\epsilon^4\le N\epsilon^2/2$, that is
$2a\le\epsilon^2$. So $\Ex\abs{u-\e(P')}\le(2a)^{1/2}\le\epsilon$.

An upper bound. Let $0<\epsilon\le\sin(\pi/(2N))$; then $\epsilon<1$, as $\pi/(2N)\le\pi/4$. Put
$\theta=\arcsin\epsilon$, so $0<\theta\le\pi/(2N)<\pi/N$, and let $\delta\in S_d(\epsilon)$. For every
$t$ with $\theta<t<\pi/N$ we have $\sin t>\epsilon$, so by \cref{lem:binary-phase}(b) no polynomial of
degree at most $d$ approximates $u_t$ within $\epsilon$; as $\abs{u_t}=1$, \cref{lem:binary-phase}(a)
gives $1-\delta>1-(1-\cos(Nt))/N$. Letting $t$ decrease strictly to $\theta$ gives
$\delta\le(1-\cos(N\theta))/N$. (At $t=\theta$ itself the constant phase of
\cref{lem:binary-phase}(c) has error exactly $\epsilon$, which the definition of $S_d(\epsilon)$
allows.) For $0<\epsilon<1$, $1-\cos y\le y^2/2$ and $\theta\le\tan\theta=\epsilon/(1-\epsilon^2)^{1/2}$
give $(1-\cos(N\theta))/N\le N\theta^2/2\le2^d\epsilon^2/(1-\epsilon^2)$.

Conclusion. Let
$\epsilon_0=\min\big((\delta_1/2^d)^{1/2},(2^d/K)^{1/2},\sin(\pi/(2N))\big)$, so $0<\epsilon_0<1$, and
let $0<\epsilon\le\epsilon_0$. By the second term $K\epsilon^4\le2^d\epsilon^2$, that is $b\ge0$. By the
first term $2^d\epsilon^2\le\delta_1$, so the sufficient threshold and the normalisation show $b\in
S_d(\epsilon)$, which is the second assertion of (a). By the third term and the upper bound,
$S_d(\epsilon)$ is bounded above by $(1-\cos(N\arcsin\epsilon))/N$; as it contains $b$, the supremum
satisfies the first two inequalities of the display, and the upper bound gives the third. Part (b) is
\cref{lem:binary-phase} at $t\le\pi/N\le\pi$.
\end{proof}

With $N=2^{d+1}$, induction from $\sin2y=2\sin y\cos y$ gives $\abs{\sin(2^nx)}\le2^n\abs{\sin x}$
for $n\in\N$ and real $x$, and with $1-\cos2y=2\sin^2y$ and $\sin(\arcsin\epsilon)=\epsilon$,
$(1-\cos(N\arcsin\epsilon))/N=2\sin^2(2^d\arcsin\epsilon)/N\le2^d\epsilon^2$ for $0\le\epsilon\le1$.
Hence, by \cref{thm:stability-gap}(a), for every $d\in\N$ there is $\epsilon_0\in(0,1)$ with
$0\le2^d\epsilon^2-\dstar d(\epsilon)\le4^N\epsilon^4$ for $0<\epsilon\le\epsilon_0$; in particular
$\dstar d(\epsilon)/\epsilon^2\to2^d$ as $\epsilon\to0$ from the right.

The upper bound also gives the quartic term of the binary test: for every $d\in\N$ there are
$\epsilon_1\in(0,1)$ and $C_d\ge0$ with
\[
\dstar d(\epsilon)\le\frac N2\epsilon^2-\frac{N(N^2-4)}{24}\epsilon^4+C_d\epsilon^6\qquad(0<\epsilon\le\epsilon_1).
\]
Indeed, $\abs{\cos x-(1-x^2/2+x^4/24)}\le x^6$ for $\abs x\le1$, and for $0<\epsilon\le1/32$ the
angle $\theta=\arcsin\epsilon$ has $\epsilon\le\theta\le2\epsilon$ and
$\theta^2\le\epsilon^2+\epsilon^4/3+100\epsilon^6$; with $\epsilon_1=\min(\epsilon_0,1/(16N))$ and
$x=N\theta$ the bound $\dstar d(\epsilon)\le(1-\cos(N\theta))/N$ of \cref{thm:stability-gap}(a) gives the display with
$C_d=50N+64N^5$. At $d=0$, moreover, $\epsilon^2-\epsilon^4/4\le\dstar0(\epsilon)$ for $0<\epsilon<1$:
if $\abs u\le1$ and $\unorm u1^2=\abs{\Ex u}^2\ge(1-\epsilon^2/2)^2$, the constant $\theta_0$ with
$\e(\theta_0)\abs{\Ex u}=\Ex u$ has
$(\Ex\abs{u-\e(\theta_0)})^2\le\Ex\abs{u-\e(\theta_0)}^2\le2-2\abs{\Ex u}\le\epsilon^2$.

For the loss of the norm itself, let $\delta'_d(\epsilon)$ be defined as $\dstar d(\epsilon)$ with
$1-\delta\le\unorm u{d+1}$ in place of $1-\delta\le\unorm u{d+1}^N$. There is $\epsilon_0>0$ with
\[
\frac{2^d\epsilon^2-4^N\epsilon^4}N\le\delta'_d(\epsilon)\le\frac{2^d\epsilon^2}{N(1-2^d\epsilon^2)}
\qquad(0<\epsilon\le\epsilon_0),
\]
so $\delta'_d(\epsilon)/\epsilon^2\to1/2$ as $\epsilon\to0$ from the right. For the first inequality,
$(1-\delta)^N\ge1-N\delta$ turns $1-\delta\le\unorm u{d+1}$ into $1-N\delta\le\unorm u{d+1}^N$; for the
second, every admissible $\delta$ has $\delta\le1$ and makes $1-(1-\delta)^N$ admissible for
$\dstar d(\epsilon)\le2^d\epsilon^2$, and $(1-\delta)^N(1+N\delta)\le1$.

Near norm one a single phase and a single decoder serve all tuples. For every $d\in\N$ there is
$\epsilon_0\in(0,1)$ such that for every $m\ge1$ the map $F(z)=\rho(z_0)$ on $\C^{\Cy m^2}$, with
$\rho(w)=w/\max(1,\abs w)$ and $z_0$ the coordinate at $a=0$, is $1$-Lipschitz and bounded by $1$, and
for every real $\epsilon$ with $0<\epsilon\le\epsilon_0$ and $\epsilon\le1/2$, every small finite group
$V$ and every $u\colon V\to\C$ with $\abs{u(x)}\le1$ for all $x$ and
$1-(2^d\epsilon^2-4^N\epsilon^4)\le\unorm u{d+1}^N$ there is a polynomial $P\colon V\to\T$ of degree
at most $d$ with $\abs{\Ex_xu(x)\overline{\e(P(x))}}\ge1-\epsilon\ge1/2$ and
$\Ex_x\abs{\e(P(x))-F(\Wt hu(x))}\le\epsilon$ for every $h\in V^2$. Indeed, with $\epsilon_0$ of
\cref{thm:stability-gap}(a) take $P$ with $\Ex\abs{u-\e(P)}\le\epsilon$; then
$\abs{\Ex u\overline{\e(P)}-1}\le\epsilon$. The map $z\mapsto z_0$ is $1$-Lipschitz for the Euclidean
norm, $\rho$ is $1$-Lipschitz, bounded by $1$ and has $\abs{\rho(z)-w}\le\abs{z-w}$ for $\abs w\le1$,
and the coordinate of $\Wt hu(x)$ at $a=0$ is $u(x)$, so
$\abs{F(\Wt hu(x))-\e(P(x))}\le\abs{u(x)-\e(P(x))}$.

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0182 (results R0467, R0468, R0469 and R0470) at commit 52cfe5c2, with files of batches B0057 (d279b7d4), B0058 (90ae9f00) and B0063 (e36d6cde); batch B0223 (results R0605, R0606, R0607 and R0608) at commit d4caea80, with unchanged files of batches B0182, B0131 and B0133 and, through them, B0057, B0058 and B0063},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{BTZ,
  author       = {Bergelson, Vitaly and Tao, Terence and Ziegler, Tamar},
  title        = {An inverse theorem for the uniformity seminorms associated with the action of $\mathbb{F}_p^\infty$},
  journaltitle = {Geometric and Functional Analysis},
  year         = {2010},
  volume       = {19},
  number       = {6},
  pages        = {1539--1596},
  doi          = {10.1007/s00039-010-0051-1},
  eprinttype   = {arxiv},
  eprint       = {0901.2602v2},
  eprintclass  = {math.DS}
}

@article{CGSFourier,
  author       = {Candela, Pablo and Gonz{\'a}lez-S{\'a}nchez, Diego and Szegedy, Bal{\'a}zs},
  title        = {On higher-order {Fourier} analysis in characteristic $p$},
  journaltitle = {Ergodic Theory and Dynamical Systems},
  year         = {2023},
  volume       = {43},
  number       = {12},
  pages        = {3971--4040},
  doi          = {10.1017/etds.2022.119},
  eprinttype   = {arxiv},
  eprint       = {2109.15281v2},
  eprintclass  = {math.DS}
}

@article{CGSExtension,
  author       = {Candela, Pablo and Gonz{\'a}lez-S{\'a}nchez, Diego and Szegedy, Bal{\'a}zs},
  title        = {On measure-preserving $\mathbb{F}_p^\omega$-systems of order $k$},
  journaltitle = {Journal d'Analyse Math{\'e}matique},
  year         = {2025},
  volume       = {156},
  pages        = {281--298},
  doi          = {10.1007/s11854-025-0381-4},
  eprinttype   = {arxiv},
  eprint       = {2308.06322v1},
  eprintclass  = {math.DS}
}

@article{JSTFive,
  author       = {Jamneshan, Asgar and Shalom, Or and Tao, Terence},
  title        = {A {Host}--{Kra} $\mathbb{F}_2^\omega$-system of order $5$ that is not {Abramov} of order $5$, and non-measurability of the inverse theorem for the $U^6(\mathbb{F}_2^n)$ norm},
  journaltitle = {Mathematische Annalen},
  year         = {2026},
  volume       = {394},
  number       = {1},
  eid          = {11},
  doi          = {10.1007/s00208-026-03344-5},
  eprinttype   = {arxiv},
  eprint       = {2303.04853v4},
  eprintclass  = {math.DS}
}

@online{JSTTowers,
  author       = {Jamneshan, Asgar and Shalom, Or and Tao, Terence},
  title        = {Polynomial towers and inverse {Gowers} theory for bounded-exponent groups},
  date         = {2026-08-06},
  eprinttype   = {arxiv},
  eprint       = {2601.00961v2},
  eprintclass  = {math.DS},
  doi          = {10.48550/arXiv.2601.00961}
}

@online{JSTDisconnected,
  author       = {Jamneshan, Asgar and Shalom, Or and Tao, Terence},
  title        = {The structure of totally disconnected {Host}--{Kra}--{Ziegler} factors, and the inverse theorem for the $U^k$ {Gowers} uniformity norms on finite abelian groups of bounded torsion},
  date         = {2026-08-03},
  eprinttype   = {arxiv},
  eprint       = {2303.04860v2},
  eprintclass  = {math.DS},
  doi          = {10.48550/arXiv.2303.04860}
}

@online{LiFinite,
  author       = {Li, Yifeng},
  title        = {The strong inverse conjecture for {Gowers} norms over prime fields and the structure of $p$-homogeneous nilspaces},
  date         = {2026-12-27},
  version      = {3},
  organization = {Zenodo},
  doi          = {10.5281/zenodo.25691523},
  url          = {https://zenodo.org/records/25691523}
}

@book{CSCubic,
  author       = {Candela, Pablo and Szegedy, Bal{\'a}zs},
  title        = {Nilspace factors for general uniformity seminorms, cubic exchangeability and limits},
  series       = {Memoirs of the American Mathematical Society},
  volume       = {287},
  number       = {1425},
  publisher    = {American Mathematical Society},
  date         = {2023},
  doi          = {10.1090/memo/1425},
  eprinttype   = {arxiv},
  eprint       = {1803.08758v3},
  eprintclass  = {math.DS}
}

@article{GGYRegional,
  author       = {Glasner, Eli and Gutman, Yonatan and Ye, XiangDong},
  title        = {Higher order regionally proximal equivalence relations for general minimal group actions},
  journaltitle = {Advances in Mathematics},
  volume       = {333},
  pages        = {1004--1041},
  date         = {2018},
  doi          = {10.1016/j.aim.2018.05.023},
  eprinttype   = {arxiv},
  eprint       = {1706.07227v3},
  eprintclass  = {math.DS}
}

@article{EisnerTao,
  author       = {Eisner, Tanja and Tao, Terence},
  title        = {Large values of the {Gowers}--{Host}--{Kra} seminorms},
  journaltitle = {Journal d'Analyse Math{\'e}matique},
  volume       = {117},
  number       = {1},
  pages        = {133--186},
  date         = {2012},
  doi          = {10.1007/s11854-012-0018-2},
  eprinttype   = {arxiv},
  eprint       = {1012.3509v2},
  eprintclass  = {math.CO}
}

@article{GreenTaoDistribution,
  author       = {Green, Ben and Tao, Terence},
  title        = {The distribution of polynomials over finite fields, with applications to the {Gowers} norms},
  journaltitle = {Contributions to Discrete Mathematics},
  volume       = {4},
  number       = {2},
  pages        = {1--36},
  date         = {2009},
  doi          = {10.55016/ojs/cdm.v4i2.62086},
  eprinttype   = {arxiv},
  eprint       = {0711.3191v1},
  eprintclass  = {math.CO}
}

@article{TZCorrespondence,
  author       = {Tao, Terence and Ziegler, Tamar},
  title        = {The inverse conjecture for the {Gowers} norm over finite fields via the correspondence principle},
  journaltitle = {Analysis \& PDE},
  year         = {2010},
  volume       = {3},
  number       = {1},
  pages        = {1--20},
  doi          = {10.2140/apde.2010.3.1},
  eprinttype   = {arxiv},
  eprint       = {0810.5527v2},
  eprintclass  = {math.CO}
}

@article{JTUThree,
  author       = {Jamneshan, Asgar and Tao, Terence},
  title        = {The inverse theorem for the {$U^3$} {Gowers} uniformity norm on arbitrary finite abelian groups: {Fourier}-analytic and ergodic approaches},
  journaltitle = {Discrete Analysis},
  year         = {2023},
  eid          = {11},
  doi          = {10.19086/da.84268},
  eprinttype   = {arxiv},
  eprint       = {2112.13759v3},
  eprintclass  = {math.CO}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The declarations belong to batch \texttt{B0182} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, to batch \texttt{B0223} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revB}{8}}, or to the Lake projects \texttt{papers/P0066/lean} and
\texttt{papers/P0066/lean-stability} of \cite{li2026math}; the path of each file shows which.

A path such as \texttt{B0182/Statements/Main.lean} denotes the file
\path{batches/B0182/B0182/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0182}, and the names in it are relative to the namespace \texttt{B0182}. The batch
contains, in the directories \texttt{batches/B0182/B0057}, \texttt{batches/B0182/B0058} and
\texttt{batches/B0182/B0063}, unchanged copies of those files of batches \texttt{B0057},
\texttt{B0058} and \texttt{B0063} of \cite{clarelab2026math} that the files of its own library in
\texttt{batches/B0182/B0182} import directly or indirectly. A path such as
\texttt{B0057/PrimeField.lean} denotes the file \path{batches/B0182/B0057/PrimeField.lean} of
\cite{clarelab2026math} at the same commit, and the names in it are relative to the namespace
\texttt{B0057}; paths beginning with \texttt{B0058/} and \texttt{B0063/} are read in the same way,
with the namespaces \texttt{B0058} and \texttt{B0063}. A path such as \texttt{P0066/Theorems.lean}
denotes the file \path{papers/P0066/lean/P0066/Theorems.lean} of \cite{li2026math}, and the names
in it are relative to the namespace \texttt{P0066}. A name followed by \enquote{private} is a private
declaration of the file named with it.

A path such as \texttt{B0223/Statements/Main.lean} denotes the file
\path{batches/B0223/B0223/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0223}, and the names in it are relative to the namespace \texttt{B0223}. This batch
contains, in \texttt{batches/B0223/B0182}, \texttt{batches/B0223/B0131} and
\texttt{batches/B0223/B0133}, unchanged copies of those files of batches \texttt{B0182},
\texttt{B0131} and \texttt{B0133} that the files of its own library import directly or indirectly,
and in \texttt{batches/B0223/B0057}, \texttt{batches/B0223/B0058} and \texttt{batches/B0223/B0063}
the files of these batches that they import; the files under \texttt{batches/B0223/B0182},
\texttt{B0057}, \texttt{B0058} and \texttt{B0063} coincide with the files of batch \texttt{B0182}
at commit \texttt{\StrLeft{\rev}{8}} named by the paths above. A path such as
\texttt{B0131/Translate.lean} or \texttt{B0133/ParameterCount.lean} denotes the file
\path{batches/B0223/B0131/Translate.lean}, resp.\ \path{batches/B0223/B0133/ParameterCount.lean},
of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}}, with names relative to the
namespace \texttt{B0131}, resp.\ \texttt{B0133}. A path such as
\texttt{P0066Stability/Theorems.lean} denotes the file
\path{papers/P0066/lean-stability/P0066Stability/Theorems.lean} of \cite{li2026math}, and the names
in it are relative to the namespace \texttt{P0066Stability}; the files \texttt{Primary.lean} and
\texttt{Obstruction.lean} of this project repeat those of \texttt{papers/P0066/lean} in the new
namespace.

\input{leanmap}

\end{document}